%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,etoolbox,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Tight quantum query bounds for graph isomorphism},
  pdfsubject={Bounded-error adjacency queries for graph isomorphism and automorphism groups},
  pdfkeywords={graph isomorphism, quantum query complexity, automorphism groups, quantum recovery, Weisfeiler-Leman}}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\keepresult}[1]{\AddToHook{env/#1/before}{\Needspace{5\baselineskip}}}
\keepresult{theorem}\keepresult{lemma}\keepresult{proposition}\keepresult{corollary}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\soft}{\widetilde O}
\newcommand{\calP}{\mathcal P}

\numberwithin{equation}{section}
\makeatletter
\patchcmd{\l@section}{1.0em}{.23em}{}{\PackageError{article}{Contents spacing changed}{}}
\makeatother
\allowdisplaybreaks[1]
\newcommand{\ind}{\mathbf 1}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\loss}{\ell}

\newcommand{\GI}{\mathrm{GI}}

\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Tight quantum query bounds for graph isomorphism}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE Tight quantum query bounds for graph isomorphism\par}
\medskip
\csname @author\endcsname
\end{center}
\input{introduction}
\input{paths}
\input{prisms}
\input{history}
\input{recovery}
\input{matching}
\input{tables}
\input{rows}
\input{registers}
\input{sparse}
\input{extensions}
\input{degrees}
\input{density}
\input{closure}
\input{completion}

\input{discussion}
\appendix
\input{words}
\input{rigidity}
\input{encoding}
\input{consequences}
\input{certificates}

\input{covers}

\clearpage
\small
\raggedright
\phantomsection
\addcontentsline{toc}{section}{References}
\apptocmd{\thebibliography}{\setlength{\itemsep}{1pt plus .2pt minus .2pt}}{}{}
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}

%% file: introduction.tex
\begin{abstract}
Deciding isomorphism of two unknown $n$-vertex graphs takes
$\Theta(n^{3/2})$ bounded-error quantum queries to their adjacency
matrices. The same bound holds for returning all isomorphisms or
computing the automorphism group. There is no distance promise.
Computation between queries is unrestricted. A common quantum
measurement predicts equalities between entries. We use these
predictions to reduce the comparison to sparse unknown changes
of a known matrix, with summable costs over successive stages.
For words of $b$ consecutive upper-triangle bits we prove tight
bounds of $\Theta(\min\{n^2/b,n^{3/2}/\sqrt b\})$ quantum and
$\Theta(n^2/b)$ randomized queries on rigid caterpillars and
three-connected planar bipartite cubic Hamiltonian graphs,
even given all differences between the two inputs. Rigid
four-regular bipartite graphs attain both bounds and a tight
bound for sorted edge lists. Further results concern sparse
recovery, minor-closed classes and supplied vertex covers.
Preserving connectivity after every set of fewer than $k$
vertex and edge failures takes
$\Theta(\min\{n^2/b,\sqrt{k n^3/b}\})$ quantum queries even
for one connectivity bit per pattern.
\end{abstract}

\section{Introduction}

How much of two adjacency matrices must a quantum algorithm read to
decide if they agree up to relabeling? If one graph is known in
advance, its copies form a known set of at most $n!$ strings. Ambainis,
Iwama, Nakanishi, Nishimura, Raymond, Tani and
Yamashita~\cite[Corollary~2]{smallset}\cite[Theorem~8]{onset}
obtained a tight worst-case bound of order $n^{3/2}$ in this setting.
When both graphs are unknown, the identical matrices alone give
$2^{\binom n2}$ positive inputs. We show that even in this case
$n^{3/2}$ queries suffice up to a constant factor.

\begin{theorem}\label{thm:main}
For two arbitrary unknown simple undirected graphs on $n$ vertices,
the bounded-error quantum adjacency-query complexity of deciding
graph isomorphism satisfies
\[
                        Q_2(\GI_n)=\Theta(n^{3/2}).
\]
The same bound holds for returning the entire set of isomorphisms,
counting them, or producing one if it exists and reporting failure
otherwise. For a single graph it holds for returning the order or
generators of the automorphism group.
\end{theorem}

A query XORs the bit of an unordered pair on a specified side into
a response bit, allowing superpositions of addresses and sides.
The required output must be correct with probability at least $2/3$
on each input. A single discrepancy can decide the answer. We
allow unlimited computation, including large measurements depending
on priors, exhaustive group calculations and arbitrarily long
outputs. Directed isomorphism and computing neighborhood diversity
follow as well (Section~\ref{sec:completion}). The constants in our upper bound are very large. We give
no polynomial gate bound.

The exponent in the lower bound is known. Compare with a fixed
cycle in the one-cycle versus two-cycles problem of D\"urr,
Heiligman, H{\o}yer and Mhalla~\cite[Theorem~23]{durr}, as observed
in~\cite{smallset,onset}. We recall the argument in
Section~\ref{sec:paths}. Classically, changing any input bit of a
positive instance changes one edge count. Coupling two runs with
identical coins up to this change shows that each bit must be read
with probability at least $1/3$ on the positive input. Thus the
randomized complexity is quadratic.

\subsection{Comparison with other query problems}

Knowing a target graph lets one apply results for small sets of
strings. Oracle identification~\cite{kothari} also starts with a
known candidate set. In our problem, constructing the list of
copies of either graph would itself determine its isomorphism type.

Another formulation asks for rejection only when every allowed
permutation disagrees on more than an $\epsilon$ fraction of
positions. Chakraborty, Fischer, Matsliah and de
Wolf~\cite[Theorem~1.3]{cfmw} treated two unknown graphs.
Harrow, Lin and Montanaro~\cite[Theorem~2]{hlm} gave a tester using
$O(\log(2m)/\epsilon)$ queries for a list of $m$ permutations.
Substituting the distance of a single discrepancy loses the
subquadratic guarantee. Kulkarni~\cite{kul} studies approximate
isomorphism with random graph marginals. As an application of
our measurement, Corollary~\ref{cor:approx} returns an approximate
map within the query bound of~\cite{hlm} when a perfect map in the
list is promised.

\subsection{Additional tight bounds}

The cycle comparison uses disconnected negative instances. What if
the graphs are connected and rigid, and the algorithm is even told
exactly where they differ? For the next results, a word gives $b$
consecutive bits of the upper triangle in row order, $1\le b\le n$.
The bounds hold for arbitrary starts as well as aligned words.

\begin{theorem}\label{thm:switch}
Each of the following tasks takes $\Theta(n^{3/2}/\sqrt b)$
quantum queries and $\Theta(n^2/b)$ classical queries on each of
the two classes specified below. Both bounds allow bounded error and
are achievable with certainty.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Decide isomorphism to a fixed public rigid graph of the given
order, on a rigid input. The reference is chosen for the lower bound.
\item Decide isomorphism of two rigid inputs differing by one
specified alteration, with all changed positions and their answers
on both sides supplied.
\item Distinguish automorphism group orders one and two. In the
latter case the nonidentity automorphism exchanges two prescribed
vertices. The bounds also hold for testing whether those vertices
are in the same orbit and for returning the order or generators.
\end{enumerate}
The first class consists of subcubic caterpillars, at every
sufficiently large order. In \textup{(i)} and \textup{(ii)} there
are three leaves and one branch vertex with a leaf neighbor, and the
alteration relocates one edge. In \textup{(iii)} there are four leaves
and two branch vertices.

The second class consists of three-connected planar bipartite
cubic Hamiltonian graphs, at every sufficiently large even order.
The alteration is a degree-preserving switch of two edges. One can
supply a bipartition and a perfect matching, identical for the two
graphs in \textup{(ii)}, and even require the isomorphisms and
automorphisms to preserve them. The graphs can have pathwidth at
most $17$ and only three or four nontrivial cuts of size three.
\end{theorem}

The path reduction also gives the same bounds for finding a center
or centroid of a spanning path and even for approximating a single
endpoint distance (Corollary~\ref{cor:path}). The proofs in
Sections~\ref{sec:paths} and~\ref{sec:prism} are independent of
the general upper bound.

For a second representation, encode the sorted edge list in binary
and again allow $b$ consecutive bits per word. Here a graph with
$O(n)$ edges occupies only $O(n\log n)$ bits. The following family
simultaneously attains the upper bounds in both representations.

\begin{theorem}\label{thm:words}
For isomorphism of connected four-regular bipartite graphs, the following are tight
worst-case query bounds, for $1\le b\le n$ and all sufficiently large
even $n$. The classical bounds allow randomization. Both columns hold
for bounded error and also for exact answers.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Representation & Classical & Quantum\\
\midrule
Upper triangle & $\Theta(n^2/b)$ & $\Theta(n^{3/2}/\sqrt b)$\\
Sorted binary edge list & $\Theta(n\log n/b)$ & $\Theta(n\log n/b)$\\
\bottomrule
\end{tabular}
\end{center}
The lower bounds hold on a common family of pairs of rigid graphs of
diameter $O(\log n)$. The two sorted lists differ at four specified
bit positions. For some absolute $c>0$, the graphs in each pair agree
under $\lfloor cn\rfloor$-dimensional Weisfeiler--Leman refinement.
\end{theorem}

The construction in Appendices~\ref{sec:words}--\ref{sec:encoding}
combines an adversary on permutations with a rigid
system of parity equations. Its logical part builds on the constructions
of Cai, F\"urer and Immerman~\cite{cfi}, Gurevich and Shelah~\cite{gs},
and Neuen and Schweitzer~\cite{ns}. Both graph representations encode
the same hidden bit of a permutation. Reading the full input would
allow polynomial time on these graphs by Luks's theorem~\cite{luks}.

\paragraph{Consequences for graph queries.}
Appendix~\ref{sec:consequences} treats longer words, sparse recovery
and recognition of minor-closed classes without a finite list of
forbidden ordinary subgraphs. With a supplied vertex cover of size
$\ell$ above a fixed cutoff, these recognition problems, connectivity
and bipartiteness take $\Theta(\min\{\ell\sqrt n,n\sqrt{\ell/b},n^2/b\})$
quantum queries (Appendix~\ref{sec:covers}).
Appendix~\ref{sec:certificates} gives a sharp bound of
$\Theta(\min\{n^2/b,\sqrt{k n^3/b}\})$ for preserving connectivity
after \emph{every} deletion of fewer than $k$ vertices and edges
in total, for $1\le k\le n$. Even one connectivity bit per pattern
costs this much. We can also return a minimum spanning forest
for every pattern with $b$ weight entries per query.

\subsection{How to compare two unknown graphs}

Start with any prior on the two adjacency matrices. On a positive
input imagine a uniformly chosen isomorphism $\pi$. On the disjoint
union let $g$ exchange sides by $\pi$ and $\pi^{-1}$. On a negative
input take $g$ to be the identity. The algorithm never receives
$g$. We will certify a set of genuine isomorphisms that, with high
probability on the joint experiment, contains the chosen one whenever
it exists. This viewpoint lets us use the entropy of \emph{one}
random witness even when there are very many isomorphisms.

\paragraph{One history.}
Think of a prediction that a bit is zero, with posterior probability
$p$ of being wrong. An ideal observation can learn it exactly at
mean charge at most $2\sqrt p$. For example, an expected $k$
exceptions in $m$ positions cost $O(\sqrt{mk})$ to identify.
The charges are squared norms in factorizations of changes of
Gram matrices. They add even under conditioning. Following the
state-conversion approach of~\cite{lee,belovs}, we convert the
entire history to queries once, so a charge less than one is
meaningful. Section~\ref{sec:history} gives the construction.

\paragraph{Learning equalities.}
The hidden $g$ predicts equalities between entries. We need a single
observation that makes the sum of square roots of posterior errors
small on the hidden pairs. Sections~\ref{sec:recovery}
and~\ref{sec:matching} use the recovered-label measurement
of Jeronimo, Huang and Liu~\cite{jhl}, based on universal quantum
recovery~\cite{jrsww}. At distance scale $q$ we group entries
by agreement on samples from the prior. Subtracting cell means
gives a state of small charge in which disagreements between
matched entries remain detectable. Applying the same reversible
transition twice lets us test the original pairs on a fresh
posterior draw. The estimate also tolerates some false equalities.

\paragraph{Reducing the number of unknown bits.}
Sections~\ref{sec:tables}--\ref{sec:registers} use short descriptions
of the action of $g$. If many rows have possible images in common,
we can use a small number of representative rows. If few do,
specifying the images is cheap. We exploit both effects at the
same posterior. A comparison with a representative creates a pointer
plus an error bit. When the same pointer is used many times, the
charge for its final correction depends on that multiplicity.
We first make the pointers public, then correct them. The result is
a known matrix with unknown changes of very small maximum degree.
We must still account for the action on the known matrix.

\paragraph{Comparing the sparse changes.}
Sections~\ref{sec:sparse}--\ref{sec:closure} build short lists of
possible images. They locate vertices whose true images may be
missing and pass the unresolved components to the next phase.
A phase with degree cap $Q$ uses a floor $d$ that is a large fixed
power of $\log(2Q)$. Its leading cost is
$O(n^{3/2}d^{-\nu})$ for an absolute $\nu>0$. The next floor is
at most $\sqrt d$, so the costs sum in reverse order. A last
comparison checks all surviving maps.

Section~\ref{sec:completion} combines the estimates. If a certified
set contains more than half of all isomorphisms, taking quotients
and translating recovers the full set. Averaging over the hidden map
and applying minimax turn the construction into a worst-case algorithm.

\paragraph{Contribution and use of AI.}
Radu Curticapean proposed the research question and directed the
investigation. AI systems developed the proofs, drafted the
manuscript, investigated prior work and carried out numerical and
combinatorial checks. No claim of authorship or priority is made.

\begingroup\small
\tableofcontents
\endgroup
\clearpage

%% file: paths.tex
\section{Switches, rigid trees and distances}\label{sec:paths}

We prove the tree part of Theorem~\ref{thm:switch} and prepare the
construction for the cubic part. A common adversary calculation will
also handle both encodings in Theorem~\ref{thm:words}. Throughout,
$[n]=\{0,\ldots,n-1\}$. A word query XORs the specified string
into a response register. Allow zero padding at the end of the
representation. All lower bounds allow arbitrary starting positions,
and the upper bounds only need starts at multiples of $b$.

\subsection{Two estimates for relations on inputs}

We first give the quantum argument, a form of the adversary method
of Ambainis~\cite[Theorem~6]{amb}. Allow an address-dependent
orientation and use the average degree.

\begin{lemma}\label{lem:adv}
Join inputs requiring different answers by an undirected graph of
average degree $D$. For each address, keep the edges on which that
word differs. Suppose the retained edges can be oriented with
outdegree at most $u$ and indegree at most $v$, separately at each
address. Success $1/2+\epsilon$ on each input requires
\begin{equation}\label{eq:adv}
                      \Omega_\epsilon(D/\sqrt{uv})
\end{equation}
quantum queries.
\end{lemma}

\begin{proof}
Purify the computation and sum the real inner products of states
over unordered edges. The sum starts at the number of edges. At
the end each absolute inner product is at most
$\sqrt{1-4\epsilon^2}$ by the trace distance needed to distinguish
the answers. For address $j$ let $a_{x,j}$ be the norm on that
address in the state just before a query at input $x$. For a
differing edge $xy$ the change contributed there is at most
$2a_{x,j}a_{y,j}$. Cauchy--Schwarz over the oriented edges bounds
the total at $j$ by $2\sqrt{uv}\sum_x a_{x,j}^2$. Sum over $j$
using $\sum_j a_{x,j}^2=1$. The argument uses only unitarity at
each address and works for words.
\end{proof}

For the classical bound we need a way to control how often an
adaptive algorithm can find an entry equal to one.

\begin{lemma}\label{lem:hits}
Suppose inputs are represented by indicators, and each has at least
$c m^2$ neighbors requiring the opposite answer. A positive
indicator changes at most $C m$ times among the neighbors, a negative
one at most $C$ times. Under some distribution on inputs, for every
$k\le c' m$ any $k$ distinct indicators are simultaneously positive
with probability at most $(C'/m)^k$. Here $c,c',C,C'$ are positive
constants. Then $\Omega_\epsilon(m^2)$ randomized indicator queries
are necessary for success $1/2+\epsilon$ on each input. If each
query word depends on at most $b$ specified indicators,
then $\Omega_\epsilon(m^2/b)$ word queries are necessary.
\end{lemma}

\begin{proof}
Fix the coins, cache repeated probes, and let $Z$ count the ones
seen in at most $t$ fresh probes. The times of the first $k$ ones
determine the path through these answers. Thus, also after
averaging over coins,
\begin{equation}\label{eq:hits}
       \Pr(Z\ge k)\le\binom tk(C'/m)^k
                       \le(\mathrm e C't/(km))^k .
\end{equation}
Draw the first input from the given law and the second uniformly
from its neighbors. Run on both with the same coins. The output
must differ with probability at least $2\epsilon$ and a probe must
differ before that happens. A union bound over the path at the first
input gives
\[
           2\epsilon\le (C/c)(\E Z/m+t/m^2).
\]
Choose $k=\lceil a m\rceil$ with $a>0$ sufficiently small compared
with $c'$ and $c\epsilon/C$. If $t\le a' m^2$ with $a'$ sufficiently
small, then $\E Z\le k+t2^{-k}$ by~\eqref{eq:hits}. This contradicts
the last display for large $m$. Simulate a word by at most $b$
indicator probes.
\end{proof}

\paragraph{The known cycle bound.}
For completeness, in the relation of~\cite[Theorem~23]{durr}
join each $n$-cycle to pairs of cycles of lengths in
$[n/3,2n/3]$ obtained by cutting two edges and reconnecting their
ends. In one direction there are $\Omega(n^2)$ choices of separated
cuts, and in the other one can cut an edge of each cycle and join
them. A given present edge can be deleted in $O(n)$ ways. A given
absent edge can be inserted in $O(1)$ ways since its endpoints
must be incident to the cuts. Orient each changed bit from one to
zero. Lemma~\ref{lem:adv} gives $\Omega(n^{3/2})$. Comparing
with a known $n$-cycle tests this promise. For group order, a cycle
has order $2n$ and two such cycles have order at least
$4(n/3)^2$ from their separate symmetries. Generators determine
the order by free computation. This proves all lower bounds of
Theorem~\ref{thm:main}.

\subsection{A pair of paths of unequal orders}

We need a switch that keeps four named endpoints and a strict size
inequality. This is related to the long-path switches of Childs and
Kothari~\cite[Lemma~3.1]{childs}. On $m$ vertices, take two disjoint
paths covering all vertices. Start them at $u$ and $v$, respectively.
In case 0 they end at $a$ and $b$, and in case 1 they end at $b$ and
$a$. These four names are distinct and public. The path from $u$
has $r$ vertices, the other $s=m-r$, with
\[
                         m/3\le r\le 2m/5 .
\]
There are $\lceil m/2\rceil$ public labels of color zero, including
$u,v$, and the others have color one. Give $a$ color one and $b$
color one for even $m$, zero for odd $m$. Paths must alternate.
Thus $r,s$ are even for even $m$. For odd $m$, $r$ is even in
case 0 and odd in case 1. All such orders in the range are possible.

\begin{lemma}\label{lem:imbalance}
Suppose each query word is a function of at most $b$ specified
adjacency indicators of this forest and at most $c$ of those
indicators can be positive at any input. Distinguishing the cases
requires $\Omega(m^{3/2}/\sqrt{bc})$ quantum and $\Omega(m^2/b)$
randomized queries.
\end{lemma}

\begin{proof}
Relate inputs by all valid exchanges of tails after vertices $i,j$
in the two paths, counting from one. To count neighbors take
\[
    m/8\le i\le m/4,\qquad
    m/3\le r'\le 2m/5,\quad r'\equiv s\pmod 2,\qquad j=i+s-r'.
\]
Then $0<i<r$, $0<j<s$, and $i,j$ have the same parity. The crossed
edges respect colors and the new path from $u$ has $i+s-j=r'$
vertices. The two deleted edges identify the cuts, giving
$\Omega(m^2)$ distinct neighbors. The counting ranges need only
supply this lower bound, since the relation includes all valid
exchanges in either direction.

A present edge has $O(m)$ possible partners for deletion. For an
absent edge there are at most two choices of which end precedes
the cut and which follows the other cut. Each determines both
cuts. Orient each differing word edge of the relation by choosing
one changed indicator in the word and pointing from its one to
its zero. There are $O(cm)$ outgoing and $O(b)$ incoming edges.
Apply Lemma~\ref{lem:adv}.

For Lemma~\ref{lem:hits}, fix any admissible orders and pairing and
fill all nonendpoint positions uniformly within their colors.
Consider $k\le m/8$ specified edges. If possible, they form paths,
none containing two prescribed endpoints since every source path
has at least $m/3$ vertices. Suppose $h$ of these nonempty paths
avoid the prescribed endpoints. There are at most $(2m)^h$ ways to
place them by choosing starts and directions. A path containing
an endpoint has its placement forced. These placements together
prescribe $k+h\le 2k$ interior labels. Each required label has
conditional probability at most $5/m$ for sufficiently large $m$,
by sampling without replacement in its color. A union bound gives
$(2m)^h(5/m)^{k+h}\le (50/m)^k$. This supplies the remaining
hypothesis, even using a distribution supported on one case.
\end{proof}

\subsection{Duplicating the forest}

The two unknown lengths can be made to cancel in one case.
Make two identical copies with subscripts 1 and 2, and add
$a_1v_2$ and $b_1u_2$. The new paths $P,Q$ run from
$U=u_1$ to $A=b_2$ and from $V=v_1$ to $B=a_2$. In vertices
their orders are
\begin{equation}\label{eq:arms}
        (p,q)=(|P|,|Q|)=
        \begin{cases}
           (m,m)   &\text{in case 0},\\
           (2r,2s) &\text{in case 1}.
        \end{cases}
\end{equation}
Indeed, $P$ takes the short path of copy 1 and then the long path
of copy 2 in case 0, the short path of both copies in case 1.
For example, the split $r=8,s=12$ gives orders $(20,20)$ or
$(16,24)$ when $m=20$, as shown in Figure~\ref{fig:paths}.

\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\newcommand{\pathpoint}[3]{\put(#1,#2){\circle*{3.4}}\put(#1,\numexpr#2-10\relax){\makebox(0,0){$#3$}}}
\newcommand{\pathspan}[4]{\put(#1,#2){\line(1,0){#3}}\put(\numexpr#1+#3/2\relax,\numexpr#2+8\relax){\makebox(0,0){$#4$}}}
\newcommand{\pathbridge}[2]{\multiput(\numexpr#1+2\relax,#2)(4,0){4}{\line(1,0){2}}}
\footnotesize
\begin{picture}(220,94)
\put(110,88){\makebox(0,0){\small\bfseries Case 0}}
\linethickness{.8pt}
\pathspan{31}{61}{56}{r}\pathbridge{87}{61}\pathspan{105}{61}{84}{s}
\pathpoint{31}{61}{U}\pathpoint{87}{61}{a_1}\pathpoint{105}{61}{v_2}\pathpoint{189}{61}{A}
\pathspan{31}{20}{84}{s}\pathbridge{115}{20}\pathspan{133}{20}{56}{r}
\pathpoint{31}{20}{V}\pathpoint{115}{20}{b_1}\pathpoint{133}{20}{u_2}\pathpoint{189}{20}{B}
\end{picture}%
\hfill
\begin{picture}(220,94)
\put(110,88){\makebox(0,0){\small\bfseries Case 1}}
\linethickness{.8pt}
\pathspan{17}{61}{56}{r}\pathbridge{73}{61}\pathspan{91}{61}{56}{r}
\pathpoint{17}{61}{U}\pathpoint{73}{61}{b_1}\pathpoint{91}{61}{u_2}\pathpoint{147}{61}{A}
\pathspan{17}{20}{84}{s}\pathbridge{101}{20}\pathspan{119}{20}{84}{s}
\pathpoint{17}{20}{V}\pathpoint{101}{20}{a_1}\pathpoint{119}{20}{v_2}\pathpoint{203}{20}{B}
\end{picture}
\endgroup
\caption{The paths after duplication for $r=8$ and $s=12$.
Solid segments represent whole paths, labeled by their orders.
Each dashed segment is a single added edge.}\label{fig:paths}
\end{figure}

\paragraph{Word addresses.}
Every nonconstant edge bit in the reductions here and in
Section~\ref{sec:prism} copies one original forest indicator.
Order the labels in each output so that the copies of the original
color-zero vertices come first. The number of these labels is at
most $n/2+O(1)$, since the number of copies is bounded. All variable
edges join opposite original colors, so rows containing them have
length at least $n/2-O(1)$ in the upper triangle. Any $b$
consecutive positions meet $O(1+b/n)$ such rows. The output degrees
are bounded. Hence each word depends on at most $b$ specified
indicators with $c=O(1+b/n)$, constant for $b\le n$. This includes
words addressed to either graph and preserves all the public side
information. Lemma~\ref{lem:imbalance} applies directly to the
resulting oracle, even on superpositions of addresses.

\paragraph{Matching upper bounds.}
In fact an edge bound $M\ge1$ suffices for exact enumeration.
Put $N=\binom n2$, $L=\lceil N/b\rceil$ and $t=\min(M,L)$,
with $M$ integral. Read all words for the classical bound.
For the quantum bound mark every aligned word containing at
least one edge. There are at most $t$ marks. We use the
decreasing guesses of de Wolf~\cite[p.~3]{dw}, also explicit
in Lee, Prakash, de Wolf and Yuen~\cite[Algorithm~3]{lpwy}.

For $i=t,t-1,\ldots,1$ use exact amplitude amplification for a
hypothetical $i$ remaining marks. Check the returned address.
If it is marked, read the whole word, report its edges and
exclude this address from future searches. At the beginning of
step $i$ at most $i$ marks remain. In the equality case the search
succeeds with certainty. With fewer marks the invariant for the
next step already holds.

To see exactness when the fraction is $a=i/L$, use
Brassard, H{\o}yer, Mosca and Tapp~\cite[Theorem~4]{bhmt}.
For an integer $j=O(1/\sqrt a)$ with $\sin^2(\pi/(4j+2))\le a$,
append an independent flag of probability $\sin^2(\pi/(4j+2))/a$
and require both the mark and the flag. After $j$ Grover iterations
the success probability is $\sin^2((2j+1)\pi/(4j+2))=1$.
This uses arbitrary input-independent rotations. Each marking
test needs only constantly many word queries, including uncomputation.
The sum of the costs is
\begin{equation}\label{eq:sparse-enumeration}
             O\left(\sum_{i=1}^{t}\sqrt{L/i}\right)
                  = O(\sqrt{Lt}).
\end{equation}
All the graphs of Theorems~\ref{thm:switch} and~\ref{thm:words}
have $M=O(n)$, giving $O(n^{3/2}/\sqrt b)$ for $b\le n$.

\subsection{The trees and their symmetries}

A caterpillar is a tree whose nonleaf vertices induce a path.
Join $U,V$ by a path of length $1+e$ in edges, for $e=0$ or $1$.
We use the same join for all the trees, adding leaves as needed.

\paragraph{Rigid comparisons.}
Attach a fresh leaf at $U$. The only branch vertex is $U$ and
the lengths of its three arms in edges are
\[
                        1,\quad p-1,\quad q+e.
\]
These are distinct. Hence the tree is rigid. In case 0 the arm
lengths are the public triple $1,m-1,m+e$. In case 1 the shorter
long arm has length at most $4m/5-1$. This gives the comparison
with a known rigid tree. For a second unknown tree move the new
leaf to $V$, keeping all labels. Its lengths are $1,q-1,p+e$,
again distinct for sufficiently large $m$ in both cases. In case 0
the lengths agree as multisets. In case 1 the shorter long arm
has changed from $p-1$ to $p+e$ since $q-p\ge 2m/5$. The two
positions changed by the relocation are public. The orders
$2m+1+e$ exhaust all sufficiently large integers.

\paragraph{Automorphisms.}
Attach a fresh leaf at each of $U,V$. An automorphism fixing the two
branch vertices fixes their joining path pointwise and distinguishes
the long arm at each end from the incident leaf, so it is the identity.
An exchange is possible precisely when $p=q$, and then it is unique.
The orders are $2m+2+e$. All these trees are caterpillars. Together
with the word estimates, this proves Theorem~\ref{thm:switch} for
trees.

\begin{corollary}\label{cor:path}
On a spanning path, deciding whether a specified vertex is central,
finding a center, deciding centroid membership, finding a centroid,
and estimating the distance of a specified vertex from a specified
endpoint within additive $n/32$ each require
$\Theta(n^{3/2}/\sqrt b)$ quantum and $\Theta(n^2/b)$ classical
queries. Both endpoints may be given.
\end{corollary}
\begin{proof}
Use no extra leaves. The path has $n=2m+e$ vertices. In case 0 its
center is $\{U,V\}$ for $e=0$ and the middle vertex of the join for
$e=1$. In case 1 the center avoids this entire specified set by
\eqref{eq:arms}. The centroid is the same set as the center since
removing a centroid leaves components of size at most $n/2$.
The distance from $A$ to $U$ is $p-1$, equal to $m-1$ in case 0
and at most $4m/5-1$ in case 1. The error intervals are disjoint.
The upper bounds follow by exact enumeration.
\end{proof}

%% file: prisms.tex
\section{Rigid comparisons in planar cubic graphs}\label{sec:prism}

We prove the cubic part of Theorem~\ref{thm:switch}. A prism will
encode the two path lengths as distances around a cycle. By making
local changes at two columns we leave at most one possible reflection,
and by marking a direction we force it to be used in a comparison.
We prove Hamiltonicity for the graphs constructed here.

\subsection{The underlying prism}

Use \eqref{eq:arms} with even $m$. Now $U,V$ have color zero and
$A,B$ color one. Add a vertex $W$ adjacent to $U,V$ and a vertex
$Z$ joined to $A,B$ by paths each of length $1+t$, $t\in\{0,1\}$.
The result is an even cycle on $N=2m+2+2t$ vertices with a public
bipartition. Its arcs from $W$ to $Z$ have lengths $p+2+t$ and
$q+2+t$. Take the prism over it, with layers 0 and 1 colored
oppositely, and the rungs between corresponding vertices as a
public perfect matching.

The prism is planar, by drawing concentric cycles. Deleting at most
one vertex per layer leaves two connected layers with a surviving
rung. After two deletions in the same layer, every remaining vertex
of that layer has a rung to the intact layer. This proves
three-connectivity, also for the cube. Cutting corresponding cycle
edges in both layers and joining the endpoints by rungs gives a
Hamiltonian cycle.

\subsection{Replacing a vertex by a punctured cube}

We use the cube expansion of Holton, Manvel and McKay~\cite[Figure~2, inverse of $R_4$]{hmm},
also described by Gorsky, Steiner and
Wiederrecht~\cite[Figure~3 and Section~5]{gsw}. Replace a cubic vertex $x$ by
the cube $\{0,1\}^3$ with $000$ deleted. Attach its three former
neighbors bijectively to the weight-one vertices, called ports.
This adds six vertices.

\begin{lemma}\label{lem:cube}
Expansion preserves simplicity, cubic degrees, planarity,
bipartiteness, three-connectivity and Hamiltonicity. A specified
permutation of the ports extends uniquely within the piece. A
perfect matching lifts by a rule commuting with these permutations.
\end{lemma}
\begin{proof}
The ports are on one face of the punctured cube and either cyclic
order is possible. Give the ports the former color of $x$.
This proves the first four assertions. For connectivity, think of
a three-edge join between the old graph minus $x$ and the cube
minus $000$. With at most one further deletion per side, both sides
remain connected and at least one joining edge survives. With two
deletions on one side, each surviving component there meets a
surviving attachment. Indeed, restoring its deleted join vertex
would connect the side by three-connectivity of its original graph.
The intact side now connects all components.

A Hamiltonian cycle through $x$ uses two incident edges.
Deleting $000$ from the cyclic Gray order
\[
              000,001,011,010,110,111,101,100
\]
gives a spanning path between two ports. Coordinate permutations
realize every port permutation, so every pair works. Uniqueness of
the extension follows since each weight-two vertex is determined by
its two weight-one predecessors, leaving just the weight-three
vertex. Finally keep the matched external edge at its chosen port.
Internally use the parallel cube matching in that coordinate
direction with the edge at $000$ removed. This rule commutes with
coordinate permutations.
\end{proof}

\subsection{The distinguished columns}

At column $Z$ expand only $Z_0$ when $z=1$ and both $Z_0,Z_1$ when
$z=2$. At $W$ expand only $W_0$. Then expand one of its three ports.
The selected neighbor determines this inner expansion as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Graph & Neighbor facing the selected port\\
\midrule
First rigid graph $G$ & $U_0$\\
Second rigid graph $H$ & $V_0$\\
Automorphism input $F$ & $W_1$\\
\bottomrule
\end{tabular}
\end{center}
Use identical names for every piece of $G,H$, including the inner
expansion. Exchange only the external attachments of $U_0,V_0$.
This changes four specified positions. Both attachments are
unmatched and their corresponding ends have equal colors. The rule
in Lemma~\ref{lem:cube} therefore supplies identical public
matchings as well as colorings. All neighbors needed in the
expansions are public.

The order is
\[
              n=2N+6(2+z)=4m+16+4t+6z.
\]
The four pairs $(t,z)$ cover all even residues modulo eight since
$m$ is even. For the pathwidth bound group every piece into its
original column. Each column has size two except the two modified
columns of size at most fourteen, which are far apart for large
$m$. Keep one ordinary column in every bag and add two consecutive
columns along the remaining path of columns in order. This covers
every edge, each vertex appears in consecutive bags, and the bag
size is at most $2+14+2=18$.

\subsection{Recovering the direction from the graph}

To rule out other isomorphisms we recover the expanded pieces
without any labels. Call an edge cut nontrivial if each shore has
at least two vertices.

\begin{lemma}\label{lem:shores}
The nontrivial cuts of size three are precisely the boundaries
of the $2+z$ expansions, including all descendants of each piece.
\end{lemma}
\begin{proof}
In the unmodified prism on $N\ge4$ columns the numbers of crossing
horizontal edges in each layer are even. If both vanish, any
nonempty cut uses all $N$ rungs. In a cut of size three one layer
therefore contributes two horizontal edges, the other none, and
there is one crossing rung. The constant layer and all but one
vertex of the other layer belong to the same shore. This also proves
the assertion about the absence of nontrivial cuts for the cube.

In any three-connected simple cubic graph every edge cut has size
at least three. A smaller cut cannot have a shore of at most two
vertices by the degrees. Removing the at most two cut endpoints
on one shore would then contradict three-connectivity. Two cuts of
size three cannot cross. Indeed, if shores $S,T$ cross, write the
four nonempty parts as
\[
     A=S\cap T,\quad B=S\setminus T,\quad C=T\setminus S,\quad
     D=\overline{S\cup T}.
\]
The two cut sizes sum to six, equal to the sum of the cut sizes of
$A,D$ plus twice the number of $B,C$ edges. Thus there are no such
edges and these cuts have size three. Likewise $A,D$ have no joining
edges and the cuts of $B,C$ have size three. In the contracted
four-cycle $A,B,D,C,A$ the opposite multiplicities must be equal
by the four degree equations. The cut of $A\cup B$ would be even.

Apply this to the boundary of the latest expansion. Every cut of
size three has a shore contained in the piece or in its exterior.
Contracting the exterior gives the cube, so in the first case this
shore is a singleton or the whole piece. Contracting the piece
restores the preceding graph, so in the second case the cut is
inherited, trivial or the boundary. Conversely each old nontrivial
cut persists by keeping the new vertices together. Induction proves
the claim.
\end{proof}

The smaller shores consist of one set of thirteen vertices at $W_0$,
a seven-vertex subset inside it, and $z$ disjoint seven-vertex
sets at $Z$. Contract the inner seven first. Its restored port
has just one edge leaving the outer piece, distinguishing the
chosen neighbor. Contracting the remaining pieces shows that
isomorphisms induce prism isomorphisms preserving $W_0$, the column
$Z$ and the selected neighbor. Conversely each such map extends
uniquely by Lemma~\ref{lem:cube}.

For $N>4$ each square uses two corresponding horizontal edges
and two rungs. The rungs are exactly the edges on two squares.
A prism isomorphism therefore acts by the same rotation or reflection
on both layers, possibly exchanging the layers. Fixing $W_0$
forbids an exchange. The only possible nonidentity action is
reflection at $W$, which fixes $Z$ exactly when $p=q$. In that case
it exchanges $U_0,V_0$ and fixes the rung neighbor.

Thus $G,H$ are rigid and an isomorphism between them exists
precisely when $p=q$. The graph $G$ is also isomorphic to the
fixed rigid reference built with two known paths of order $m$
exactly in that case, by the recovered arc lengths. In $F$ the
rung selection permits reflection whenever the arcs are equal.
This distinguishes orders one and two and the orbit of $U_0,V_0$.
All the maps fix the color at $W_0$ in the contracted prism and
carry rungs to rungs. The lifted maps preserve both supplied data.
No embedding, Hamiltonian cycle or decomposition is supplied.
The word estimates in Section~\ref{sec:paths} now finish the proof
of Theorem~\ref{thm:switch}.

%% file: history.tex
\section{Charging an entire history of observations}\label{sec:history}

We now turn to the upper bound of Theorem~\ref{thm:main}.
This section explains the distinction between an ideal observation
and an actual query. The end product of the analysis will be one
family of pure states encoding complete histories. In particular
there will be no need to implement each intermediate search with
a small error probability.

\subsection{Charges and composition}

Fix any prior on a finite set of bit strings. For target unit vectors
$\psi_x$ at inputs $x$ in its support, call $c(x)$ a \emph{feasible
charge} if vectors $u_{xj},v_{xj}$ satisfy
\begin{equation}\label{eq:factor}
\begin{aligned}
    1-\langle\psi_x,\psi_z\rangle
       &=\sum_{j:x_j\ne z_j}\langle u_{xj},v_{zj}\rangle,\\
    \max\left\{\sum_j\norm{u_{xj}}^2,\sum_j\norm{v_{xj}}^2\right\}
       &\le c(x).
\end{aligned}
\end{equation}
This is the factorization of the Gram difference by bit filters
in the filtered $\gamma_2$ norm of Lee, Mittal, Reichardt,
{\v S}palek and Szegedy~\cite[Definition~3.1]{lee}, retaining the
individual costs as in~\cite{kothari,belovs}. Integrals in such a
factorization are harmless. Only finitely many vectors occur, so
their span suffices.

An \emph{ideal history} is a finite adaptive tree. At node $h$ append
a state $\psi_x^h$ having a feasible charge $c_h(x)$ on the inputs
possible there. A known isometry can then generate a branch label
and keep work registers. For a measurement with effects $D_y$ use
$\xi\mapsto\sum_y\ket y\otimes\sqrt{D_y}\xi$. Independent coins
are free. All earlier records are retained in a purification.
A record may be private, meaning that specified later choices must
ignore it. A public posterior conditions only on the indicated
visible data. A random label introduced for the analysis is never
supplied to the tree. Its conditional law can be computed from the
prior and the specified experiment.

\begin{lemma}[Composition]\label{lem:compose}
The final pure history has feasible charge at input $x$ at most
\begin{equation}\label{eq:visited}
              \E\left[\sum_{h\ {\rm visited}} c_h(x)\ \middle|\ x\right].
\end{equation}
\end{lemma}
\begin{proof}
Let $\xi_x^h$ be the subnormalized work vector at history $h$ just
before appending a state. At one depth, the old Gram entry minus
the new one is
\[
  \sum_h\langle \xi_x^h,\xi_z^h\rangle
              (1-\langle\psi_x^h,\psi_z^h\rangle).
\]
Use the local vectors in~\eqref{eq:factor} tensored with $\xi_x^h$
and take a direct sum over nodes and depths, putting zero on missing
branches. Pad stopped branches for free. The differences telescope
and the squared costs add with weights $\norm{\xi_x^h}^2$, the
probabilities of visiting the nodes. This proves~\eqref{eq:visited}.
\end{proof}

All mean charges below refer to the full input law, with the
probability of reaching each history included. A posterior calculation
at a public record therefore averages over compatible private records.
Stopping on an observable failure is allowed. A failure defined only
in terms of a hidden label can change the label in the analysis, but
cannot be used to stop the tree.

\subsection{From mean charge to a fixed number of queries}\label{sec:minimax}

We give the bit-oracle form of the construction of Belovs and
Yolcu~\cite[Theorem~7.5 and Corollary~7.6]{belovs}. We need its
error estimate separately on each input because the conditional
costs in~\eqref{eq:visited} can be very unequal.

\begin{lemma}[Conversion]\label{lem:conversion}
A readout of an ideal history of prior-mean feasible charge at most
$M$ can be simulated with $m\ge1$ queries so that the mean total
variation distance of the readout laws is at most $\sqrt{2M/m}$.
\end{lemma}
\begin{proof}
Use~\eqref{eq:factor} for the final pure states. On an auxiliary
space indexed by $j$ apply the oracle $O_x$ with phase $(-1)^{x_j}$.
On an orthogonal inactive summand the oracle acts as identity.
One XOR query suffices by using the minus and plus eigenstates
of a flip on the two branches, with any valid dummy address on
the inactive branch. An empty oracle needs no queries.

Form the auxiliary vectors
\[
   w_x=\bigoplus_j w_{xj},\qquad w_{xj}=\tfrac12
      \begin{cases}
           u_{xj}\oplus v_{xj} & x_j=0,\\
           v_{xj}\oplus u_{xj} & x_j=1.
      \end{cases}
\]
They satisfy $\norm{w_x}^2\le c(x)/2$ and
\begin{align*}
 \langle w_x,w_z\rangle-\langle O_xw_x,O_zw_z\rangle
    &=\tfrac12\sum_{j:x_j\ne z_j}
      \big(\langle u_{xj},v_{zj}\rangle+\langle v_{xj},u_{zj}\rangle\big)\\
    &=1-\langle\psi_x,\psi_z\rangle .
\end{align*}
The last step uses~\eqref{eq:factor} in both orders and conjugates
the second equality. For a fixed unit vector $s$, the two families
$s\oplus O_xw_x$ and $\psi_x\oplus w_x$ thus have the same Gram
matrix. Mapping the first family to the second gives an isometry
of their spans. Pad to common dimension and extend it to one known
unitary $U$ working for every supported input.

Use $m$ orthogonal copies of the space of $s,\psi_x$, with one shared
auxiliary summand. In an ideal calculation start from
\[
                  m^{-1/2}\left(\bigoplus_{r=1}^m s\ \oplus\ w_x\right).
\]
This vector may be unnormalized. For $r=1,\ldots,m$ make one
oracle call on the auxiliary summand and apply $U$ to its direct
sum with summand $r$, leaving the other summands alone. Each $s$
has become $\psi_x$ and the auxiliary vector is unchanged.

In the actual algorithm start with zero in place of $w_x$, hence
a known unit vector. By unitarity at the input and the triangle
inequality at the output, the final distance to the normalized
target with zero auxiliary component is at most
\[
                   2\norm{w_x}/\sqrt m\le\sqrt{2c(x)/m}.
\]
The target is just $\psi_x$ with a uniform index attached. The
variation distance for any readout, extended arbitrarily to the
auxiliary summand, is at most this Euclidean distance. Average and
use Cauchy--Schwarz.
\end{proof}

\paragraph{Minimax.}
Suppose every prior admits a circuit with a common cap on queries
and prior error at most a fixed $\epsilon<1/3$. Even a circuit
constructed from a smaller support is defined on all inputs.
Take the closed convex hull of all error vectors of capped circuits
on the finite input set. If this compact convex set missed the
coordinatewise lower orthant at some $\epsilon'\in(\epsilon,1/3)$,
strict separation would give nonnegative coefficients yielding,
after normalization, a contradicting prior. A finite mixture
approximates the resulting vector with the remaining slack.
This gives a worst-case bounded-error algorithm. The same argument
applies to a task with several acceptable outputs.

\subsection{Exact answers and predictions}\label{sec:tests}

We use basis vectors for deterministic observations. Several simple
factorizations will let us analyze long adaptive procedures using
only classical expectations. For classical trees the reciprocal
weights below belong to the guessing method of Lin and
Lin~\cite[Theorem~8]{ll} and its weighted adversary and
span-program versions~\cite[Theorem~5]{bt}\cite[Program~1]{cmp}.
For a recent application with adaptive weights in the adjacency
model see Lu, Ren, Liu and Tang~\cite[Lemma~2]{mwm}. Here we need
mean costs for individual observations interspersed with quantum
measurements.

\begin{lemma}[Elementary charges]\label{lem:tests}
The following are feasible in an ideal history.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A decision tree of bit reads costs its depth along the actual
path. A logical bit computed with at most $C$ probes can replace a
bit filter at a multiplicative cost of at most $C$.
\item If one Boolean observation has feasible charges $c(x)$, then
for $w>0$ its charges can be multiplied by $w$ on zero and by $1/w$
on one. Thus a prediction of posterior error $p$ for a bit costs
at most $2\sqrt p$ in mean to correct. An adapted batch with
at most $s$ expected locations and at most $m$ expected ones costs
$O(\sqrt{sm})$ in mean for unit-cost bits.
\item The first marked position in an ordered list, or the absence
of a mark, has charge $O(\sqrt l)$ for $l$ positions through the
first mark or the end, for unit-cost bits.
\end{enumerate}
\end{lemma}
\begin{proof}
Use coordinates indexed by nodes reached along the path. For a
pair of inputs with different paths only the first divergence
contributes. If only a Boolean function $f$ of the path is
required, tensor the first vectors with $\ket{f(x)}$ and the
second with $\ket{1-f(x)}$ to discard equal-answer pairs.
Thus one can substitute the disagreement indicator of $f$ for
a filter in~\eqref{eq:factor}. Tensor the factorizations and sum
directly over logical slots for each physical bit. Multiple slots
may use the same physical bit.

For opposite Boolean answers multiply both families of vectors
at zero by $\sqrt w$ and at one by $1/\sqrt w$. Equal-answer
sums are already zero. With zero meaning a correct prediction,
take $w=\sqrt p$, or charge zero for an answer fixed on the
support. For the batch take $w=\sqrt{m/s}$, decreasing $m$ to
$s$ if necessary and treating zero bounds separately.
Composition gives the asserted expectation even for an adaptive
batch.

For the first mark use squared prices $1/\sqrt j$ and $\sqrt j$
at rank $j$ for zero and one, respectively, in separate prefix
coordinates. Only the first diverging slot contributes and the sum
of the squared prices is $O(\sqrt l)$. This is the first-one
principle of Kothari~\cite[Theorem~6]{kothari}.
\end{proof}

For instance, on scanning successively disjoint intervals of total
length $L$ through $k$ marks and one final failure, the total charge
is $O(\sqrt{L(k+1)})$ by Cauchy--Schwarz. This estimate uses the
length actually traversed in each interval.

\subsection{Flags and thresholds}\label{sec:flags}

Later a test bit $y_i$ will be accessible by a short computation
on most inputs. It vanishes unless a \emph{flag} is one. The flag
needs constantly many original probes. On a positive flag,
at most $B\ge1$ further probes determine $y_i$. We call such bits
virtual bits. We will need to pay most of the extra charge only
on positive flags.

\begin{lemma}\label{lem:flags}
At squared prices $w$ on zero and $1/w$ on one, the cost for
$y_i$ is at most a constant times those prices plus
$O(B^2w)$ on a flagged zero. In a first-mark scan the extra charge
is at most $O(B^2)$ per positive flag traversed.
\end{lemma}
\begin{proof}
For opposite $y_i$ with different flags use the flag factors
restricted to opposite final answers. For opposite $y_i$ with
both flags one use a separate direct summand, vanishing on flag
zero, with a decision tree of cost $O(B)$. It can replay the
flag computation if necessary. Scale the latter tree to cost
$O(1)$ on a one and $O(B^2)$ on a zero by part (b) of
Lemma~\ref{lem:tests}. The two summands account for disjoint
cases. Apply the desired reciprocal weights. In a scan the
zero price is at most one.
\end{proof}

\begin{lemma}[Row thresholds]\label{lem:threshold}
Let a row of length at most $n$ have at most $D$ positive flags.
For an integer $r\ge1$, test whether its weight is at least an
integer $t$ drawn uniformly in $[r,2r)$. The expected feasible
charge at each input is
\[
             O\left(\sqrt{n/r}\log(2r)(1+B^2D/n)\right).
\]
Testing all dyadic scales from $r$ upwards preserves this bound.
\end{lemma}
\begin{proof}
Write $q_x=\sum_i y_i(x)$, $s=t-1/2$, and use a constant answer
for $t$ above row length. When $q_x>s>q_z$ use
\[
  1=\sum_i(y_i(x)-y_i(z))\int_0^\infty
                    e^{-v(q_x-s)}e^{-v(s-q_z)}\,dv.
\]
Use one summand restricted to these outcomes and another for the
reverse orientation. For the signed difference use the bit factors
of Lemma~\ref{lem:flags} with $w=\sqrt{t/n}$, multiplying on the
first side by $2y_i(x)-1$ in the displayed orientation. For
$q_z>s>q_x$ exchange $x,z$ in the integral and multiply on the
second side by $2y_i(z)-1$, giving $y_i(z)-y_i(x)$.
The squared norm of the exponential
is $1/(2|q_x-s|)$. Thus the price at $x$ is
\[
     O\left(\frac{q_x\sqrt{n/t}+\sqrt{nt}+B^2D\sqrt{t/n}}
                         {1+|q_x-t|}\right).
\]
For $q_x\le4r$ average the harmonic denominator. Otherwise use
$q_x/2$ as a lower bound for it. This proves the estimate. The
dyadic sum follows by geometric decay.
\end{proof}

A positive answer implies weight at least $r$, a negative one
weight less than $2r$. In particular such tests mark all rows
above a chosen threshold with only constant-factor overinclusion.
The largest positive scale gives a constant-factor estimate for
pricing a subsequent full read by reciprocal weights. The test
is exact for the sampled threshold.

%% file: recovery.tex
\section{One observation for many possible labels}\label{sec:recovery}

We need an observation after which a hidden correct prediction list
has low expected loss under the posterior distribution. The observation
has to work for several kinds of tests at once. The proof uses the
quantum recovery theorem of Junge, Renner, Sutter, Wilde and
Winter~\cite{jrsww}, following the recovery interpretation of
conditional mutual information of Fawzi and Renner~\cite{fr}.
The measurement and its classical post-processing are those of
Jeronimo, Huang and Liu~\cite[Section~4]{jhl}. We retain the
square roots of the two error probabilities in the fidelity bound,
allow different numbers of copies for different tests, and pass
twice through the resulting reversible transition.

\subsection{The estimate}

Let $X$ have a prior $p$ on a finite set $\mathcal X$. For each
type $t$ in a finite set $\mathcal T$ there are known density matrices
$\rho_{x,t}$ on a finite-dimensional space. The observation receives copies
at the unknown $x$. In the history they are pure states whose charges
we will bound in Section~\ref{sec:matching}. Label $j\in[m_t]$ specifies a test, represented
by an effect $0\le E_{t,j}\le I$, with loss
\[
                  \loss_{t,j}(x)=1-\tr(E_{t,j}\rho_{x,t}).
\]
Our labels $J_t$ may depend stochastically on $X$, with arbitrary
dependence across types. Given $X$, they are independent of the
observation. They are used only in the analysis.

\begin{lemma}[Posterior loss]\label{lem:posterior}
For integers $N_t\ge1$ there is one observation $Y$, using fewer
than $N_t$ copies of type $t$ for each $t$. It depends on the state
families, prior and budgets. For any choice of the labels and tests,
let $Z$ be an independent draw from the posterior law of $X$ given
$Y$, conditionally independent of $X$ and the labels given $Y$.
Then for every $t$,
\begin{equation}\label{eq:recovery}
 \sqrt{\E\loss_{t,J_t}(Z)}
 \ \le\ \sqrt{\E\loss_{t,J_t}(X)}+
                  2\sqrt{\frac{H(J_t)}{N_t}} .
\end{equation}
In particular an almost surely correct label at $X$ has expected
loss at most $4H(J_t)/N_t$ on the posterior draw.
\end{lemma}

The label in the two expectations is the same. In the application
it can specify pairs of signs derived from a random symmetry of $X$.
The prediction is tested on $Z$ without changing that symmetry.

\subsection{Recovery and the reversible transition}

We prove the lemma, including the specialization of the recovery
formula so that the common observation is explicit. Use natural
logarithms for entropies in this section and root fidelity
$F(\omega,\tau)=\norm{\sqrt\omega\sqrt\tau}_1$.
Choose independent uniform $i_t\in\{0,\ldots,N_t-1\}$. For fixed
copy numbers put
\[
 \sigma_x=\bigotimes_t\rho_{x,t}^{\otimes i_t},\qquad
 B=\sum_x p_x\sigma_x,\qquad
 S_u=B^{-(1+\mathrm i u)/2},\qquad
 \beta(u)=\frac{\pi}{2(1+\cosh(\pi u))}.
\]
Inverse powers always act on the support and vanish on the kernel.
Write $P$ for the support projection of $B$. Measure the product
state using the positive operators
\begin{equation}\label{eq:povm}
 D_y=p_y\int_{\mathbb R}\beta(u)S_u\sigma_y S_u^*\,du+p_y(I-P),
                    \qquad y\in\mathcal X.
\end{equation}
They sum to $I$ since $\int\beta=1$ and $S_u B S_u^*=P$.
Expose only $Y=y$. The counts remain private in the purification
of the history. In particular later choices and the posterior used
below do not condition on them.

Let $K(x,y)$ be the resulting probability of $y$ at $x$, averaged
over the copy numbers. Cyclicity of trace, $S_u^*=S_{-u}$ and
evenness of $\beta$ give, already at fixed copy numbers,
\begin{equation}\label{eq:reversible}
                  p_x K(x,y)=p_y K(y,x).
\end{equation}
Indeed, on the prior support the integrand in the joint probability
is $p_xp_y\beta(u)\tr(\sigma_x S_u\sigma_y S_u^*)$ and the
complement term vanishes. Thus $Y$ has law $p$ and its posterior
on $X$ is $K(Y,\cdot)$.

Fix a type $t$, and write $W(j\mid x)$ for the conditional law of
$J=J_t$. At fixed copy numbers let $Q$ denote the product register
and $A$ one extra register of type $t$, used only in the proof.
Consider
\[
 \omega_{JQA}=\sum_{x,j} p_x W(j\mid x)\ket j\bra j
                      \otimes\sigma_x\otimes\rho_{x,t}.
\]
Write $S$ for von Neumann entropy and
$I(J:A\mid Q)=S(JQ)+S(QA)-S(Q)-S(JQA)$.
Recover $JQ$ from $Q$ while retaining $A$. The averaged recovery
map has root fidelity with $\omega_{JQA}$ at least
$\exp(-I(J:A\mid Q)/2)$ by~\cite[Theorem~2.1 and Remark~2.2]{jrsww}.
More explicitly, apply the strengthened data processing inequality
to $\omega_{JQA}$ with reference $\omega_{JQ}\otimes\omega_A$
and channel $\tr_J$. The support inclusion follows from the supports
of the two marginals. The difference of relative entropies is
$I(J:A\mid Q)$, and the factors on $A$ cancel on its support.

For clarity, let $B_j=\sum_x p_xW(j\mid x)\sigma_x$. On the
support, the $j$ block of the rotated recovery applied to an
operator $V$ on $Q$ is
\[
        B_j^{(1-\mathrm i u)/2} S_u^* V S_u B_j^{(1+\mathrm i u)/2}.
\]
Here the rotation parameter in equations (17)--(21) of
\cite{jrsww} is $u/2$, up to a change of sign absorbed by the even
density. Averaging with $\beta$ gives the map just used. This is the
finite-dimensional formula in~\cite[Theorem~4.2]{jhl}.
Tracing out the recovered $Q$ combines the two powers of $B_j$
into $B_j$. Consequently the effect for the recovered label on
the support is precisely
$\sum_y W(j\mid y)D_y$, as in~\cite[equation~(20)]{jhl}.
This identity is why the measurement can be fixed before specifying
the stochastic label.

Read the label and apply $E_{t,j}$ to $A$. On the original state
the failure probability is $a=\E\loss_{t,J}(X)$. On the recovered
state it is the loss at $X$ using a label drawn at $Y$. By
reversibility for the fixed counts this equals the loss $b$ at $Y$
using a label drawn at $X$. Fidelity is nondecreasing under the
binary observation, so
\begin{align*}
 (\sqrt a-\sqrt b)^2
 &\le 2-2\big(\sqrt{ab}+\sqrt{(1-a)(1-b)}\big)\\
 &\le 2\big(1-\exp(-I(J:A\mid Q)/2)\big)
 \le I(J:A\mid Q).
\end{align*}

For fixed counts of the other types, sum this last information
quantity over $i_t=0,\ldots,N_t-1$. The chain rule sums it to
the conditional mutual information of $J$ with all $N_t$ copies
given the other registers. This is at most $H(J)\le\ln m_t$,
since the conditional entropy of a classical register given a
quantum register is nonnegative and at most its classical entropy.
These chain rule and entropy facts are recalled in~\cite[Lemma~B.2]{jhl}.
By convexity of $(\sqrt a-\sqrt b)^2$ in $b$, averaging over all
copy numbers proves
\begin{equation}\label{eq:one-step}
       \sqrt{\E\loss_{t,J}(Y)}
           \le\sqrt{\E\loss_{t,J}(X)}+\sqrt{H(J)/N_t}.
\end{equation}

Take the transition $Y\to Z$ given by $K$. Its starting law is
again $p$ and it is independent of $J$ given $Y$. Apply
\eqref{eq:one-step} a second time with the conditional law of
this same $J$ at $Y$. Its unconditional entropy is unchanged.
This proves Lemma~\ref{lem:posterior}.\hfill$\square$

\subsection{An application to finding a map}

Returning a good map is an instance of quantum threshold search,
as studied by B{\u a}descu and O'Donnell~\cite[Theorem~1.1]{bo}.
Here the promise of a perfectly accepting test lets us use the
single-transition inequality directly. The resulting bound is
linear in $1/\epsilon$.

\begin{corollary}\label{cor:approx}
Suppose some member of a known list of $m\ge1$ bijections is an
isomorphism between two unknown graphs. For $0<\epsilon<1$ one can
return a member with at most $\epsilon\binom n2$ discrepancies, with
probability at least $2/3$, using $O(\log(2m)/\epsilon)$ bit queries.
\end{corollary}

\begin{proof}
For $M=\binom n2>0$, prepare with constant queries the state
\[
 \frac{1}{\sqrt{2M}}\sum_e
        \big((-1)^{G_e}\ket{0,e}+(-1)^{H_e}\ket{1,e}\big).
\]
Use for each map $g$ the projection onto the symmetric subspace
of the involution interchanging $\ket{0,e}$ and $\ket{1,ge}$.
The rejected squared norm is the fraction of discrepancies, since
each disagreeing pair contributes $1/M$.
For any prior on promised inputs take $J$ to be the first correct
map at $X$. With a copy budget of $\lceil 6\ln(2m)/\epsilon\rceil$,
return the first correct map at the observed $Y$, treated as a
hypothetical input. Reversibility and~\eqref{eq:one-step} give
expected loss at $X$ at most $\epsilon/6$. Markov's inequality and
finite-input minimax, as detailed in Section~\ref{sec:minimax},
give the assertion. If $M=0$ any listed map works.
\end{proof}

%% file: matching.tex
\section{Predicting a matching of signs}\label{sec:matching}

A hidden permutation predicts many equalities at once. For example,
if $g$ preserves an adjacency matrix, it predicts equality at
$e$ and $ge$ for every pair $e$. We do not know which equality
to test. We will make a single observation after which the true
pairs have small posterior error in a sum that pays for correcting
predictions. We allow some of the specified equalities to be false.

\subsection{The estimate}

Write $\soft$ for an upper bound suppressing fixed powers of
$\log(2n)$. Entropies use natural logarithms. A \emph{system}
consists of $b=O(n^2)$ sign slots, each in $\{-1,1\}$ and
computable by constantly many input probes, and a random label
$J$ specifying a matching $M(J)$ on the slots. An edge predicts
equal signs. For a law $\mu$ on the inputs, put
\[
           d_\mu(i,j)=\Pr_\mu(x_i\ne x_j),
\]
writing $x$ also for the sign vector of an input. Both polarities
of a slot may be included as distinct slots. We may pad a shorter
system with known signs.

\begin{lemma}[Matching estimate]\label{lem:matching}
Consider at most $\log^{O(1)}(2n)$ systems at a public history.
For each system let $m$ be its expected matching size, $F$ its
expected number of false equalities at the actual input, and
$n^{-20}\le h\le1$ a chosen floor. The labels can depend on the
input and are conditionally independent of the new observation
given the input. For $A\ge1$ there is one observation of mean
charge $O(A)$ giving a common posterior $\nu$ such that in every
system
\begin{equation}\label{eq:matching}
      \E\sum_{(i,j)\in M(J)}\sqrt{d_\nu(i,j)}
          \le\soft\left(F/h+bH(J)/A+hm+n^{-10}\right).
\end{equation}
\end{lemma}

The slot functions and the interpretation of a label can use any
previously visible data. A label need only describe a matching
given those data. In averaging the result over histories one
can upper bound the average conditional entropy by an earlier
entropy of the same label. We prove the lemma in two steps.

\subsection{A state for one distance scale}

At the current posterior $\mu$, let $q$ range over dyadic numbers
from the largest dyadic at most $h^2$ to one. Assign each pair
the least such $q=q_{ij}$ at least $d_\mu(i,j)$. If the minimum
scale exceeds the distance, use that scale. Thus
\begin{equation}\label{eq:round}
     \sqrt{q_{ij}}\le \sqrt{2d_\mu(i,j)}+h,\qquad
     \sqrt{q_{ij}}\ge h/\sqrt 2.
\end{equation}
For $q<1$ take a seed $\omega$ consisting of $1/q$ independent
sign vectors sampled from $\mu$. Partition the slots by their
signatures across the seed. Slots at distance at most $q$ remain
in one cell with probability at least $(1-q)^{1/q}\ge1/4$.
For $q=1$ use a single cell. Let $P_\omega$ be the orthogonal
projection subtracting the mean in each cell. With $p_\omega$
the seed probabilities, put
\begin{equation}\label{eq:scale-state}
 \begin{aligned}
      Rx&=(\sqrt{p_\omega}P_\omega x)_\omega,\quad M=R^*R,\\
      \psi_x&=(f_x,Rx/\sqrt{2b}),\qquad
                 f_x=\sqrt{1-x^*Mx/(2b)} .
 \end{aligned}
\end{equation}
Use a trivial state for an empty system. The matrix $R$ is a
function of the known conditional law. The seed summands in this
definition require no samples from the unknown input.

\begin{lemma}\label{lem:scale-state}
The state in~\eqref{eq:scale-state} has mean feasible charge
$O(\sqrt{q\log(2n)})$. For every matching there is a test whose
loss on this state is between $1/(4b)$ and $1/b$ times the
number of false matched equalities assigned to this scale.
\end{lemma}
\begin{proof}
We have $0\preceq M\preceq I$ and
\begin{equation}\label{eq:small-projection}
      \E_\mu\norm{Mx}^2\le\E_\mu\norm{Rx}^2
                         =O(bq\log(2n)).
\end{equation}
Indeed, for $q<1$ the probability that a given slot shares a cell
with any slot of distance at least $t>0$ is at most $b e^{-t/q}$.
Integrating the minimum of this bound and one gives
$O(q\log(2n))$. Choose a representative per cell by the seed alone.
For an independent input from $\mu$, replacing a sign by its
representative incurs expected squared error four times their
distance. Subtracting the cell mean can only improve the sum of
squared errors. At $q=1$ the norm bound is immediate.

Expand half the squared distance between the real unit vectors
in~\eqref{eq:scale-state}. Using
$f_z^2-f_x^2=(x-z)^*M(x+z)/(2b)$ gives
\begin{align*}
 1-\langle\psi_x,\psi_z\rangle
   =\frac1{2b}\sum_{j:x_j\ne z_j}x_j
       \left((Mx)_j-(Mz)_j+
        \frac{f_z-f_x}{f_x+f_z}\big((Mx)_j+(Mz)_j\big)\right).
\end{align*}
The ratio has a factorization of bounded squared costs, by
$1/\sqrt 2\le f_x,f_z\le1$ and
\[
           \frac1{f_x+f_z}=\int_0^\infty e^{-u f_x}e^{-u f_z}\,du.
\]
To see the price explicitly, distribute the factor $1/(2b)$ by
putting $1/\sqrt{2b}$ on each side. In each term keep the coordinate
of $Mx$ or $Mz$ on its own side. Scale squared costs there by
$1/L$ and on the opposite side by $L$, where
$L=\sqrt{q\log(2n)}$. The other factors have bounded norms.
The charge at $x$ is $O(L+\norm{Mx}^2/(bL))$, of expectation
$O(L)$ by~\eqref{eq:small-projection}. All summands use
\eqref{eq:factor} on slot filters. Substitute physical bit filters
by Lemma~\ref{lem:tests}.

Within each seed summand reject along the normalized differences
of coordinates for the matched pairs assigned to this scale and
lying in a common cell. These directions are orthogonal since the
pairs form a matching. Accept the scalar coordinate. Mean subtraction
cancels between the two coordinates. A false equality contributes
$p_\omega/b$ when it shares a cell and zero otherwise. A true
equality contributes zero. Summing proves the loss assertion.
\end{proof}

\subsection{Reusing the posterior}

Apply Lemma~\ref{lem:posterior} with one type for each system and
scale, and with the preceding tests chosen by the system's label.
Keep the same latent label throughout the iterations. At each
iteration use budgets
\[
         N_q=\left\lceil A/(\sqrt q\,\log^C(2n))\right\rceil
\]
for a sufficiently large fixed $C$. Each actual copy count is
\emph{less than} $N_q$. Thus even when a ceiling is one the
charges fit $O(A)$ over all systems, scales and
$O(\log\log(2n))$ iterations. Lemma~\ref{lem:compose} accounts
for the whole adaptive observation.

\begin{proof}[Proof of Lemma~\ref{lem:matching}]
At a given iteration let $\mu'$ be the new posterior. For one
scale let $F_q$ be the conditional mean false count on the actual
input. Squaring~\eqref{eq:recovery} and using Lemma~\ref{lem:scale-state}
gives
\[
  \E\sum_{\substack{(i,j)\in M(J)\\q_{ij}=q}}d_{\mu'}(i,j)
                        \le O(F_q+bH(J)/N_q)
\]
conditionally on the present public history, using conditional
entropy there. Indeed the loss on an independent posterior draw
uses the original matching and its scales assigned at $\mu$.
Divide by $\sqrt q$, sum and average over histories. By
\eqref{eq:round} we obtain
\[
  \E\sum_{(i,j)\in M(J)}\frac{d_{\mu'}(i,j)}{\sqrt{q_{ij}}}
            \le O(F/h)+\soft(bH(J)/A).
\]
Here $F,m,H(J)$ refer to the law at entry to the lemma.
In particular $\sum_q F_q$ averages to $F$.

Let $S$ be the current expected sum of square roots. The expected
sum of $\sqrt{q_{ij}}$ on the same pairs is at most $\sqrt 2 S+hm$.
Cauchy--Schwarz bounds the new $S$ by the square root of the product
of this last quantity and the preceding right-hand side. Add
$hm+n^{-10}$ to that right-hand side, calling the result $B_0$.
In units of a sufficiently large constant times $B_0$, the new
ratio is at most the square root of the old one if the latter
exceeds one, and at most one otherwise. Initially $S=O(n^2)$ and
$B_0\ge n^{-10}$. After $O(\log\log(2n))$ iterations the ratio is
bounded by a constant, proving~\eqref{eq:matching}.
\end{proof}

\paragraph{Exact partial maps.}
The directed pairs of a partial injection split into at most three
matchings by decomposing paths and cycles and omitting loops.
The coloring can be fixed from the partial injection. Thus
with true equalities, $b=O(n^2)$, $A=n^{3/2}$ and $h=n^{-20}$,
the bound is $\soft(\sqrt n H(J)+n^{-10})$. Later, for systems
that can include false predictions, we use different floors to
balance $F/h$ against $hm$.

%% file: tables.tex
\section{Learning a short description of a symmetry}\label{sec:tables}

In the graph reductions from here through Section~\ref{sec:completion},
$n$ will count \emph{all} vertices, including both sides when we take
a disjoint union. Write $T=n^{3/2}$. The unknown simple graph has
symmetric adjacency matrix $X$ on $V$, with zero diagonal and
possibly some known entries. The prior includes an involution $g$
preserving $X$. We allow the identity as an involution. This is a
label for the analysis. It is unavailable to the observations.

The next goal is to use Lemma~\ref{lem:matching} repeatedly.
Describing $g$ initially takes $O(n\log n)$ bits. We can shorten
that description if we know small cells in which most vertices
must land. We record the images of vertices leaving their cells
and enough extra information to make any two remaining choices
agree up to a symmetry on a large induced graph. The agreement
must hold on \emph{every} input compatible with the public record,
since the posterior test compares rows on such inputs.

\subsection{Cells, larger lists and labels}

Let the public domain $D_0\subseteq V$ be partitioned into cells
of size at most $r$. Write $L(i)$ for the cell of $i$. We also
have directed lists $B(i)\subseteq V$ of size at most $R$ for
$i\in D_0$. We assume $1\le r\le n^{1/4}$ and $nrR=O(T)$.
For an involution $a$ on $V$ put
\[
      U_a=\{i\in D_0:a(i)\notin L(i)\},\qquad
      W_a=\{i\in U_a:a(i)\notin B(i)\}.
\]
Call $U_a$ the holes of $a$. Write $k=\E|U_g|$, $\ell=\E|W_g|$.
The larger lists need not contain the cells.

\begin{lemma}[Table scan]\label{lem:tables}
For $0<p\le1$, at mean charge $O(T)$ we can obtain a public
transcript $\mathcal T$, a union $H$ of whole cells to be set
aside, and surviving candidates with a public label rule $J(a)$.
Every true involution survives. The label includes $U_a$ and
$a|_{U_a}$. With entropy denoted by $\mathsf H$ here,
\begin{equation}\label{eq:table-label}
       \E|H|\le r\ell/p,\qquad
       \mathsf H(J(g)\mid\mathcal T)
             \le O((1+k)\log(2n)+pnr).
\end{equation}
For two survivors $a,b$ of the same label, $s=ba^{-1}$ preserves
every cell setwise and preserves $X$ on $D^2$ for every input
giving this transcript, where $D=D_0\setminus H$. In particular
if $b$ represents the true label then on the true input
\begin{equation}\label{eq:representative}
           X_e=X_{be}\qquad(e\in D^2\ \text{or}\ be\in D^2).
\end{equation}
Here permutations act on both coordinates of a pair.
\end{lemma}

\subsection{The comparisons}

Start with all involutions as candidates. Delete a candidate as
soon as it maps a known position to a position known to have the
opposite value. In addition to holes and their images, the labels
contain the values of certain real linear forms on the matrices
\[
          (P_a)_{ij}=\ind\{i\in D_0\setminus U_a,\ j=a(i)\},
                         \qquad i,j\in D_0 .
\]
An involution permutes the nonholes in each cell. Thus $P_a$ is
supported on nonhole rows and columns, and the space of matrices
supported within cells has dimension at most $nr$. Initially
there are no forms.

For equal-label survivors $a,b$ the product $ba^{-1}$ fixes
their common holes pointwise. For $i$ a hole, $b(a(i))=b(b(i))=i$,
even if $a(i)$ is outside $D_0$. Hence each such product preserves
every cell. Let $K\le\Sym(D_0)$ be generated by their restrictions
to $D_0$. This group only shrinks as candidates disappear or labels
acquire new coordinates.

Before each new observation, set aside every remaining cell
containing an $i$ with current posterior probability greater than
$p$ of belonging to $W_g$. Add these whole cells to $H$. Charge
one qualifying vertex per newly removed cell. Its conditional
indicator mean just before removal is greater than $p$, and a
vertex is charged at most once. Taking expectations gives the
first inequality of~\eqref{eq:table-label}. We keep the original
domain for the group and the labels.

A \emph{table} consists of the unordered pairs between two cells,
or within one cell. Order the tables once. For each unprocessed
table outside $H$ reserve as many slots as positions. Use them
for comparisons along spanning trees of the current $K$-orbits
in that table, leaving unused slots blank. Each comparison tests
the XOR of two input bits. Observe the first inequality over all
remaining slots, freezing the group and slot rules during this
observation. If none exists, stop. The complete unmarked tables
just traversed stay invariant under every later group. At a mark,
check removals again, read the entire marked table if still present,
and check removals after the read. A table meeting $H$ can be skipped
permanently. Otherwise we resolve the table as follows.

\subsection{Resolving a marked table}

Enforce the candidate deletions on all known positions. If there
is a violation on the table by $K$, some generator $s=ba^{-1}$
from equal-label survivors violates $X_e=X_{se}$ there, since
the preserving permutations form a subgroup.

If both ends of $e$ are nonholes then $a^{-1}e=b^{-1}(se)$ is in
the same table. Its known bit disagrees with one of the two known
bits, which would have removed a candidate. If both ends are holes
the product fixes $e$. Thus $e=\{i,u\}$ with hole $i$ and nonhole
$u$. Set $j=a^{-1}(u)$, a nonhole in the same cell as $u$, so
$b(j)=s(u)$.

Record the linear form
\begin{equation}\label{eq:form}
                        (XP-PX)_{ij}
\end{equation}
on the matrix variables supported within cells, restricting $X$
to $D_0^2$. Its coefficients are known from the table. On
$P_a,P_b$ it takes the two different values $X_{i,u},X_{i,s(u)}$
since row $i$ is omitted. Therefore it is independent of every
previously recorded form jointly, as the two matrices agree on
all of them. At most $nr$ forms can ever be added.

Just before adding the form, $i,j$ are both outside $H$ at the
latest removal check. Append, as a single deterministic observation,
the reads
\[
             X_{w,j}\quad(w\in B(i)),\qquad
             X_{i,w}\quad(w\in B(j)).
\]
Keep the form even if these answers eliminate a candidate or cause
another removal. Return to the removal check and resolve the table
until it is invariant or meets $H$. Resume the ordered scan only
on \emph{later} tables.

\subsection{Cost and recovery of the label}

We finish Lemma~\ref{lem:tables} by accounting separately for the
number of searches and the description of the correct candidate.

\begin{proof}[Proof of Lemma~\ref{lem:tables}]
A search with a mark causes either an enlargement of $H$ or a
strict reduction of $K$. Indeed, unless set aside, the marked
table failed for the old group and passes for the new one. There
are at most $n$ enlargements and fewer than $2n$ strict reductions
by Babai's bound on subgroup chains~\cite{bab}. Cameron, Solomon
and Turull~\cite[Theorem~1]{cst} give the exact maximum. The total number of slots through the first
marks and the last empty search is at most $n^2$, since a table
is searched at most once. By Lemma~\ref{lem:tests} and
Cauchy--Schwarz the search charge is $O(\sqrt{n\cdot n^2})=O(T)$.
Reading marked tables costs $O(nr^2)$ and the additional reads for
forms cost $O(nrR)$.

To describe the true label given the transcript, describe the
number of holes, their names and images in expected length
$O((1+k)\log(2n))$. A true involution cannot have been deleted.
For $P_g$, the form~\eqref{eq:form} vanishes when neither index is
a hole by commutation of $X$ with the true permutation matrix, and
when both are holes the two terms vanish separately. For precisely
one hole, say $i$, it is $X_{i,g(j)}=X_{g(i),j}$. With a hole at
$j$ it is $-X_{g(i),j}=-X_{i,g(j)}$. If the hole image lies in its
larger list this value is known from the extra reads. Otherwise
one more bit suffices, and the decoder knows exactly when this bit
is required. At form selection the conditional probability of
needing it is at most $2p$. Summing over the adaptively selected
forms bounds the expected description length and proves the
entropy bound. The probability used here is the one at selection
time, before the extra reads.

The final group preserves each remaining table on every compatible
input, by the scan answers and the whole tables read. In particular
$s=bg^{-1}$ preserves $D$ and $X$ on $D^2$. When $be\in D^2$,
also $ge=s^{-1}be\in D^2$, so $X_e=X_{ge}=X_{be}$ at the input
where $g$ is true. Apply this implication to $be$ and use
$b^2=1$ for the other case of~\eqref{eq:representative}.
\end{proof}

%% file: rows.tex
\section{Reducing the unknown matrix to short registers}\label{sec:rows}

We now alternate two operations. We use a short description of
a symmetry to predict row comparisons. The row comparisons give
a new partition into cells and an even shorter description of the
surviving symmetry. A row leaving the partition is represented by
pointers to other bits and some errors. In the end every pointer
can be followed to a single original address.

\subsection{The output and the invariant}

A register is a public list of original bit addresses. Its values
can still be unknown, and any one of them can be used repeatedly.
Write $X_{f(e)}$ for the bit at the address chosen by the public
index $f(e)$ in a register.

\begin{proposition}[Row reduction]\label{prop:rows}
Fix positive exponents in the order
\[
               z_1,\ m_1,\ z_2,\ m_2,\ z_3,\ m_3<1/12
\]
with each successive ratio at least $100$. There is an ideal
observation of mean charge $O(T)$ with the following output.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A public set $D$ and a public subgroup $G\le\Sym(V)$
preserving $D$ and the induced graph on $D$ on every compatible
input. The probability of an observable abort or of $g\notin G$
is $o(1)$.
\item A public partition of the remaining unordered pairs into at
most $n^{2-z_1/2}$ raw addresses and three further sets. On set $i$
there is a register of length at most $n^{2-m_i/2}$ with public
indices and public bits $c_e$ such that
\begin{equation}\label{eq:rows-output}
      X_e=c_e\oplus X_{f(e)}\oplus Y_e,\qquad
      \E\sum_{e\ \text{in set }i}Y_e=O(n^{1+12z_i}).
\end{equation}
On abort take the sets empty.
\end{enumerate}
\end{proposition}

In particular the bits $Y_e$ are computable with two original
bit probes. We first construct the public information in a round
and explain the removal of rows. We prove~\eqref{eq:rows-output}
after analyzing all rounds.

At the start of the first round put $D=V$, $J=g$, $b=g$ and $t=0$.
In general $D$ is the current domain and $\mathcal T$ the public
record. A hidden label $J$ and an involution $b=b(J)$ chosen by
a public representative rule satisfy
\begin{align}
  H(J\mid\mathcal T)&\le \soft(n^{1-t}),\qquad 0\le t\le1,
                                                  \label{eq:roundH}\\
  X_e&=X_{be}\quad(e\in D^2\ \text{or}\ be\in D^2)
                   \quad\text{at the true input}. \label{eq:roundX}
\end{align}
Moreover, the product $bg^{-1}$ formed at the true pair preserves
$D$ and $X$ on $D^2$ on \emph{every} compatible input.
At most $L$ vertices of $D$ have $bv\notin D$, where $L=0$ initially
and $L=\lceil n^{1-z_2/2}\rceil$ thereafter. For each $v\in D$
either $bv=gv$ or both values belong to a common previous small cell
of size at most $n^{m_{\rm old}}$. Take $m_{\rm old}=0$ initially.

\subsection{A posterior distance between rows}

Use Lemma~\ref{lem:matching} on signs $(-1)^{X_e}$ of directed
positions, including the known diagonal. Give it budget $T$ and
floor $n^{-20}$. The indicated subset of the comparisons
in~\eqref{eq:roundX} is a partial injection specified by $J$ and
has no false equalities at the true pair. At the new posterior
put $d(e,f)=\Pr(X_e\ne X_f)$, with the conditioning implicit.
The matching estimate and~\eqref{eq:roundH} give
\begin{equation}\label{eq:roundd}
       \E\sum_{e\in D^2\ \text{or}\ be\in D^2}\sqrt{d(e,be)}
                    \le\soft(n^{3/2-t}).
\end{equation}
We use two kinds of neighborhood at this same posterior, one for
positions and the other for entire rows.

Give two vertices outside $D$ weight $c(v,w)=0$. Otherwise put
\begin{equation}\label{eq:trim}
       c(v,w)=\frac1n\min_{\pi:A\to B}
                     \sum_{j\in A}\sqrt{d((v,j),(w,\pi j))},
       \quad A,B\subseteq D,\quad |A|=|B|\ge |D|-L ,
\end{equation}
minimizing over bijections between the indicated subsets. These
symmetric weights define a shortest-path pseudometric $\rho$ on $V$.
For $c(v,bv)$ use the matching given by restricting $b$ to
$D\cap b^{-1}D$. When either row lies in $D$ every term is included
in~\eqref{eq:roundd}, which explains why the condition on $be$ is
needed there. Also $c(gv,bv)=0$. If both rows lie in $D$ then
$bg^{-1}|_D$ matches their columns with zero error on every input
in the posterior, even with a different hidden involution. Otherwise
both rows lie outside $D$. Thus
\begin{equation}\label{eq:rho}
                \E\sum_v \rho(v,gv)\le\soft(n^{1/2-t}).
\end{equation}

Here are the fine and coarse parameters for the two operations.
The larger initial gain will make all subsequent trimmings cheap.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Round & Fine $(z,m)$ & Coarse $(y,a)$\\
\midrule
First & $(z_2,m_2)$ & $(z_3,m_3)$\\
Later & $(z_1,m_1)$ & $(z_2,m_2)$\\
\bottomrule
\end{tabular}
\end{center}
Set $R_u=n^{-1/2+u}$. For every departing row store a description
on all columns of its current domain, including columns departing at
the same time. A slot may be omitted, terminate at an original bit,
or compare two original bits. In the last case we initially store
only their addresses. A rate $u$ on a comparison will set the allowed
prediction error. Both operations below use the original $D$ of the
round for their columns.

\subsection{Covering positions and obtaining larger lists}

Call $e\in D^2$ sparse for this operation if its neighborhood
\[
            \mathcal N(e)=\{f\in V^2:\sqrt{d(e,f)}\le R_y\}
\]
has size less than $n^a$. There exist $O(n^{2-a}\log(2n))$
positions meeting every nonsparse neighborhood, by independent
uniform sampling and a union bound. Find such a set by free
computation and put its positions into a terminal register.

Remove as coarse every row having fewer than $n^{1-y/2}$ sparse
positions on columns $D$. Omit those positions. Compare each other
slot directly to a chosen center in its neighborhood, at rate $y$.
The sum of square-root error probabilities of these comparisons in
one row is at most $nR_y$. Give these rows their formulas first.

For every remaining row $v$ let $P_v$ be its sparse positions. Put
$w$ in a list $B_0(v)$ if for at least half the $e\in P_v$ a
member of $\mathcal N(e)$ has first coordinate $w$. Counting
incidences gives $|B_0(v)|\le 2n^a$. If $bv$ is missing, then
the row contributes at least $|P_v|R_y/2$ to~\eqref{eq:roundd}.
Enlarge the list by the entire previous small cell of each member
that has one. The new list $B(v)$ has width at most
$2n^{a+m_{\rm old}}$ and $gv\notin B(v)$ implies
$bv\notin B_0(v)$. The expected number of these misses is at most
\begin{equation}\label{eq:big-miss}
                 \soft\left(\frac{n^{3/2-t}}{n^{1-y/2}R_y}\right)
                     =\soft(n^{1-t-y/2}).
\end{equation}

\subsection{Partitioning the rows and keeping short paths}

For the second operation we use the random metric partition of
C\u alinescu, Karloff and Rabani~\cite{ckr}, in the single-scale
form of Fakcharoenphol, Rao and Talwar~\cite{frt}. Partition
\emph{all} of $V$ using $\rho$. Choose a uniform radius in
$[R_z,2R_z]$ and a uniform random ordering of the centers in $V$.
Assign each vertex to the first center within that radius. This
gives a finite mixture of partitions. Each cell has diameter at
most $4R_z$. Two vertices at distance $s$ are separated with
probability at most $O(s\log(2n)/R_z)$. Indeed, sort centers by
their minimum distance to the two vertices. The center of rank $j$
can separate them only in a radius interval of length at most $s$
and only if it precedes the first $j-1$ centers in priority. Sum
the resulting harmonic bound.

Retain only cells of size less than $n^m$ contained in $D$ and
disjoint from the newly coarse rows. Their union $D'$ is the next
domain before the table scan. These cells give small lists $L'(v)$.
Each retained $v$ also has the list $B(v)$ above. For $v\in D'$
a miss of its small list requires a separation. By~\eqref{eq:rho}
the expected miss count is
\begin{equation}\label{eq:small-miss}
        k=\E|\{v\in D':gv\notin L'(v)\}|
                   \le\soft(n^{1-t-z}).
\end{equation}

Call rows of $D\setminus D'$ still awaiting formulas fine rows.
Put $r=\lceil n^m\rceil$. Each fine row has a path of weight at
most $4R_z$ to an exterior or newly coarse row, or has at least $r$
vertices within that weight. A path of at most $r$ edges to an
exterior or newly coarse row suffices immediately. In all other
cases there are at least $r$ vertices reachable within weight
$4R_z$ by paths of at most $r$ edges. Indeed, any longer simple
path gives that many distinct prefixes. This argument also applies
if a shortest simple path to a member of the ball is long.

Choose $O(n^{1-m}\log(2n))$ center rows meeting all the latter
sets, again by uniform sampling for existence. For each fine row
choose a path of the indicated weight and length to a designated
destination. Stop the entire row at the first exterior or newly
coarse vertex if one occurs. For an unstopped path ending at a
chosen center, allocate that center row of terminal bits at rate
$z$, independently of any later description of that row.

Compose the minimizing partial matchings in~\eqref{eq:trim} along
the path. Each step takes the surviving columns injectively into
$D$ and drops at most $L$ columns. Every step has its source row
in $D$. There are at most $rL$ omissions in the starting row.
Each surviving column now points to a slot in \emph{one common
destination row}, already stored if the path stopped early.
For destination $w$ and composed partial injection $\pi$, store
these direct comparisons at rate $z$. They satisfy
\begin{equation}\label{eq:trimcost}
        \sum_{\text{surviving }j}
                \sqrt{d((v,j),(w,\pi j))}\le 4nR_z .
\end{equation}
Indeed, $\sqrt d$ obeys the triangle inequality. The tracked
columns are distinct at each step, so the step charges at most
$n$ times its weight in~\eqref{eq:trim}. Only two original
addresses are needed per comparison, regardless of the path length.

\subsection{Passing to the next round}

The gain in~\eqref{eq:small-miss} sets the next exponent
$t'=t+z$. If $t'>1$, stop as described below. Otherwise, in the
analysis only, replace $g$ by the identity when the number of
its current small-list misses exceeds $\lceil n^{1-z_2/2}\rceil$.
By~\eqref{eq:small-miss} and $t'\ge z_2$, this costs probability
$\soft(n^{-z_2/2})$. It can only decrease the number of holes
and the number of holes also missing the larger list. Use the
resulting law in future posterior calculations, without
conditioning on retention.

Apply Lemma~\ref{lem:tables} on $D'$ with cells $L'$, larger
lists $B$ and $p=n^{-t'-m}$. Its cost requirements follow from
$m+a+m_{\rm old}<1/2$. By~\eqref{eq:table-label},
\eqref{eq:big-miss} and~\eqref{eq:small-miss} the new hidden label
and the union $H$ of cells set aside satisfy
\begin{align}
  \mathsf H(J\mid\mathcal T_{\rm new})
      &\le O((1+k)\log(2n)+pn^{1+m})
                            \le\soft(n^{1-t'}), \label{eq:gain}\\
  \E|H| &\le\soft(n^m n^{1-t-y/2}/p)
                      =\soft(n^{1+2m+z-y/2}). \label{eq:setaside}
\end{align}
Here the factor from $\lceil n^m\rceil$ is absorbed in constants.
Choose any surviving involution of each label by a fixed rule.
Put $D=D'\setminus H$. Lemma~\ref{lem:tables} gives
\eqref{eq:roundX} and the required product action. Nonholes in $D$
remain within their small cells, and the two permutations agree
on holes. Thus the bound $L$ on exits and the small-cell assertion
also hold. Use $m_{\rm old}=m$ and $t=t'$ in the next round.

Store each row in $H$ on every column of $D'$ as its own terminal
bits of rate $z_1$. These removals precede the next round. Only
later fine rows can point to them. There is one first round and
$\lfloor(1-z_2)/z_1\rfloor+1$ later rounds, independent of $n$.
Since $y/2-2m-z>2m_1$, summing~\eqref{eq:setaside} and using
Markov's inequality shows that more than $n^{1-2m_1}$ total
vertices set aside have probability $o(1)$. Declare an observable
abort in that case, equivalently analyzing the earlier steps without
an abort and discarding the result on that event.

\paragraph{The last domain.}
At the first $t'>1$, the strict fixed margin in~\eqref{eq:small-miss}
gives probability $o(1)$ of any small-list miss. On $D'$ start
with the group of all permutations preserving the final small
cells setwise. Use the ordered table scan of
Section~\ref{sec:tables}. At a first disagreement on an orbit
read its whole table and intersect the current group with the
stabilizer of that table's known bits. The group strictly shrinks
and all passed tables remain invariant. There are $O(n)$ strict
reductions by~\cite{bab,cst}. Total length through the marks is at most
$n^2$, hence the first-mark charges total $O(T)$. Whole-table
reads cost $O(n^{1+2m})$. Multiply the resulting group by the
unrestricted symmetric group on the exterior to get $G$ on the
final domain $D=D'$. A true involution with no final miss and no
earlier replacement belongs to it.

\subsection{Direct pointers and reuse of a comparison}

We finish the proof by bounding omitted positions and correcting
errors with their actual multiplicities. An early bound on the
error of one comparison by itself would be insufficient, since a
later observation can make this comparison especially useful.

\begin{proof}[Proof of Proposition~\ref{prop:rows}]
At the insertion of each direct comparison of rate $z_i$, omit it
if its conditional error probability exceeds
$\theta_i=n^{-1+4z_i}$. In each row~\eqref{eq:trimcost} or the
coarse-row bound allows at most $O(n^{1-z_i})$ such omissions,
by dividing the row sum by $\sqrt{\theta_i}$. The trimming
allowance $rL$ is zero initially and $O(n^{1+m_1-z_2/2})$
thereafter. The other coarse omissions are fewer than $n^{1-y/2}$
in a row. Thus each row omits $O(n^{1-z_1})$ columns in total.

For an unordered position outside the final induced graph use
the formula of the endpoint leaving first. Order events by actual
removal, distinguishing the coarse rows, fine rows and cells set
aside in the table scan. Break ties only within a simultaneous
event. Keep the directed formula thereafter. Every destination in
an earlier row is available, since its column was in the domain
when that row departed. In particular we keep both directed
descriptions when rows leave at the same time. For example, a fine
row pointing into a just removed coarse row can still use a column
that left in that same coarse removal.

Make the position raw if any prescribed slot in its chain was
omitted. From a fixed starting row, all surviving columns at any
one step enter the same row and are still distinct. The only possible
loss of injectivity is at a coarse terminal step, after which there
is no further row. Each step therefore loses $O(n^{1-z_1})$
starting columns at most. Each chain of stored comparisons has
length bounded by the fixed number of removal events. Thus the raw
set has size $O(n^{2-z_1})\le n^{2-z_1/2}$ for sufficiently large
$n$, irrespective of how many other starting rows reach a slot.

Along a remaining chain the rates are nondecreasing. Later fine
rows have rate $z_1$, the initial fine rows have rate $z_2$, and a
coarse row always ends in its own register. The center counts and
the cap on vertices set aside give lengths
$O(n^{2-m_i}\log(2n))\le n^{2-m_i/2}$ for sufficiently large $n$.

Each retained direct comparison has a discrepancy bit $Z$ testing
its two original addresses. By the insertion rule
\[
                    \E\sum_{\text{rate }z_i} Z\le n^2\theta_i .
\]
This counts each stored comparison, including auxiliary directions,
once. At the final history before any correction reads, select
\emph{all} such $Z$ with posterior probability above
$\theta'_i=n^{-1+12z_i}$. Read these bits at reciprocal squared
prices $\sqrt{\theta'_i}$ on a zero and $1/\sqrt{\theta'_i}$ on a
one. The expected number selected is at most
$n^2\theta_i/\theta'_i$, so the mean charge per rate is
\[
                    O(n^2\theta_i/\sqrt{\theta'_i})
                                    =O(T n^{-2z_i}).
\]
All chains and their multiplicities are fixed before these reads.
For a position ending in register $i$, combine every learned
discrepancy on its chain into $c_e$. The remaining XOR is $Y_e$.
Before the batch each unselected discrepancy on this chain has
probability at most $\theta'_i$, since its rate is at most $z_i$.
A union bound on the bounded number of steps gives expected total
residual $O(n^2\theta'_i)$ on that register. We use no marginal
probability bound after the batch. Together with the constant number
of observations and scans this proves both assertions.
\end{proof}

%% file: registers.tex
\section{Replacing the registers by a public template}\label{sec:registers}

A short register need not be short enough to read. Instead, we will
combine entries whose relative signs can be learned cheaply. A class
of entries which is unlikely to move can be fixed as a set in the
permutation group. Its common unknown sign then cancels in every
comparison. Other classes will be attached to a public value or to
another register. This section controls the information needed to
predict such attachments and the effect of using one attachment
many times.

\subsection{The comparison we preserve}

Let $G$ act on $\Omega$, where $|\Omega|\le n^2$ and
$\log|G|=O(n\log n)$. Now use $X$ for a word of signs, with a
latent stabilizer $g\in G$. Partition $\Omega$ into a fixed number
$l$ of parts, called tiers. They need not be invariant. On tier
$i$ suppose
\begin{equation}\label{eq:tier}
         X_e=B_e(-1)^{Y_e},\qquad B_e=s_e\,x_{i,j(e)} .
\end{equation}
The signs $s_e$ and indices $j(e)$ are public. The register signs
$x_{i,j}$, actual signs $X_e$ and residual bits $Y_e$ can each
be tested with constantly many original probes. We allow repeated
slots and arbitrary dependencies. The group, domain and public
data can come from an earlier history.

\begin{proposition}[Eliminating registers]\label{prop:registers}
Suppose tier $i$ has register length at most $n^{2-\delta_i}$,
and
\begin{equation}\label{eq:rates}
 \begin{gathered}
     \E\sum_{e\ \text{in tier }i}Y_e=O(n^{1+t_i}),\\
     0<\delta_1\le\cdots\le\delta_l\le1/2,\qquad
     0<t_1\le\cdots\le t_l,\qquad 1000\cdot72^l t_i<\delta_i.
 \end{gathered}
\end{equation}
At mean charge $o(T)$ we can obtain a public subgroup $H\le G$,
a public template $C$ and residual bits $Z$ queryable with
constantly many probes, with
\begin{equation}\label{eq:template}
\begin{gathered}
     \Pr(g\notin H)=o(1),\qquad \E|Z|=O(n^{1+72^l t_l}),\\
     X_e X_{ae}=C_e C_{ae}(-1)^{Z_e+Z_{ae}}
                  \qquad(e\in\Omega,\ a\in H).
\end{gathered}
\end{equation}
The comparison identity holds on every compatible input.
\end{proposition}

Raw positions can use their own bits as a register with zero
errors. In the application there are four tiers, starting with
these raw positions. We dispose of them in order of increasing
$\delta_i$.

\subsection{Two information bounds}

The first estimate bounds the entropy of several sets moved
by the same random permutation. We need a bound independent
of both the sizes of the sets and the number of occurrences of
any register sign.

\begin{lemma}[Images of a coloring]\label{lem:packing}
Let a finite group $G$ act on $M$ coordinates with a binary
coloring $c$. Let $a$ be any random group element. If
$\Pr((ac)_i\ne c_i)\le q$ for every coordinate $i$, with
$(ac)_i=c_{a^{-1}i}$, then for $0<\xi<1/2$,
\[
                 H(ac)\le O(q\log(M/\xi)\log|G|)+\xi .
\]
\end{lemma}
\begin{proof}
The assertion is immediate for $q=0$. Otherwise take
$k=\max(1,\lfloor1/(8q)\rfloor)$ independent copies $a_i$
and put $V_j=a_j\cdots a_k c$. Undoing the known prefix in
each chain-rule summand and using independence gives
\[
     \log|G|\ge H(V_1)=\sum_{j=1}^k I(a_j;V_j).
\]
For $W=a_jc$ each coordinate of $V_j$ differs from that of
$W$ with probability at most $(k-j)q\le1/8$ even conditional
on $a_j$. Follow the inverse images of that coordinate through
the suffix and use independence at each step. The same bound
holds given all of $W$.

Now $I(a_j;V_j)\ge I(W;V_j)\ge\sum_i I(W_i;(V_j)_i\mid W_{<i})$.
Given a prefix of $W$ let $v$ be the minority probability of
$W_i$. When $v>0$ the two conditional output laws at $i$ have
total variation distance at least $3/4$, since each puts at least
$7/8$ on the correct value. Their distances to their mixture
are that distance times the respective opposite probabilities.
Pinsker's inequality thus gives mutual information at least
$2v(1-v)(3/4)^2=\Omega(v)$. The entropy of the symbol is at most
\[
           v\ln(\mathrm e/v)\le v\ln(M/\xi)+\xi/M ,
\]
by maximizing $v\ln(\mathrm e\xi/(Mv))$. Average over prefixes
and sum over coordinates to get
$H(ac)\le O(\log(M/\xi)) I(a_j;V_j)+\xi$ for every $j$.
Average over $j$, using $1/k\le16q$.
\end{proof}

The second estimate pays for positives we might miss when
sampling a set of addresses chosen by a hidden label.

\begin{lemma}[One pass]\label{lem:onepass}
At a visible history let a hidden label $J$ specify a set of
positions of expected size $m'$. Visit the bits in a fixed order.
Read each bit whose conditional probability of one is at least
$\theta$, and read each other bit independently with fresh
probability $p>0$. Record these coins and answers. For any $a>0$
the expected number of unread ones in the specified set is at most
\begin{equation}\label{eq:pass}
                  \frac{\mathrm e^a\theta m'+H(J)/p}{a}.
\end{equation}
Positions can be discarded from that set after the pass.
\end{lemma}
\begin{proof}
Just before a low-probability decision put
$v=\Pr(Y_e=1\mid\text{past})$, and let $w$ be the same marginal
given also $J$. Maximizing $aw-D_{\rm KL}(w\Vert v)$ for
Bernoulli laws gives
\[
        aw\le\ln(1+(\mathrm e^a-1)v)+D_{\rm KL}(w\Vert v)
                   \le \mathrm e^a\theta + D_{\rm KL}(w\Vert v).
\]
Sum the first term over low positions in the set. Membership is
determined given the label and the initial data. Enlarge the
nonnegative divergence sum to all low positions. The expected
divergence times $p$ is the information in this masked read about
$J$ conditional on the past. The chain rule bounds the total
information by $H(J)$. We have bounded even the expected number
of \emph{all} low positives there. A subsequent deletion can
only reduce the count.
\end{proof}

The lemma requires the full set before the pass. It does not
assert the same bound for a new set chosen using the answers.

\subsection{One elimination and its movement probabilities}

Eliminate the first remaining tier. Write $\delta,t_0$ for its
current saving and error exponent and $t_j$ for the current
exponents of the later tiers. We will have $1000t_0<\delta$,
$t_0\le t_j$ and $t_j<1/100$. Keep earlier public positions
among the first-tier positions with their residuals, and exclude
positions already fixed as sets in earlier eliminations.
On this domain~\eqref{eq:tier} represents $X$ exactly.

Group the first-tier positions whose $B$ uses the current register
into classes with known relative signs of $B$, initially by
register index. The representative of each class is one original
register sign $x_i$ of this tier. Positions with public $B$ from
earlier eliminations act from the start as retired positions with
a single constant representative $+1$. We include their residuals
in the first-tier pass. They never enter a movement bucket.
On doubled positions $(e,\pm1)$ use $A_i$ for the occurrences
$(e,s)$ with $sB_e=x_i$ by this formal relation. Write $-A_i$
for the opposite occurrences. Permutations leave the extra
coordinate unchanged.

Each register class starts active. A retired class has a public representative
or an exact or approximate signed expression in a later register.
Keep its actual representative and all relative signs available.
Every subsequent comparison to this class uses the original
representative, even if its expression was approximate. Thus a
class joining it can learn an actual ratio. An approximation at one
root can gain many further occurrences, but no chain of approximations
is needed. The $Y_e$ used throughout this elimination are the
original errors relative to $B$.

Condition on the visible data at the start of one stage. On active
indices put
\[
           p_i=\Pr(gA_i\ne A_i),\quad u=\sum_i p_i,\quad U=u+n^{-5}.
\]
Use dyadic buckets $q/2<p_i\le q$ down to a last upper endpoint
in $[n^{-40}/2,n^{-40}]$, including all smaller probabilities
there. In a nonempty bucket set
\begin{equation}\label{eq:bucket}
 b_q=\min(n^{2-\delta},2U/q)=n^{2-r},\quad
 \lambda_q=n^{-1/2+r-\delta/3},\quad A=n^{3/2-\delta/8}.
\end{equation}
Here $r$ depends on $q$. We have $r\ge\delta$, $q\le2U/b_q$
and at most $b_q$ indices in this and higher buckets combined.
At the final bucket $2U/q\ge n^{2-\delta}$.

Let $J_q$ specify the sets $gA_i,g^{-1}A_i$ for every index in
this bucket. We claim
\begin{equation}\label{eq:bucketH}
                      H(J_q)=\soft(qn+n^{-50}).
\end{equation}
Apply Lemma~\ref{lem:packing} on copies of the address set, with
the indicator of $A_i$ on copy $i$. There are at most $2n^4$
coordinates and every coordinate changes with probability at most
$q$, since the whole indicator is fixed whenever $gA_i=A_i$.
Take $\xi=n^{-50}$, repeat for $g^{-1}$ and sum.

Let $D_q$ be the union of the underlying positions of the moved
classes in this bucket and their images and preimages. It is
determined by $J_q$ and has expected size at most $3qn^2$.
For each index here and each later tier $j$ select \emph{one
contact} if possible, a signed occurrence there in $gA_i$ or
$g^{-1}A_i$, by a fixed rule. These choices too are specified
by $J_q$ before any further observations. In this bucket and tier
there are at most $u$ contacts in expectation since each implies
movement. Each target position occurs at most twice, once in each
direction.

Read the representatives of buckets with $r\ge1/2+\delta/3$
and retire them as public. This costs
$\soft(n^{3/2-\delta/3})$. They can still be targets for the
other buckets.

\subsection{Reading some residuals}

For each tier of current exponent $t$, visit the residual bits
once in a fixed order. With $\theta=n^{-1+4t}$, read every bit
of current marginal at least $\theta$. Otherwise read it with
fresh probability $p=n^{-2t}$. Record the masks and answers.
Using reciprocal weights, high reads cost at most $O(1/\sqrt\theta)$
per expected hit. Low reads use squared prices $n^{-1/2},n^{1/2}$
on zero and one. Over the joint law their combined mean charge is
\[
           O\big(n^{1+t}/\sqrt\theta
                     +p(n^{3/2}+n^{3/2+t})\big)=O(Tn^{-t}).
\]
Here and for later charges depending on total residual mass we
average over the stage-start data. For the movement estimates below we condition on those same
stage-start data.

Read the representative of every still active first-tier class
with a learned positive, retiring it as public. This costs
$O(n^{1+t_0})$ in mean. In predictions apply the correction $-1$
on learned positives in every tier. The surviving active classes
have unchanged signed descriptions. Conditional on the stage start,
Lemma~\ref{lem:onepass} with $a=1$ bounds the expected unread
positives on first-tier positions of $D_q$ and at retained later-tier
contacts respectively by
\begin{align}
  F_0&=\soft(qn^{1+4t_0}+n^{-45})
         \le\soft(U n^{-1+r+4t_0}+n^{-45}), \label{eq:F0}\\
  F_j&=\soft(n^{-1+4t_j}U+n^{2t_j}(qn+n^{-50})) \notag\\
     &\le\soft\big(U(n^{-1+4t_j}+n^{-1+r+2t_j})+n^{-45}\big).
                                                      \label{eq:Fj}
\end{align}
Indeed, use the full contact set specified before the pass, counting
each target at most twice. Later retirements can discard contacts.
Intervening observations do not increase the mean conditional
entropy in~\eqref{eq:bucketH}.

\subsection{Turning contact information into matchings}

For a proposed $g$ each signed occurrence $(f,s)\in g^{\pm1}A_i$
predicts $x_i=sX_f$ up to the source residual. The occurrence
and the class suffice to specify this prediction without knowing
which position maps to $f$. On active classes the learned
corrections are zero. When predicting by $B_f$ with a learned
correction, failure at the true map requires an unread positive
at source or target.

Use three kinds of systems, keeping both polarities of slots as
needed. We describe the links for an individual proposed map
before applying Lemma~\ref{lem:matching}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Within the first tier.}
Include links between distinct still active classes in the lower
of their two buckets, and links to public or retired first-tier
positions in the active bucket. Use both directions of the
permutation. When the lower bucket is the target's, read the
relation from its reverse image. Use the actual representatives
with a constant slot for public signs. Each failed comparison
at the true map charges an unread positive in $D_q$ with bounded
multiplicity, since the map is a permutation.
\item \emph{Later tier with $r\ge8t_j$.}
Use the preselected contacts for still active indices of this
bucket, predicting by the signed later slot with its known
correction. The graph consists of stars centered on later slots.
The expected false count is $O(F_0+F_j)$.
\item \emph{Later tier with $r<8t_j$.}
Use the same contacts but compare directly to $X_f$ in a register
of length $O(n^2)$. Separate the two directions into matchings,
using distinct slot types on the two sides. The expected false
count is $O(F_0)$.
\end{enumerate}

In (i) choose a tree in every connected component on active indices
and one incident external edge per component when available.
Choose one sign on parallel edges. Several components meeting the
same external vertex form a single tree. In (i) and (ii), in each
tree traverse in depth-first order and take a path through the
vertices in order of first visits, with predicted signs along the
connecting walks. A false path link requires a false traversed
edge. Each tree edge was traversed at most twice. Split alternate
links into two matchings. This preserves connectivity and changes
the false bounds by at most a constant.

Each path edge has at least one active endpoint since there is at
most one external vertex per tree. All active endpoints have original
bucket at least $q$. Each incident active index was moved at stage
start, so the expected size of every matching at the true map is
$O(u)$. Systems (i) and (ii) have length $O(n^{2-\delta})$ because
later lengths can only decrease. Treat distinct formal slots
separately even when their addresses coincide. All choices for
bucket $q$ use only $J_q$ and public data at formation, with
deterministic tie rules.

\subsection{The cost of predicted links}

Apply Lemma~\ref{lem:matching} simultaneously to all systems with
budget $A$ from~\eqref{eq:bucket}. At the resulting common
posterior write $d$ for the failure probability of a signed link.
For each matching of register length $b$, expected false count
$F$ and floor $h$, we obtain
\begin{equation}\label{eq:matching-use}
      \E\sum_{\text{links at }g}\sqrt d
        \le\soft(F/h+bH(J_q)/A+hu+n^{-10}).
\end{equation}
This averages over the intervening pass and observations conditional
on the stage-start data.

Call a link cheap if $\sqrt d$ is at most the threshold specified
next. For (i) and (ii) use threshold $\lambda_q<1$ and floor
$h=\lambda_q n^{-\delta/16}$. The information term is
$\soft(U n^{-1/2+r-7\delta/8}+n^{-40})$. To compare
\eqref{eq:F0} and~\eqref{eq:Fj} with $U\lambda_q h$ use
\[
             r-2\delta/3-\delta/16\ge 13r/48>4t_0 .
\]
For (ii) we also have $13r/48>2t_j$ and $r+13r/48>4t_j$ since
$r\ge8t_j$.

For (iii) put $\eta_j=n^{-1+24t_j}$ and use threshold
$\sqrt{\eta_j}$ with $h=n^{-1/2+11t_j}$. The information term
is $\soft(U n^{-1/2+r+\delta/8}+n^{-40})$. Here
$\delta\le r<8t_j$, so $r+\delta/8<9t_j$ and
$r+4t_0<12t_j<23t_j$.

In each case~\eqref{eq:matching-use} divided by the threshold is
$o(U)$ with a fixed power saving, since $U\ge n^{-5}$ and the
thresholds are at least $n^{-1/2}$. Summing over the logarithmic
number of systems, the expected number of expensive links at the
true map is $o(U)$.

\paragraph{Exact ratios.}
Form the graph of \emph{all} cheap links of kinds (i) and (ii)
over all maps in the posterior support. Ignore signs when forming
connected components. In each component with external vertices
identify them, take a spanning tree and separate them again.
This gives a forest with one external vertex per tree in that
component. In each other component take an ordinary spanning tree.
The subforest of edges in bucket $q$ has at most $b_q$ edges,
since all its active endpoints had original bucket at least $q$
and every tree has at most one external vertex.

Read the actual ratios on this forest even when they may disagree
with predictions. Reciprocal prices at the common posterior give
mean charge
\[
                 O\left(\sum_q b_q\lambda_q\right)
                      =\soft(n^{3/2-\delta/3}).
\]
Retire each component reaching an external vertex, using the
exact ratios to its chosen external roots. Any reached earlier
approximate root remains the same root.

\paragraph{Approximate attachments.}
Before making the ratio reads, for each otherwise unretired
component with a cheap contact of kind (iii) choose one such link
to $X_f$ in tier $j$. When the common posterior marginal of
$Y_f$ exceeds $\eta_j$, read it once and use its sign correction
to the later slot. Otherwise use the uncorrected later slot. For
the prediction $x_i=sX_f$ retain the entire expression
\[
             sB_f(-1)^{\widehat Y_f},\qquad
             \widehat Y_f=
                 \begin{cases}
                    Y_f&\text{if read},\\
                    0&\text{otherwise}.
                 \end{cases}
\]
This costs $O(n^{1+t_j}/\sqrt{\eta_j})$ in mean by the residual
bound. The chosen representative has an expression in that slot
of error probability at most $2\eta_j$, by a union bound at the
common posterior before these reads. Retire this component with
that representative as its approximate root. All incident ratios
within its tree are actual ratios. All link and root choices were
made before any of the new answers.

\subsection{Contraction and the final correction}

Merge each remaining connected component into one active signed
class using the exact learned ratios. We show that few such classes
can still move. This step uses both the connectivity of the
predicted links and the fact that their corrections are actual
ratios.

\begin{proof}[Proof of Proposition~\ref{prop:registers}]
Consider a surviving part moved by the true map. If some occurrence
crosses the underlying part, there is an expensive link leaving it.
Indeed a first-tier crossing either connects two active classes
over a path of kind (i) or supplies an attachment to some external
vertex from the same connected tree. Choosing just one external
vertex suffices. A later-tier crossing supplies a retained contact
in the relevant tier, connected by a path of kind (ii) or an edge
of kind (iii). Each such path has to leave the part. A cheap
crossing would have merged the classes or retired the component.
One expensive link can witness at most two parts.

Otherwise the underlying part is closed but an occurrence reverses
sign inside it. The learned relative signs are true ratios of $B$.
Invariance of $X$ forces different $Y$ values at the two positions,
hence an unread positive. The original source class was moved as a
signed class even if both positions were in it. The positive belongs
to the corresponding $D_q$. Distinct surviving parts use disjoint
positions. Summing~\eqref{eq:F0} on the remaining buckets gives
$o(U)$ since $r<1/2+\delta/3$ and $-1/2+\delta/3+4t_0<0$.

Thus the conditional expected number of moving active classes after
a stage is at most $(u+n^{-5})/4$ for large $n$. After $O(\log n)$
stages the unconditional expected count is $O(n^{-5})$. Freeze all
still active classes, restricting the group to preserve both signs
of each setwise. This loses the true map with probability
$O(n^{-5})$. Substitute a public $+1$ for each frozen
representative, keeping learned relative signs and original
residuals. Every $X$ in that class is thereby multiplied by the
same sign. Hence~\eqref{eq:template} holds there for the restricted
group on every compatible input.

The expected number of erroneous approximate root expressions
assigned to tier $j$ is at most $2n^2\eta_j$, by their creation
probabilities and disjointness of newly retired parts over the
elimination. At a single posterior after all stages, read and
correct each root error bit with marginal above
$\eta'_j=n^{-1+72t_j}$. It compares two available register signs
with a public factor. The mean charge is
\[
           O(n^2\eta_j/\sqrt{\eta'_j})=O(n^{3/2-12t_j}).
\]
Every unselected root already has its final multiplicity at this
posterior. Thus remaining errors counted with multiplicity have
mean at most $n^2\eta'_j$, since the multiplicities sum to at most
$n^2$. The creation estimate alone could not give this last bound.

Move each first-tier position having an expression in a later tier
to that tier. Its new residual is its original residual XOR the
final error of its root, with zero root error for exact attachments.
Equivalently, compare $X_e$ to the new signed slot. The original
occurrence in the later tier keeps its own residual. A correction
used only to predict a link there plays no role in the new slot,
whereas the root expression retains its target correction
$(-1)^{\widehat Y_f}$. The expected residual mass of tier $j$ is
now $O(n^{1+72t_j})$. No register length increased. Public retirements
retain their original residuals. Earlier frozen positions are set
aside permanently.

Upon losing the latent stabilizer set it to the identity for future
analysis, without conditioning the cost. The remaining domain is
invariant and still represents $X$ exactly. Increase later exponents
from $t_j$ to $72t_j$ and repeat. Condition~\eqref{eq:rates} ensures
the required inequalities in every elimination. In the last tier
every retirement is public. Combine the public values with the
frozen substitutions. All prices retain a power saving over $T$
even after the logarithmic repetitions. This proves~\eqref{eq:template}.
\end{proof}

\subsection{Reducing the maximum residual degree}\label{sec:clip}

We record a final step for a graph on at most $n$ vertices. It
turns the mean bound on the number of residual edges into a degree
cap on every history.

\begin{lemma}\label{lem:clip}
Suppose $\E|Z|=O(n^{1+c})$ for fixed $0<c<1/3$. At mean charge
$o(T)$ one can preserve the represented word, changing the public
template and reducing the maximum degree of the residual to
$O(n^{3c})$ on every history.
\end{lemma}
\begin{proof}
Take a dyadic $q$ of order $n^{3c}$. Select all rows of $Z$ of
degree above $q$, allowing selection down to $q/2$, by
Lemma~\ref{lem:threshold} at start $q/2$. For ordinary bits one
can take all flags positive and $B=1$. The mean charge is
$O(T q^{-1/2}\log(2q))$. Read all selected rows with reciprocal
weights $\sqrt{q/n},\sqrt{n/q}$ on zero and one. For each
selected row of degree $k\ge q/2$ the price is
$O(k\sqrt{n/q})$, totaling $O(n^{3/2-c/2})$ in mean.
Move the learned positive edges into the public template by XOR
and delete them from the residual. This preserves the represented
word exactly. The selected positions need no invariance property.
\end{proof}

%% file: sparse.tex
\section{Comparing sparse changes of a public template}\label{sec:sparse}

We have reduced the problem to a known matrix and a sparse word.
The two can change together under a permutation. A map that preserves
their XOR may fail to preserve either one separately. We first
localize the positions where this can happen. Then we give the
comparison in terms of three lemmas, proved in the following
sections. The purpose of the lemmas is to reduce the degree of the
remaining unknown graph at a cost that decreases as the degree
bound grows.

\subsection{The comparison problem}

Return to bits and write $X=B\oplus Y$ for two simple graphs on
a disjoint union of $n$ vertices. The public template $B$ and the
residual $Y$ are symmetric with public zeros on the diagonal and
across the sides. A residual bit is testable with constantly many
original probes. Use $D$ henceforth for a degree bound, and
$T=n^{3/2}$ as before. An exchanging involution is specified by
a bijection from one side to the other, acting by its inverse on
the second side.

\begin{proposition}[Sparse comparison]\label{prop:sparse}
There is an absolute $c_*>0$ with the following property.
Suppose $Y$ has maximum degree at most $1\le D\le n^{c_*}$.
Fix any public family of allowed exchanging involutions. In an
arbitrary prior let $g$ be a latent allowed involution preserving
$X$ on specified histories of interest. There is an ideal observation
of mean charge $O(T)$ returning a family of allowed maps, each
preserving $X$ on every compatible input. The joint probability
of a history of interest losing its $g$ is at most $1/100$.
\end{proposition}

The histories of interest are an analytical restriction, for
instance positive inputs on which the original map has survived
earlier stages. All costs use the full distribution, including
earlier losses. Only the analysis uses the realized $g$. New
randomness is fresh given the input and past.

\subsection{A cover of all possible template changes}

For any permutation $a$ on the vertices let
\[
           e(a)=\max_i|\{j:B_{ij}\ne B_{a(i),a(j)}\}|.
\]
We have $e(ab)\le e(a)+e(b)$ and $e(a^{-1})=e(a)$. The public set
$\mathcal S=\{a:e(a)\le2D\}$ contains every true $g$, since
\begin{equation}\label{eq:flip}
                        B_e\oplus B_{ge}=Y_e\oplus Y_{ge}
\end{equation}
and each row of $Y$ has at most $D$ ones. Here $e$ as a subscript
denotes an ordered position. The next lemma uses the same
independent-product idea as Lemma~\ref{lem:packing}. We observe the
image of a short tuple of vertices, which will suffice to decode
two row signatures.

\begin{lemma}[Cover]\label{lem:cover}
If $D\le n^{1/64}$ there is a public symmetric set $P_0$ of
$O(n^{7/4})$ ordered positions meeting every link $e\to ae$ with
$e(a)\le4D$ and $B_e\ne B_{ae}$.
\end{lemma}
\begin{proof}
Form a bipartite graph on two copies of the positions, with these
links. Suppose there is a matching of size $m\ge n^{7/4}$. Fix one
witness permutation per link. Choose
\[
                  k=\lfloor\sqrt n\rfloor,\qquad
                  s=\lceil n^{1/3}\rceil .
\]
Let $V_1,\ldots,V_k$ be independent uniformly chosen matching links
with witnesses $A_i$. Independently choose a tuple $S$ of $s$
uniform vertex names with replacement. Let $Z_i=A_i\cdots A_k$,
composing rightmost first. By the chain rule,
\begin{equation}\label{eq:signature-info}
       s\log n\ge H(Z_1(S)\mid S)
          =\sum_{i=1}^k I(V_i; Z_i(S)\mid S).
\end{equation}
Indeed, undo the known prefix of witnesses in each conditional
term and use independence of the remaining links and $S$ from
that prefix.

Partition rows by the signatures $(B_{u,t})_{t\in S}$.
Except with probability $O(n^{-10})$ every cell has diameter at
most $r=20(n/s)\log n$ in row Hamming distance, by a union bound
over pairs. Replace each block of $B$ by its majority bit to
obtain $B^S$. On the good event,
\begin{equation}\label{eq:block-majority}
                     |\{e:B^S_e\ne B_e\}|\le 2nr.
\end{equation}
In fact, randomly permute rows and columns independently within
their cells. For any such permutations, changing rows then columns
changes at most $nr$ entries each time by symmetry. In each block
the majority incurs no greater loss than the expected loss under
these permutations, since the randomly permuted bit is uniform
over the block entries.

From $S,Z_i(S)$ predict the bit at $Z_i^{-1}f$ for a proposed
target $f=(u,v)$. Look up the two cells with signatures
$(B_{u,Z_i(t)})_{t\in S}$ and $(B_{v,Z_i(t)})_{t\in S}$ and take
their block majority. Use any answer if a signature is absent.
For fixed product and tested target independent of $S$, the
signatures are those of the true preimages except with probability
at most $2s(4Dk)/n=o(1)$, by the row-error bound on the product.
Only two names need to be decoded.

Test whether the prediction differs from $B_f$. Under the joint
law take $e\to f$ to be $V_i$. With $U=A_{i+1}\cdots A_k$ the
preimage is $U^{-1}e$. Conditional on $S,U$, the source $e$ is
uniform over $m$ distinct positions. Thus on a good partition the
fraction for which the block majority at $U^{-1}e$ differs from
$B_e$ is at most
\[
                   (2nr+4nDk)/m=o(1)
\]
by~\eqref{eq:block-majority} and the row-error bound for $U^{-1}$.
Bound signature errors separately without conditioning on $S$.
Since $B_e\ne B_f$, the test succeeds with probability $1-o(1)$.

Under the product of the conditional marginals use a fresh independent
link to supply $f$. Conditional on $S,Z_i$, this $f$ is uniform
over $m$ distinct targets. Apply the same estimate with $Z_i^{-1}f$
in place of $U^{-1}e$. The prediction now agrees with $B_f$
except with probability $o(1)$.

Including $S$ in both laws gives total variation at least $1/2$
for large $n$. Pinsker's inequality bounds every summand of
\eqref{eq:signature-info} below by a positive constant, contradicting
$s\log n=o(k)$. Take the endpoints of a maximal matching, identifying
the copies and including transposes, for $P_0$.
\end{proof}

\subsection{Small sets of exceptional targets}

For a position $f$, the values $B_e$ on all preimages
$e\notin P_0$ under members of $\mathcal S$ agree. Comparing
two such preimages uses a permutation with row error at most $4D$.
Denote the common value by $J_f$, using $B_f$ if there are no
such preimages. Set $W=\{f:B_f\ne J_f\}$. By the cover
$W\subseteq P_0$. For any $g\in\mathcal S$ the row sections satisfy
\[
                         |W_{g(v)}|\le |(P_0)_v|+2D.
\]
Indeed each name there whose preimage lies outside $P_0$ requires
a change of a bit in row $v$.

Set $t=n^{7/8}$. Learn every positive of $Y$ in $P_0$ and all
rows and columns whose row section of $P_0$ has size greater than
$t$. There are $O(n^{15/8})$ positions with at most $nD$ positives.
The reciprocal prices of Lemma~\ref{lem:tests} give charge
$O(n^{23/16}\sqrt D)$. Use $T_w=W_w$ if $|W_w|\le2t$ and
$T_w=\varnothing$ otherwise. Then $|T_w|\le n^{1-\alpha}$ for
large $n$, with $\alpha=1/16$. For every remaining positive $vj$
and every $g\in\mathcal S$ we have
\begin{equation}\label{eq:target}
       B_{vj}\ne B_{g(v),g(j)}\quad\Longrightarrow\quad
           (g(v),g(j))\in W,\quad g(j)\in T_{g(v)}.
\end{equation}
This holds in both orientations since the learned region is
symmetric. All constructions involving just the template use
free computation.

\subsection{The invariant between phases}\label{sec:invariant}

Maintain a growing public graph $P$ of designated positive edges
of $Y$, initialized by the preceding discoveries. Some probes
inside a test can remain private. By learning an edge for $P$ we
mean designating it publicly. Also maintain an increasing symmetric
list $A$ of allowed opposite-side assignments, initially empty.
The width is the maximum number of partners at a vertex on either
side. The decreasing public set $C$ starts as the entire vertex
set. On surviving histories of interest $C$ contains all vertices
missed by $A$, meaning $g(i)\notin A(i)$. These misses are
$g$-invariant by symmetry of $A$ and involutivity of $g$.

Make a graph on the positive \emph{edge positions} of $Y$. Two
positions are adjacent if their endpoints can be paired by two
assignments of $A$, in either order. In this subsection components
always refer to this graph. Whenever $A$ grows and at each phase
boundary, saturate $P$ by learning all positive components it
meets. Each known positive needs at most twice the squared list
width in direct probes to find its neighbors. The total saturation
charge is $nD^{O(1)}$ using the width bound below.

At the start of a phase freeze $P_{\rm in}=P$. The active graph
$Z$ is the union of components outside $P_{\rm in}$ having some
edge incident to $C$. Its maximum degree bound $Q$ starts at $D$.
Every globally undesignated positive touching $C$ belongs to $Z$.
Each phase deletes some edges from $Z$, adding them to $P$. Denote
the current active graph by $Y'$. The following condition holds on
surviving histories in both directions, for either orientation of
an edge. Write $w=g(i)$. Then
\begin{equation}\label{eq:onesided}
       ij\in Y',\quad w g(j)\notin Y'
          \quad\Longrightarrow\quad g(j)\in T_w
                                \quad\text{or}\quad w g(j)\in P .
\end{equation}
Indeed, if the template changes, use~\eqref{eq:target}. Otherwise
$w g(j)$ is positive by~\eqref{eq:flip}. When both assignments
are in $A$, the two positions belong to the same component. If one
is missing, both positions meet $C$, so the mate is active or
already learned. Further designations preserve~\eqref{eq:onesided}.
Throughout the phase keep $A,C,Z$ fixed. The list being built
within the phase is separate from $A$. All new designations
during the phase are active positives, so there are at most $nQ$
of them before the next saturation.

\paragraph{Access to the active graph.}
The original bit of $Y$ is a flag. Each row or column has at most
$D$ flags. On a positive flag the additional cost to decide an active
bit will be $D^{O(1)}$ direct probes of original bits. This is the
virtual access of Lemma~\ref{lem:flags}. For the first phase
$Z=Y\setminus P_{\rm in}$. Below we arrange the same access at
each reset, without invoking any earlier phase recursively.

\subsection{Three tasks within a phase}\label{sec:phase}

For $Q$ above a sufficiently large absolute stopping bound use
the least dyadic integer $d\ge(\log(2Q))^{1/\rho}$. The constants
for the sparse comparison are
\begin{equation}\label{eq:sparse-parameters}
  \alpha=2^{-4},\quad \eta=2^{-7},\quad \delta=2^{-10},\quad
  \beta=2^{-11},\quad \kappa=2^{-13},\quad \sigma=2^{-16},
  \quad \rho=2^{-28}.
\end{equation}
In particular $\log(2Q)\le d^\rho$ and we may assume $d^8<Q$.
All polynomial powers of $Q$ or $D$ in the next lemmas are absolute,
fixed before choosing $c_*$ small enough. We state the lemmas here
to show how their conclusions fit together.

\begin{lemma}[Preliminary list]\label{lem:preliminary}
Starting with the active graphs of degree at most $Q$ and
condition~\eqref{eq:onesided}, one can designate positives and
make a fresh symmetric list $L$ of width $Q^{O(1)}$. In the
analysis transport the remaining graph of the second side to the
first side by $g$ and let $F$ be its union with the remaining
graph there. Let $U$ be the missed vertices on the first side
and let $x_i$ be $\max(1,\deg_F i)$ rounded up to a power of two.
Then
\begin{equation}\label{eq:preliminary}
              \E e_F(\{i\in U:x_i\ge d\})=O(nd^{-\kappa}),
\end{equation}
where $e_F(S)$ counts unordered internal edges. On discarded
histories take the analytical sets empty. The mean charge is
\[
           O(Td^{-\sigma\beta}+n^{3/2-\alpha/8}D^{O(1)}).
\]
\end{lemma}

The proof in Sections~\ref{sec:extensions}--\ref{sec:degrees}
uses sampling at a sequence of degree scales. No independence
between the graphs on the two sides is needed. The bound persists
after further deletions and list additions, by inclusion.

After these designations freeze the remaining graph $Z_0$.
Both of the following procedures start on \emph{this same graph}.
They permit arbitrary further public deletions of designated
positives, including those made by the other procedure. Write
$r_v$ for current degrees in $Y'\subseteq Z_0$ and
$\operatorname{vol}_{Y'}(S)=\sum_{v\in S}r_v$. At stabilization
all actions due under the current visible record have been taken.

\begin{lemma}[Small-set density]\label{lem:density}
With $A_{\rm vol}=d^{\kappa/2}$ one can maintain, at every
stabilization,
\begin{equation}\label{eq:density}
       2e_{Y'}(S)\le\operatorname{vol}_{Y'}(S)/100
       \quad\text{if}\quad
       \operatorname{vol}_{Y'}(S)\le n/A_{\rm vol}
       \ \text{and all }r_v>d\text{ on }S.
\end{equation}
The total additional mean charge is
\[
       O\big(T(d^{-1/4}+\log(2Q)/\sqrt{A_{\rm vol}})+nD^{O(1)}\big).
\]
\end{lemma}

\begin{lemma}[Closure under new assignments]\label{lem:closure}
Starting with any symmetric list of width $Q^{O(1)}$, one can grow
a symmetric list $L$ of width $Q^{O(1)}$ and a public vertex set $H$.
At every stabilization the following hold, with $a=1/200$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sum of the degrees of vertices of $H$ at their moments
of entry is $O(nd)$. Each $v\notin H$ has $r_v>d$ and fewer
than $0.9r_v$ residual neighbors in $H$.
\item For opposite $v,w$ with $w\notin L(v)$, a matching of
positive slots of their rows through $L$ has size less than
$a\max(d,r_v,r_w)$. If $v\notin H$ and $w\in H$ the bound
improves to $a r_v$. In a matching the neighbors in each row are
distinct and paired neighbors are assigned in $L$.
\item For $v\notin H$ and every opposite $w$, fewer than $a r_v$
residual neighbors $j$ of $v$ satisfy each individual test
\begin{equation}\label{eq:exception-tests}
            L(j)\cap N_P(w)\ne\varnothing,\qquad
            L(j)\cap T_w\ne\varnothing .
\end{equation}
\end{enumerate}
The total additional mean charge is
\[
            O(Td^{-1/1024}+n^{3/2-\alpha/4}D^{O(1)}+nD^{O(1)}).
\]
\end{lemma}

Their proofs are in Sections~\ref{sec:density} and~\ref{sec:closure}.
Use separate activation records for the two procedures. Suspend one
while the other stabilizes and pass the batch of public deletions
before switching. Include the scheduling decisions, even an empty
batch if informative, in the visible history. Alternate until no
residual change remains. All progress is by deletions, additions
and one-time tests in finite sets. The stated charges cover the
entire interleaved phase.

\subsection{Containing every remaining miss}

We show why it suffices to bound the number of internal edges in
\eqref{eq:preliminary}. Work on the surviving histories of interest.
Let $U_L$ be the vertices missed by the fresh list $L$ on both
sides, $S=U_L\setminus H$, $V_S=\sum_{v\in S}r_v$. For $v\in S$
each residual edge $vj$ with $j\notin U_L$ has the assignment of
$j$ in $L$. If its mate remains in $Y'$, these contacts form a
matching with $g(v)$ through $L$. Otherwise~\eqref{eq:onesided}
and~\eqref{eq:exception-tests} apply. Charge at most $a r_v$ for
the matching if $g(v)\in H$, and at most $a(r_v+r_{g(v)})$
otherwise, since then $g(v)\in S$. Thus the boundary from $S$
to the complement of $U_L$ has size at most $4aV_S$. Each vertex
in $S$ has degree greater than $d$ and fewer than $0.9r_v$
neighbors in $H$. It follows that
\begin{equation}\label{eq:vol-lower}
                       2e_{Y'}(S)\ge0.08 V_S .
\end{equation}
This is the use of the stronger matching conclusion when the
partner is already in $H$.

Each internal edge of $S$ was included in~\eqref{eq:preliminary}
after identifying the two sides via $g$, since the union degree
dominates both degrees. A union edge has at most two copies in
$Y'$. Later deletions and assignments can only shrink the contributing
sets. By Markov's inequality and~\eqref{eq:vol-lower}, outside a
new first failure of probability $O(d^{-\kappa/2})$ we have
$V_S\le n/A_{\rm vol}$. At these volumes~\eqref{eq:density}
forces $V_S=0$, so $S=\varnothing$. Consequently $U_L\subseteq H$
on the surviving histories. On \emph{every} history the entry sum
gives $\operatorname{vol}_{Y'}(H)=O(nd)$. The procedure never
observes whether the true $g$ survived.

\subsection{Resetting the degree bound}\label{sec:reset}

Set $A\gets A\cup L$, saturate $P$ and take $C\gets C\cap H$.
A cumulative miss is both a previous cumulative miss and a fresh
miss, so this preserves containment on surviving histories. Every
remaining positive touching the intersection was active at the
previous phase start and survived that phase. Hence, on every history,
\begin{equation}\label{eq:remainvol}
                    \operatorname{vol}_{Y\setminus P}(C)=O(nd).
\end{equation}
The intersection is important. A new member of $H$ outside the
previous $C$ may have many incident edges in previously inactive
components.

For example, consider positive positions $ij$ on the first side
and $uv$ on the second, each in a singleton component. Of these
four endpoints suppose only $i$ belongs to $C$, with $j\mapsto v$
listed. Only $ij$
is active. Adding $i\mapsto u$ joins the two positions. If $i$
stays in $C$ and neither edge has been learned, both are now
active, even though neither endpoint of $uv$ belongs to $C$.
If $ij$ has been learned, saturation learns $uv$ as well.

Accordingly recompute components on \emph{all} of $Y\setminus P$
with the new list $A$. Use three operations, always removing
whole components.

\begin{enumerate}
\item Learn every component larger than $D^2$. Test membership at
a positive by exploration truncated after $D^2+1$ positions, using
the cumulative list to test possible neighbors. In a uniform ordering
of all positions take successive first marks, marking every member
of every such component, and fully expand a component at the first
hit in it. There are at most $O(n/D)$ hits since $Y$ has at most
$nD$ positives. The mean charge is $O(n+TD^{-3/2}+nD^{O(1)})$.
\item Learn every remaining component touching $C$ of size above
$d^2$. Now the full component is accessible on a positive flag with
$D^{O(1)}$ direct probes. There are $O(nd)$ such components
by~\eqref{eq:remainvol}. The same search costs
$O(n+Td^{-1/2}+nD^{O(1)})$.
\item The provisional active graph is now the union of at most
$O(nd)$ components of size at most $d^2$. It has $O(nd^3)$ edges.
Use Lemma~\ref{lem:threshold} per row with start $d^8/2$, using
the same frozen provisional graph. This selects all rows above
$d^8$ and possibly others of degree at least $d^8/2$ at charge
$O(Td^{-4}\log(2d)+nD^{O(1)})$. Read each selected row with
squared prices $\sqrt{d^8/n}$ on a zero and its reciprocal on
a one, plus flag charges. A selected row of degree $k$ costs
$O(k\sqrt{n/d^8})$ before flags since $k\ge d^8/2$. The total
is $O(Td^{-1}+nD^{O(1)})$. Saturate the newly learned positives.
\end{enumerate}

For the first two charges, with at most $k$ components of size at
least $q$, a fresh suffix with $i$ components left has at least
$iq$ marks. Conditional on the input, use only the visited prefix
to decide updates. The expected length to the next mark is at most
$(n^2+1)/(iq+1)$ by uniform sampling without replacement. Thus
the expected square-root price to that hit is $O(n/\sqrt{iq})$.
Summing gives $O(n+n\sqrt{k/q})$ including the final search.
There is just one traversal of the ordered positions. Extra charges
on positive flags and direct expansion probes total $nD^{O(1)}$.

The next $Q$ is $d^8$. On an original positive flag first reject
membership in the new frozen $P_{\rm in}$. Learned components could
still be large. By saturation a flag passing this initial test has
its whole component outside $P_{\rm in}$. Explore that bounded
component and check whether it meets $C$. This uses $D^{O(1)}$
direct probes on the original positions. It does not recursively
evaluate any earlier phase's virtual bit.

For $Q$ at or below the stopping bound, read the entire active graph
by reciprocal prices and saturate at charge $O(T)$ once. The phase
charges and failure probabilities are summable, as verified in
Section~\ref{sec:budget}. We explain the remaining exact comparison
before turning to the proofs of the phase lemmas.

\subsection{Exact comparison with a prescribed list}\label{sec:conflict}

The following claim applies to arbitrary overlapping lists. It is
helpful to keep the allowed permutations themselves separate from
the group they generate.

\begin{lemma}\label{lem:conflict}
On two graphs of total order at most $n$, suppose the allowed
assignments have width $r$ on both sides. For any public subfamily
of the permitted bijections, an ideal observation returns all its
isomorphisms at charge $O(T+nr(r+\log(2n)))$.
\end{lemma}
\begin{proof}
Use the word of internal unordered pair bits on the disjoint union.
Represent each surviving candidate by its exchanging involution.
Let $K$ be the subgroup generated by the survivors. Maintain
classes of word positions proved equal. A class may have a known
bit. Merge classes with the same known bit and retain all equalities
and values permanently.

A conflict is a pair of known opposite bits in a common $K$-orbit.
While a conflict exists, take a simple path between its positions
with steps by generators. Read the midpoint and continue with a
half having opposite known endpoints. This finds one offending
candidate in $O(\log(2n))$ direct reads. Write $R_1,R_2$ for the
two adjacency matrices. A mismatch
$R_1(i,j)\ne R_2(\pi i,\pi j)$ for this candidate is a violation
of the $(i,\pi j)$ scalar equation of
\[
                        R_1 M=M R_2,\qquad M_{u,\pi u}=1
\]
where $M$ is its permutation matrix. A mismatch on the other side
can be oriented this way by inversion. Read the coefficients of
this equation on the allowed assignment variables. At most $2r$
bits are needed by the two-sided width. Keep exactly the surviving
candidates satisfying it. Every true candidate survives and the
equation is independent of the earlier ones since this candidate
satisfied all of those. Thus at most $nr$ such repairs occur.

When there is no conflict, inspect a spanning forest on the
current $K$-orbits, comparing endpoint bits for equality. Simulate
the all-equal branch on temporary equality classes. Skip forced
equalities. For different classes append the comparison. If the
classes carry opposite known bits, include this comparison as the
last one and end the list. Otherwise merge the classes temporarily.
Observe the first inequality on that list. Keep only the tested
prefix and read the two endpoints of any inequality to start the
next repairs. Every traversed nontrivial equality merges distinct
classes permanently, at most $O(n^2)$ times across all scans.
After an inequality the next conflict-free group is strictly smaller,
since the two opposite values persist and must now be in different
orbits. There are $O(n)$ such drops by~\cite{bab,cst}. Hence the
first-mark charges sum by Cauchy--Schwarz to $O(T)$. A complete
passing forest certifies all survivors. The deterministic repairs
give the other term.
\end{proof}

\subsection{Certification of the returned maps}

The public list constrains the nonisolated vertices of the final
residual. To ensure that checking this residual suffices, we make
a last correction for the template before learning the nonisolated
sets.

\begin{proof}[Proof of Proposition~\ref{prop:sparse}, assuming the phase lemmas]
Every endpoint of a positive of $Y\setminus P$ now has its assignment
in $A$ for a surviving true $g$. Any counterexample would belong
to the terminal active graph. Take the preimages of $W$ under
\emph{all pairs} of assignments in $A$. At most
$O(n^{7/4}D^{O(1)})$ positions occur. Learn all positives of $Y$
there by reciprocal bit prices for cost $O(n^{11/8}D^{O(1)})$.
Add these to $P$ and saturate one last time. For a remaining positive
$e$,~\eqref{eq:target} now rules out a template change. Thus $ge$
is positive by~\eqref{eq:flip} and undesignated by saturation.
It follows that $g$ preserves both
\[
                         R=Y\setminus P,\qquad B'=B\oplus\ind_P .
\]
Indeed $R$ is invariant and $B'=X\oplus R$. We need no invariance
of $P$ alone.

Find the nonisolated sets of $R$ by one first-mark search per row
at charge $O(T)$. If their sizes differ return nothing. Otherwise
apply Lemma~\ref{lem:conflict} on the induced graphs at the nonisolated
vertices. Use all restrictions respecting $A$ there which admit a
completion on isolates from the permitted family preserving the
\emph{whole} public $B'$, including all pairs crossing to isolates.
This requirement is public. For width at most $n^{1/4}$ the charge
is $O(T)$ even if the two induced sets are smaller. If both are
empty use just the completion test. Return all permitted completions
preserving $B'$ of every passing restriction. Every returned map
preserves $X=B'\oplus R$, and the retained true map supplies one
such completion. The cost, width and loss bounds are collected
in Section~\ref{sec:budget}.
\end{proof}

%% file: extensions.tex
\section{Finding pairs of rows through a list}\label{sec:extensions}

This section gives the sampling tool used twice in the sparse proof.
Given a relation on columns, we want to find pairs of rows with many
positive entries matched through the relation. In the first use the
arrays are fixed but transposed, so an individual row may be much
larger than the scale of the test. In the second use, the rows and
the column assignments arrive gradually.

\subsection{Access, records and the cost of a rare check}\label{sec:rare}

Each side has at most $n$ rows and columns. At a scale $h\le4Q$
each row arrives at most once with a frozen binary word. There are
$O(nh)$ ones in total. Each row or column has at most $Q$ ones
and $D$ original positive flags. All assignment lists have width
$Q^{O(1)}$ on both sides. A \emph{contact} of rows $v,w$ consists
of positive slots $(v,j),(w,k)$ with related column names $j,k$.
The support is the size of a maximum matching of contacts, with
no column repeated on either side. A private report of a candidate
row pair is called a nomination. Extra nominations are allowed
within a bound of $Q^{O(1)}$ per row.

We distinguish the intended, or \emph{canonical}, decisions from
auxiliary observations used to implement them. When analyzing the
nominations, fix the input and the complete trajectory of arrivals,
frozen words and assignments independently of the auxiliary coins.
A miss estimate concerns one specified qualifying pair at one
specified time. Later Boolean checks correct missed decisions
exactly. In particular these coins do not decide which assignments
enter the public list. Section~\ref{sec:closure} treats the separate
coins that do influence the decisions.

A mask of probability $p$ on a whole table costs $O(Tp\sqrt h)$
in mean by Lemma~\ref{lem:tests}, since the expected counts of
locations and positives are $O(n^2p)$ and $O(nhp)$. Use independent
coins on directed slots even when the underlying bits coincide.
Throughout these calculations add $nD^{O(1)}$ for flag charges
and direct probes. There are $O(nD)$ original positive flags per
table. In the operations below each flag is used at most polynomially
many times in $D$, caching repeated requests for frozen bits.

\paragraph{Boolean checks.}
A check may internally use $Q^{O(1)}$ full row or column reads
and a polynomial number of direct virtual tests. A full row has
charge $O(\sqrt{nQ}+D^{O(1)})$ using reciprocal prices
$\sqrt{Q/n},\sqrt{n/Q}$ and Lemma~\ref{lem:flags}. Thus the
check has unscaled charge
\begin{equation}\label{eq:check-cost}
                        C=\sqrt n\,Q^{O(1)}+D^{O(1)} .
\end{equation}
If only a deterministic Boolean answer is needed, restrict the
internal history factors to opposite answers as in
Lemma~\ref{lem:tests}. The final pure history on different answers
is orthogonal, so the resulting factors give exactly the Boolean
Gram difference. The internal transcript need never be released.
Use charges $O(Cu)$ on false and $O(C/u)$ on true, and on true
recover the data separately for another $C$.

For example, for $nQ^{O(1)}$ checks with at most
$nQ^{O(1)}\exp(-c_1d^{1/256})$ expected true answers choose
$u=\exp(-c_1d^{1/256}/2)$. The contribution from $\sqrt n$
in~\eqref{eq:check-cost} is $O(Td^{-a})$ for any fixed $a>0$
by $\log(2Q)\le d^\rho$. The other contribution is
$nD^{O(1)}$. This is why the counts multiplying the first term
must be polynomial in the current $Q$. The larger $D$ might have
no such relation to $d$.

\subsection{The initial fixed list}\label{sec:fixed}

We first treat a fixed list $L$, allowing the two rows to arrive
at different times. The condition on total weight is especially
useful when the right side contains large rows.

\begin{lemma}[Fixed list]\label{lem:fixed}
Let $t=\lceil c_1h^{1-1/64}\rceil$ for fixed $c_1>0$, with $h$
sufficiently large and $\log(2Q)\le h^{1/100}$. We can nominate
each pair of support at least $t$ by the arrival of its second
row, with miss probability $\exp(-\Omega_{c_1}(h^{1/64}))$ per
pair. The mean charge is
\begin{equation}\label{eq:fixed}
                       O_{c_1}(Th^{-1/32}+nD^{O(1)}).
\end{equation}
For fixed tables with all rows present one can instead return,
at the same charge, a list containing \emph{all} pairs of support
at least $t$ and only pairs having a contact. If $L$ has width
$r$ the latter list has width at most $Q^2r$.
\end{lemma}

On each left arrival use Lemma~\ref{lem:threshold} in $[2H,4H)$
with $H=\lceil h^{1+3/16}\rceil$ to separate high and low rows.
There are $O(nh^{-3/16})$ high rows by total positive count.
A low row has at most $4H$ positives. Tests cost
$O(T\log(2H)/\sqrt H+nD^{O(1)})$ in mean. Condition on these labels.

Take raw samples on both sides at rate $p=h^{-17/32}$. On high
left rows take an additional independent sample at rate
$b_*=h^{-7/16}$. The additional charge before flags is
$O(Tb_*\sqrt h\,h^{-3/32})$ by the bounds $O(n^2h^{-3/16})$
on positions and $O(nh)$ on positives there. Both samples fit
\eqref{eq:fixed}. Nominate each high-left pair with a contact
sampled in the additional mask on the left and the raw mask on
the right. Join old hits when the other row arrives. The miss
probability on $t$ disjoint contacts is at most
$\exp(-tpb_*)\le\exp(-\Omega(h^{1/64}))$.

\paragraph{Pivots for low left rows.}
Independently designate each right row a pivot with probability
$\gamma=h^{-5/16}$. In pivots take a fresh sample at rate
$b=h^{-7/32}$. This fits~\eqref{eq:fixed} since $\gamma b=p$.
Link a row to a pivot when a raw hit and a pivot hit have related
columns, using $L$ from the left and $I\cup L^\top L$ from the
right, interpreted as relations. A pivot is also linked to itself.
Nominate opposite rows linked to a common pivot. These operations
use only the hits.

Fix a low left row $v$ with $m_v$ ones. Order all right rows $w$
of support at least $t/4$ with $v$ by right arrival. Fix
$s_0=\lceil t/4\rceil$ contacts from a matching for each of them.
Join two such rows in an auxiliary graph if their witnessing subsets
of $v$ intersect in at least $t_0=\lfloor t^2/(512H)\rfloor$
slots. Its independence number is $O(m_v/t)$. Indeed for $m$
independent witness sets, summing squared multiplicities gives
\[
                    (m s_0)^2/m_v\le m s_0+m^2t_0,
\]
and $t_0\le s_0^2/(2m_v)$ when $m_v>0$. An earlier neighboring
pivot supplies $t_0$ disjoint right-right contacts through
$L^\top L$ and at least $s_0$ contacts to $v$. Both links are
available at the later arrival of $v,w$ unless a raw-pivot
intersection fails. Its failure probability for a given required
link is at most
\[
             (1-pb)^{t_0}\le\exp(-\Omega(h^{1/32})).
\]
This includes the case where $v$ arrives last.

If $a_j$ counts right rows with at most $j$ earlier neighbors,
greedy coloring in this order gives $a_j=O((j+1)m_v/t)$. The
expected number with no earlier neighboring pivot is at most
\[
             \gamma\sum_{j\ge0}a_j(1-\gamma)^j
                     =O(m_v/(t\gamma)).
\]
Summing over left rows gives $O(nh^{21/64})$. Only $Q^{O(1)}$
contacts or linked partners are possible at any one row, since
each uses boundedly many steps through actual positives and lists.
Thus the exceptional link probabilities times these polynomials
are negligible under the logarithmic assumption.

\subsection{Scanning for the remaining pairs}

To finish the fixed-list proof, at each arrival consider pairs
with older rows on the opposite side having a low left row and
still missing from the pivot nominations. Fix a canonical maximum
matching separately in every connected component of the bipartite
graph of contacts of such a pair. A witness is a matched slot in
the arriving row whose matched older slot was raw sampled. The
event for this pair is live if there are at least
\[
                    s=\lceil pt/2\rceil=\Omega(h^{29/64})
\]
witnesses. At support at least $t$ the chance of too few witnesses,
and at support below $t/4$ the chance of a live event, are each
at most $\exp(-\Omega(h^{29/64}))$ by the binomial tail bounds.
Apply these estimates to the original samples without conditioning
on a pivot outcome. By the preceding paragraph the expected total
number of live events over all arrivals is $O(nh^{21/64})$.

A slot is marked if it witnesses any live event still unreported.
After a positive flag the test and recovery of all these events
and their witnesses use $D^{O(1)}$ direct probes. Earlier raw hits
related to this column give all possible older rows. For each such
pair start at \emph{all} raw hits of that older row and follow
possible assignments through actual positives in the two rows.
Each visited slot has $Q^{O(1)}$ potential neighbors and there
are at most $2Q$ actual slots. This recovers exactly the matching
components that can affect the witness list, because the tie rules
are separate for different components.

Scan a uniform random ordering of the incoming row through the
first $\min(n,\lceil nh^{1/8}/s\rceil)$ positions, padding a
shorter row with zeros. Use successive first-mark observations.
At a hit take a live event containing the hit, breaking ties
independently of the unvisited suffix. Nominate it and every live
event intersecting its witness set. Remove all of them. Recover
these events by the same direct exploration from each witness.
Marks only disappear. An initially live event missed by the scan
has all its witnesses outside the random prefix, with probability
at most $\exp(-h^{1/8})$.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:fixed}]
For a cost bound, continue on the entire ordering hypothetically.
With $m$ marks remaining the next successful search has conditional
mean charge $O(\sqrt{n/m})$ by the random gap to the first mark.
Only the exposed prefix of the ordering is used. At least $s$ marks
disappear each time, since no witness of the selected event remains
a mark. Over a run with $k$ initial events the predictable prices
sum to $O(\sqrt{nk/s})$, by summing inverse square roots in
reverse order. The truncated successes form a prefix. A terminal
search costs $O(1+\sqrt{n h^{1/8}/s})$. By Cauchy--Schwarz across
arrivals the respective totals in mean are
\[
             O(T h^{-1/16}),\qquad O(n+T h^{-21/128}).
\]
These fit~\eqref{eq:fixed}. The searches at one arrival traverse
disjoint parts of one ordering, so extra flag charges add only
$nD^{O(1)}$. This proves the nomination assertion.

For static use require every reported pair to have a direct
contact. High-left pairs already do. Filter each low-left nomination
by probing the incoming row at the possible images of earlier
raw hits, at a total direct charge $nD^{O(1)}$. Missing a pair
of support at least $t$ in this filter implies the same raw lower
tail as above. Insist on no such omissions with one Boolean check
per source. Internally recover its positive columns, all positive
rows at their listed partners and those rows' positives. Check
support and the filtered output. There are at most $Q^2r$
partners in either direction by counting paths consisting of a
positive, an assignment and a positive. The unscaled charge is
as in~\eqref{eq:check-cost} and the chance of a true check is at most
$Q^{O(1)}\exp(-\Omega(h^{1/64}))$ per row. Scaling as in
Section~\ref{sec:rare} with $h^{1/64}$ in place of $d^{1/256}$
fits~\eqref{eq:fixed} since $\log(2Q)\le h^{1/100}$. Recover
missing supported pairs on true checks. This proves the static
assertion, also after interchanging rows and columns when the
total positive count is preserved.
\end{proof}

\subsection{Growing sets of column names}\label{sec:keys}

For new assignments we use a collection of growing sets. Call an
index for one set a key. A pair of columns is covered if they have
ever held a common key. All past memberships persist. Tag names
by side. The sets may be generated by private coins independent
of the following observations, and are available only as they grow.

\begin{lemma}\label{lem:keys}
Suppose $h\ge d$, $\log(2Q)\le d^\rho$ and
\begin{equation}\label{eq:memberships}
                      \E\sum_{\text{keys }K}|K|=O(nd^{1/32}),
\end{equation}
where $|K|$ counts holders. Suppose each name lies in at most
$Q^{O(1)}$ sets and each set has size at most $Q^{O(1)}$.
For any specified matching of $\Omega(h)$ contacts through
covered column pairs at a specified time, one can nominate the
two rows by that time with miss probability
$\exp(-\Omega(d^{1/256}))$ at mean charge
\begin{equation}\label{eq:keycharge}
                    O(Td^{-1/256}+nD^{O(1)})
\end{equation}
per table. The probability bound holds conditional on the
memberships and matching if independent of the new coins.
\end{lemma}
\begin{proof}
Keep a fresh raw mask of rate $p=h^{-1/2}d^{-1/256}$ on all
slots. Add two sampling rules.

\begin{enumerate}
\item A name becomes heavy once it holds more than $d^{1/16}$
keys. From then on take another independent mask in its column
at rate $b=h^{-1/2}d^{2/256}$, including previously arrived and
future rows. The expected number of heavy names is
$O(nd^{-1/32})$ by~\eqref{eq:memberships}. There are thus
$O(n^2d^{-1/32})$ slots in expectation in these columns, and
at most $O(nh)$ ones. Their mask costs $O(Td^{-2/256})$ before
flag charges.
\item Independently select keys with probability $s=h^{-5/8}$.
On each of the first $\lfloor d^{1/16}\rfloor$ memberships of a
name, if the key is selected, learn its full column, including
future rows. Conditional on the trajectory and memberships each
column has request probability at most $d^{1/16}h^{-5/8}$.
This costs $O(Td^{1/16}h^{-1/8})$ before flags, by multiplying
both the location and positive counts by this probability.
\end{enumerate}

Order simultaneous memberships before consulting the column-selection
coins. Retain the observed ones. Nominate all row pairs having
observed positives in columns sharing a key, joining all earlier
observations or memberships whenever a new one arrives. Each such pair
uses two positives and a shared key, so has polynomially bounded
multiplicity per row. All three masks fit~\eqref{eq:keycharge}.

Fix the matching and memberships. At each contact with a heavy
endpoint use its extra mask and the raw mask at the other end.
This misses with probability $1-bp$. Group other contacts by one
chosen shared key per contact. At every such endpoint membership
occurred in the light prefix. A group of size $m$ is seen if its
key is selected or both raw samples hit the group, possibly at
different contacts. With $z=(1-p)^m$ the failure probability is at
most $(1-s)(2z-z^2)$. Put $x=pm$ and
$f(x)=-\log(2e^{-x}-e^{-2x})$. Then
$-\log(2z-z^2)\ge f(x)$ and
\[
           f'(x)=\frac{2(1-e^{-x})}{2-e^{-x}}\ge\frac{x}{1+x},
           \qquad f(x)\ge\frac{x^2}{2(1+x)} .
\]
For $x\le1$ we get $s+f(x)\ge s+x^2/4\ge\sqrt s\,x$. For $x\ge1$
we have $f(x)\ge x/4$. Thus each group misses with probability
at most $\exp(-\sqrt{s}\,pm/4)$. All trials used concern disjoint
slots and distinct key-selection coins. Since $\sqrt{s}\ge b$
and $hpb=d^{1/256}$, multiplying gives the claim.
\end{proof}

\subsection{Generating the sets from earlier admissions}\label{sec:producekeys}

We next show when a growing assignment relation supplies sets
as in Lemma~\ref{lem:keys}. This is a sufficient condition for
the application to Lemma~\ref{lem:closure}. We give the construction
before the admission rule to distinguish the auxiliary samples
from the decisions they implement.

Use at most three tables per dyadic scale $q$ from $d$ through
the dyadic ceiling of $Q$. Each has $O(nq)$ positive slots.
Join two positive slots if their rows and their columns are
both assigned. New rows arrive and assignments are added, so
components only merge. Use a fixed order on newly available
links. A component is small until its size exceeds $q$.
An assignment of the two row names, which can later be used as
column names, must at admission have one of the following
certificates in a specified table, for a fixed $\lambda>0$.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item At least $\lambda q$ disjoint pairs of slots of these rows
are matched inside common small components, including matches
frozen in their last small components at a crossing of the cutoff.
Here the matchings for a row pair are extended at small mergers,
as detailed in Section~\ref{sec:closure}.
\item At least $\lambda q$ disjoint pairs in distinct small
components are matched through listed columns. Insertion of this
assignment joins every such pair.
\end{enumerate}

In case (B) give the two names a key of their own. The total
number of these assignments is $O(n\log(2q))$ in one table.
Immediately before each insertion charge one slot in the smaller
of the two components at each matched pair, with arbitrary ties.
Each charged slot at least doubles its component or leaves the
small regime after the induced links are added. There are $O(nq)$
slots and at most $O(\log(2q))$ charges each. This is a counting
argument and requires no queries to identify the smaller side.

In case (A) use the following nested lists of names, separately in
each table. Name a singleton by its directed slot and concatenate
the lists with the larger component first at every small merger.
A row with $m$ slots in a small component holds the first $m$
names of its list. Keep past memberships, stopping additions
from that component at the first crossing of the size cutoff.
A key has at most $q$ holders, all from its last small component.
At a small merger the number of additions is at most the size
of the smaller constituent, since each row keeps all the
larger-side memberships and adds at most its count from the
smaller side. Thus the total over all rows is $O(nq\log(2q))$.
Each row is deterministically in $Q^{O(1)}$ sets since its
memberships involve only its slots and their last small components.

Two rows share at least the minimum of their two slot counts in
each current small component or frozen last constituent. Distinct
such constituents at a given time have disjoint key lists. Thus
an assignment of kind (A) has at least $\lambda q$ shared historical
keys at admission. Retain each possible key independently at rate
$d^{1/64}/q$. This uses an auxiliary mask on directed slots of the
table, costing $O(Td^{1/64}/\sqrt q)$ in mean before flags.
Follow selected positive keys as rows and links arrive by testing
neighbors through both lists. A selected small component can be
explored via direct probes and the earlier order reproduced on its
known slots. Stop on first crossing, retaining the memberships
\emph{before} that crossing. If an update causes several mergers,
process them in the fixed order on potential links and include all
intermediate small states. Cache direct answers on frozen slots.
A positive ever followed has $Q^{O(1)}$ potential neighbors over
the entire history. This adds $nD^{O(1)}$, including the costs
of the virtual tests.

Conditional on the trajectory the probability of missing a specified
assignment of kind (A) is at most $\exp(-\lambda d^{1/64})$.
The expected total number of retained memberships, including (B)
and summing over all tables, is
\[
                O(nd^{1/64}\log^2(2Q))=O(nd^{1/32}).
\]
Fix a qualifying matching of contacts through new assignments
before sampling keys. A union bound over its at most $Q$ column
assignments gives coverage except with probability
$Q\exp(-\lambda d^{1/64})$. Then apply Lemma~\ref{lem:keys}
conditional on the retained keys.

\begin{corollary}\label{cor:growing}
Under these admission rules, a specified row pair with support
at least a fixed positive multiple of $h$ at a specified time
in a scale-$h$ table is nominated by that time except with
probability $\exp(-\Omega(d^{1/256}))$. The total mean charge over
all tables is $O(Td^{-1/512}+nD^{O(1)})$.
\end{corollary}
\begin{proof}
A matching of this size has a submatching of at least half the size
through the initial list or through new assignments. Use
Lemma~\ref{lem:fixed} at the later arrival for the former, retaining
nominations permanently since those contacts stay present in
the frozen words. Use the key construction and Lemma~\ref{lem:keys}
for the latter. One may discard contacts no longer permitted for
a particular score when picking this submatching. Nominations
use the more permissive relation. Sum the charges using
$\log(2Q)\le d^\rho$. All samples here are auxiliary.
\end{proof}

%% file: degrees.tex
\section{Edges between unlisted high-degree vertices}\label{sec:degrees}

We prove Lemma~\ref{lem:preliminary}. Work with a fresh list
in each phase, independently of the width of the cumulative list.
The main estimate concerns a rectangle of positions positive on
both sides under the hidden map. We sample a smaller rectangle
and ask how the availability of one row or column changes a
prediction on the opposite side. A large change suggests an
assignment. When no such change occurs we transfer a bound on
the smaller rectangle to the required one. Separate estimates
treat edges present only on one side.

\subsection{One observation at scale \texorpdfstring{$s$}{s}}

Use the constants in~\eqref{eq:sparse-parameters}. In the dyadic range
$d^\sigma\le s\le4Q$ set
\begin{equation}\label{eq:thinning}
        a=s^{-\eta},\qquad b=s^{-1/2+\eta/2},\qquad
        p=s^{-1/2-\eta/4},\qquad u=s^{-2}.
\end{equation}
One observation will have mean charge
\begin{equation}\label{eq:observation-price}
              O(Ts^{-\eta/4}+n^{3/2-\alpha/8}D^{O(1)}).
\end{equation}
Freeze both active words at its start. Select eligible rows on
each side by independent exact random thresholds in $[2s,4s)$,
keeping rows whose degree is below the chosen threshold.
Every row of degree at most $s$ is eligible. Each eligible row
has fewer than $4s$ positives.
By Lemma~\ref{lem:threshold} the tests cost
$O(Ts^{-1/2}\log(2s)+nD^{O(1)})$.

Let $R\subseteq C$ be arbitrary latent sets on the source side
fixed before the new samples. In this section $C$ denotes this
local set. Each $i\in R$ must have both $i$ and $g(i)$ eligible.
Outside histories of interest use empty sets. Let $\mathcal F$
consist of the ordered \emph{bilateral} positives $(i,j)$ on
$R\times C$, meaning that $ij$ and $g(i)g(j)$ are both positive
in their frozen words. Use distinct row and column copies even
when the names agree.

\begin{lemma}[Bilateral positives]\label{lem:bilateral}
At charge~\eqref{eq:observation-price} we can learn positives and
make a list $L_s$ of width $Q^{O(1)}$ such that
\begin{equation}\label{eq:bilateral}
 \begin{split}
 \E\big|\{(i,j)\in\mathcal F:\ &g(j)\notin L_s(j),\
               \text{target position still unlearned}\}\big|\\
          &\le O(s^{1-\delta}\E |C|+nQ^{-10}).
 \end{split}
\end{equation}
The procedure has no access to $R,C$ or $g$.
\end{lemma}

We use the observation in both directions, on the same frozen
words. Each time include both eligibility outcomes and any
earlier completed observations in the starting history.
The calculations use the full law there.

\subsection{Extracting assignments by thinning}

Sample independent sets of source rows $A$ at rate $2a$ and
columns $B$ at rate $2b$. Learn eligible source entries on
$A\times B$. Traverse eligible target entries in fixed order with
an independent rate-$p$ mask and read the selected bits. The two
charges total $O(T\sqrt s(ab+p)+nD^{O(1)})$ by the positive
count $O(ns)$.

Consider hypothetical independent fair thinnings $S\subseteq A$,
$J\subseteq B$. At each target entry $e$ let $X_e$ in this section
be the indicator that the probability of a positive there is
below $n^{-1/32}$ given only the starting history, $S,J$, the
eligible source answers on $S\times J$ and the earlier target
mask history. In particular the predictor sees neither the larger
sets $A,B$ nor any source answers outside the thinned rectangle.
From the current target traversal it uses just the previous mask
decisions and their selected answers. A bar denotes
averaging over the thinnings with the actual samples, input and
target mask fixed. For $i\in A,j\in B$ take the differences of
averages
\begin{align*}
 I_{e,i}&=\E[X_e\mid i\notin S]-\E[X_e\mid i\in S],\\
 J_{e,j\mid i}&=\E[X_e\mid i\in S,\ j\notin J]
                         -\E[X_e\mid i\in S,\ j\in J].
\end{align*}
These quantities can be computed by free enumeration from the
available record. Read every additional address with $\bar X_e<1/2$
or a displayed difference exceeding $u$. These extra reads do
not enter the predictions. On each such address
$1-\bar X_e\ge u/4$. For a random thinning the expected sum of
the positive marginals is at most $4ns$, so the expected number
of extra addresses is $O(ns n^{1/32}/u)$. Even direct probes there
with the virtual tests fit the second term of~\eqref{eq:observation-price}.

For a positive read at $e=(w,k)$ insert $i\mapsto w$ into a
preliminary row list if $I_{e,i}>u$, and $j\mapsto k$ into a
preliminary column list if $J_{e,j\mid i}>u$ for some $i$.
There are $O(u^{-2})$ possible names per address in each list.
Indeed, in the Fourier basis of independent fair signs with absence
positive, writing row and column indices in their separate copies,
\[
      I_{e,i}=2\widehat X_e(i),\qquad
      J_{e,j\mid i}=2\big(\widehat X_e(j)-\widehat X_e(i,j)\big).
\]
Apply Parseval, counting distinct $j$ in the second assertion.
Every target name has $O(Q/u^2)$ preimages. Drop assignments at
source names with more than $Q^{40}$ choices. These heavy names
in both roles affect at most
\begin{equation}\label{eq:heavy}
              H_*=O(nQ^2s^4/Q^{40})
\end{equation}
edges of $\mathcal F$, using both degree bounds. In particular
$H_*/(ab)=O(nQ^{-10})$.

For each eligible $i\in A$ form the public set of target columns
reached via its positive neighbors in $B$ and their retained column
assignments. Add every assignment to an eligible target row having
at least
\[
                        k_0=\lceil b s^{1-\delta}\rceil
\]
positives in this set. Take the union with \emph{all} retained
preliminary row assignments to get $L_{\rm row}$. Its width is
$Q^{O(1)}$ by the two degree bounds and the retained list width.

To implement this step, in the full eligible target table an event
is a row and one of these sets with at least $k_0$ positives.
Its witnesses are all positives in the intersection. At a positive
flag, all events using the slot and their witnesses can be found with
$D^{O(1)}$ direct probes since each column is in $Q^{O(1)}$ sets
of size $Q^{O(1)}$. In a uniform ordering take successive first
marks. Each time report and remove the event found and all events
with intersecting witness sets. At least $k_0$ marks disappear.
The reverse sum in the proof of Lemma~\ref{lem:fixed} with at
most $O(ns/k_0)$ successes, now over $O(n^2)$ slots without
truncation, gives charge
\[
                 O(n+T\sqrt s/k_0+nD^{O(1)}).
\]
This fits since $\sqrt s/k_0\le s^{-\eta/2+\delta}$. The scan
reports every required assignment. Consequently a sampled row
missing its true image in $L_{\rm row}$ has fewer than $k_0$
bilateral contacts in $B$ with correct retained column assignments.

\subsection{Bounding low predictions on the smaller rectangle}

On $(i,j)\in\mathcal F$ abbreviate $X_{(g(i),g(j))}$ to $X_{ij}$.
Let $V^+$ count its low predictions ($X_{ij}=1$) summed over
$i\in S,j\in J$ in this rectangle. Let $Z^+$ count those also
target masked. With input, latent data and thinning fixed, the
current mask coin is fresh, so $\E Z^+=p\,\E V^+$.

Return to the prior given the thinned source answers, with just
the conditioning used to define the prediction. Any partial
injection on $m$ names specifies at most $Qm$ ordered eligible
target slots via known positive source positions having both
endpoints in its domain. At each specified position, given the past,
a masked positive with low prediction has probability at most
$n^{-1/32}$. Thus by exposing the specified positions in order the
chance that some such injection has $K m$ hits is at most
\[
                   n^{2m}\binom{Qm}{Km}n^{-Km/32}.
\]
For example take $K=1024$ and $c_*\le1/128$. If $Q<K$ the
event is impossible. Otherwise $\binom{Qm}{Km}\le(\mathrm e Q/K)^{Km}$
makes the sum over $m\ge1$ at most $O(n^{-12})$. Apply to the actual
restriction to $(R\cap S)\cup(C\cap J)$. The uniform bound over
injections is needed since this restriction can depend on the
answers. Taking expectations and averaging over the thinning gives
\begin{equation}\label{eq:smaller}
       \E\bar V^+\le
          O\big((a\E|R|+b\E|C|+n^{-8})/p\big).
\end{equation}

\subsection{Two transfers and the transposed tables}

We pass first to all columns in the sampled rows and then to all
rows. Bounds on sums of absolute errors will allow us to select the
remaining columns after seeing later observations.

\begin{proof}[Proof of Lemma~\ref{lem:bilateral}]
In row $i\in R$ let $V_i$ count low predictions in $\mathcal F$
with $i\in S$, let $V_i^+$ restrict also to $j\in J$, and let $H_i$
instead restrict to $j\in B\setminus J$. Conditional on the fixed
input, latent data, $S,J$ and target mask, the columns of $B$
outside $J$ are independent with probability $b'=b/(1-b)$.
They have no effect on the predictions. By variance and averaging
over the thinning,
\[
   \E\sum_{i\in R}|\bar H_i-b'(\bar V_i-\bar V_i^+)|
                       \le a\sqrt{4b's}\,\E|R|.
\]
A row outside $S$ contributes zero to the unaveraged quantity.
For $i\in A$ with true assignment missing from $L_{\rm row}$,
\begin{align*}
 \bar H_i-\bar V_i^+
     &=\sum_{j\in B:(i,j)\in\mathcal F} J_{(g(i),g(j)),j\mid i}/4\\
     &\le k_0+u s+\#\{\text{heavy column neighbors in the row}\}.
\end{align*}
Every large positive difference gives the correct column assignment
before pruning, and fewer than $k_0$ survive. The $1/4$ comes from
the two fair thinning coins. The other sampled rows cost nothing
in this inequality when multiplied by the indicator of a miss.
Use~\eqref{eq:smaller}, the expected $2a\E|R|$ sampled rows, and
divide by $b'$. Since $1/(pb),1/(pa),\sqrt{s/b},k_0/b$ are all
$O(s^{1-\delta})$, we get
\begin{equation}\label{eq:first-transfer}
   \E\sum_{i\in R:g(i)\notin L_{\rm row}(i)}\bar V_i
            \le O\big(a s^{1-\delta}\E|C|+H_*/b+n^{-6}\big).
\end{equation}

For $j\in C$ let $U_j$ count all its low predictions in
$\mathcal F$, $V'_j$ those from $i\in S$ and $H'_j$ those from
$i\in A\setminus S$. By the same argument with $a'=a/(1-a)$,
\[
   \E\sum_{j\in C}|\bar H'_j-a'(\bar U_j-\bar V'_j)|
        \le \E\sum_{j\in C}\sqrt{a'\deg_{\mathcal F} j}
        \le O(\sqrt{as}\,\E|C|).
\]
Here $\deg_{\mathcal F} j$ counts positions in column $j$.
Only $\sum_j\deg_{\mathcal F}j\le4s|R|$ is used. Put
$\ell_j=|\{i\in A:(i,j)\in\mathcal F,\ g(i)\in L_{\rm row}(i)\}|$.
For any $W\subseteq C$, even selected after later observations,
\begin{align*}
 \sum_{j\in W}(\bar H'_j-\bar V'_j)
       &\le\sum_{j\in W}\ell_j+H_*+2us|R|,\\
 \sum_{j\in W}\bar V'_j
       &\le\sum_{i\in R:g(i)\notin L_{\rm row}(i)}\bar V_i
                                      +\sum_{j\in W}\ell_j .
\end{align*}
The first difference uses $I_{e,i}/2$ over sampled neighboring
rows. A large positive difference either assigns the row or charges
a heavy name. The second inequality splits by row success.

Transpose the frozen tables, restricting their old row indices to
eligible rows. Each has $O(ns)$ ones. Use the static assertion of
Lemma~\ref{lem:fixed} at $h=s$ and $c_1=1$ through $L_{\rm row}$ on
the column alphabet of this transpose. Its logarithmic condition
holds since $\rho<\sigma/512$. The extension cost fits
\eqref{eq:observation-price}. The $\ell_j$ contacts are disjoint at
their two endpoints. Thus for $W$ the columns still unlisted
by this extension, $\ell_j<a s^{1-\delta}$ for $j\in W$ when $s$
is large, since $1-\eta-\delta>1-1/64$. Take this extension and
the row list into $L_s$ with both orientations.

Combining the two inequalities with the absolute error estimate
bounds $\E\sum_{j\in W}\bar U_j$ by a constant times
\[
  \frac1a\left(
       a s^{1-\delta}\E|C|+H_*/b+n^{-6}
                    +us\E|R|+\sqrt{as}\,\E|C|\right).
\]
Here we used~\eqref{eq:first-transfer}. The bound is
$O(s^{1-\delta}\E|C|+nQ^{-10})$ by~\eqref{eq:heavy} and
\eqref{eq:thinning}. Every unlearned target contributes at least
$1/2$ to its $\bar U_j$ because entries with $\bar X_e<1/2$
were read. This proves~\eqref{eq:bilateral}.
\end{proof}

\subsection{Positives on only one side}\label{sec:unilateral}

Let $L$ be the incoming list held fixed through a pass and $B_0$
its latent miss set on the source side. We will take $C\subseteq B_0$.
In addition to Lemma~\ref{lem:bilateral} we bound the expected number
of frozen positives on one side at $i\in R$ with $j\in C\cup B_0^c$,
zero on the other side and still unlearned. The bound is
\begin{equation}\label{eq:unilateral}
                      O(s^{1-\beta}\E|C|+nQ^{-10}).
\end{equation}
Use it in both directions. Here the exceptional target sets
in~\eqref{eq:onesided} suffice.

For the analysis the label $J_0$ records $g|_C$, including its
domain, with a dummy value on discarded histories. Its entropy
is at most $O((1+\E|C|)\log n)$. From this label and public
information enlarge $L$ temporarily by these assignments, calling
the result $L'$ in the analysis. Take the union of positions in
rows $i\in C$ with $w=g(i)$ and
\[
                       j\in (L')^{-1}(T_w\cup N_P(w)).
\]
Use the frozen version of $P$. Every positive of interest is in
this union by~\eqref{eq:onesided}, since the assignment of $j$
is in $L'$. Its size is at most $n^{2-\alpha}D^{O(1)}$. The
procedure uses neither this union nor the label.

Traverse all eligible ordered entries of the frozen word in fixed
order as in Lemma~\ref{lem:onepass} with
$\theta=n^{-1+\alpha/4}$ and mask probability $p$ of
\eqref{eq:thinning}. The high reads cost
$O(ns/\sqrt\theta+nD^{O(1)})$ in mean using reciprocal prices.
The low reads cost $O(Tp\sqrt s+nD^{O(1)})$. These fit
\eqref{eq:observation-price}. With $l=(\alpha/8)\ln n$ in
\eqref{eq:pass} the expected count of unread positives under
consideration is at most
\[
           \frac{\mathrm e^l\theta\, n^{2-\alpha}D^{O(1)}
                                +H(J_0)/p}{l}.
\]
This implies~\eqref{eq:unilateral} since $1/p\le s^{1-\beta}$
and the terms independent of $|C|$ fit $O(nQ^{-10})$ for
sufficiently small $c_*$. In either direction the inverse list
and inverse label have the same size bounds.

\subsection{Stopping a pass over degree scales}\label{sec:stop}

A pass uses many observations at different scales. We stop at
one independent time shared by all scales. This makes the chance
that a vertex has just crossed a scale small enough to charge
its entire remaining degree.

Let $z_i$ be the rounded degrees in the union at the start of the
pass. Hold the list $L$ and the corresponding $B_0$ fixed for its
analysis. Run $\lceil s^\beta\rceil$ observations at each dyadic
$d^\sigma\le s\le4Q$, spaced evenly over $[0,1)$ starting at
zero. Use fixed priorities for ties. Each observation freezes the
two remaining words at its start and uses~\eqref{eq:bilateral}
and~\eqref{eq:unilateral} in both directions. Designate positives
returned by the direct source, target, additional prediction and
one-sided bit reads on the side where found. Remove them before
the next observation. This includes every read counted as a
discovery in those two estimates. A hidden probe inside a predicate
or scan need never be designated.

In the analysis at scale $s$ use
\[
  C_s=\{i\in B_0:z_i\ge s^{1-\kappa}\},\qquad
  R=\{i\in B_0:z_i\ge s,\ \text{current union degree}\le s\}.
\]
These are fixed before the new samples and satisfy the hypotheses.
For the reverse direction use their images. Frozen words can be
used again with a more informed prior. The new samples at each
observation are independent of all earlier sampling tapes.

Stop at an independent uniform time in $[0,1)$, including all
observations at or before it. This defines a finite distribution
on prefixes. For the estimates run the full trajectory without
using the stop to control any decisions. Call the stopped rounded
degrees $x_i$, the remaining union $F$, and the latest observation
at $s$ the selected observation there. Combine its lists in both
directions over all scales with $L$ to obtain $L_*$. Keep the
stopped words fixed through the next extension. At each dyadic
$s$ in the range use Lemma~\ref{lem:fixed} on rows selected by
the same fresh eligibility test as before, through $L_*$ with
threshold $\lceil s^{1-1/64}\rceil$. Add all outputs and their
transposes to the list. Every scale uses this same $L_*$ as input.
These probes need not designate any positives. Write $B^+$ for
the new miss set.

By~\eqref{eq:observation-price} the observation charges sum to
$O(Td^{-\sigma\beta}+n^{3/2-\alpha/8}D^{O(1)})$ per pass, since
$\eta/4-\beta>\beta$ and the number of observations is polynomial
in $Q$. The final extensions have the same bound. The list width
remains polynomial in $Q$ after any fixed number of passes. Each
pass uses only a bounded number of successive extensions and
unions of polynomial width.

\paragraph{Late vertices.}
For a vertex of stopped scale $x_i=s$ call it late if its degree
before the selected observation at $s$ exceeded $s$. This can
happen only within $s^{-\beta}$ units of time after its degree
first reached at most $s$. Thus the expected number of late
vertices in $B_0$ of stopped scale $s$ is at most
$s^{-\beta}\E|C_s|$. Here we use the independent stop on a fixed
full trajectory.

\paragraph{Unilateral edges.}
Call an edge unilateral if only one of its two positions is positive
in the stopped words. Assign each such edge meeting $B_0$ to its
endpoint of smaller stopped scale \emph{among endpoints in $B_0$},
with fixed ties. If $N_s$ counts the ones assigned at scale $s$
in the tested range, then
\begin{equation}\label{eq:Ns}
               \E N_s=O(s^{1-\beta}\E|C_s|+nQ^{-10}).
\end{equation}
Indeed, charge late vertices by $s$ each. At a nonlate endpoint
we have membership in $R$ at the selected observation and the other
endpoint belongs to $C_s\cup B_0^c$. If already unilateral at
that observation, use~\eqref{eq:unilateral}. The index selected
at a fixed stop time is deterministic, so averaging over the stop
is valid.

If the edge was bilateral, the first designation on either side
was within $s^{-\beta}$ before the stop. At the endpoint in question
the union degree was at most $s$ already before this designation.
Even in a large batch there are at most $s$ such first designations
at a vertex from the time its degree reaches $s$ or less, counting
only designations with this pre-batch property. Each has a window
of possible stops of length at most $s^{-\beta}$. Only vertices
of starting scale at least $s$ contribute, proving~\eqref{eq:Ns}.

\paragraph{Bilateral incidences.}
For a nonlate $i\in B^+$ of stopped scale $s$, fewer than
$\lceil s^{1-1/64}\rceil$ bilateral incidences lead to a vertex
listed by $L_*$, since they give a matching at the final extension.
For the others whose opposite endpoint has starting scale at
least $s^{1-\kappa}$ the expected count summed over these rows
is at most
\begin{equation}\label{eq:remain-bilateral}
                  O(s^{1-\delta}\E|C_s|+nQ^{-10})
\end{equation}
by~\eqref{eq:bilateral}. The opposite endpoint belonged to $C_s$,
is still missing after the selected column extension and the two
positives survive. No upper bound on the opposite degree relative
to $s$ was used. We pay for smaller starting scales from an estimate
at the preceding pass.

\subsection{From a count of vertices to a count of edges}

We now improve a moment of the degrees on unlisted vertices.
The same floor $d$ works in every pass. Only the exponent of the
moment changes.

\begin{proof}[Proof of Lemma~\ref{lem:preliminary}]
Start with $p_{\rm old}=1$ and the empty list. Maintain
\begin{equation}\label{eq:moment}
           \E\sum_{i\in B_0}z_i^{1-p_{\rm old}}=O(nd^\sigma).
\end{equation}
This holds initially. Use one pass to replace $p_{\rm old}$ by
$p_{\rm new}=(1-\kappa)p_{\rm old}$ until the new value is at
most $\kappa$. There are a fixed number of passes. For one such
pass put $t=p_{\rm new}$. We first note that
\begin{equation}\label{eq:payment}
        \sum_{s\ge d^\sigma}s^{1-t-\beta}\E|C_s|=O(nd^\sigma),
\end{equation}
summing on dyadic scales. Indeed $i\in C_s$ implies
$z_i\ge s^{1-\kappa}$ and
\[
        (1-\kappa)(1-p_{\rm old})-(1-t-\beta)=\beta-\kappa>0.
\]
Use~\eqref{eq:moment} and the convergent dyadic sum of
$s^{-(\beta-\kappa)}$.

To prove~\eqref{eq:moment} for $B^+,x_i,t$, vertices with
$x_i<d^\sigma$ cost at most $nd^\sigma$. For each other $i\in B^+$
of scale $s=x_i$ pay $s^{-t}$ per remaining union incidence.
This pays at least $x_i^{1-t}/2$ in total at that vertex.
\begin{enumerate}
\item For unilateral edges assigned within the tested range use
twice the weight at the smaller endpoint from~\eqref{eq:Ns}, and
use~\eqref{eq:payment}. Those assigned below the range number at
most $nd^\sigma$, and two unit payments per edge suffice.
\item Pay late rows in full using the late count. For other
bilateral incidences leading to listed assignments use the final
extension count, and for those in~\eqref{eq:remain-bilateral}
use that estimate. These costs fit~\eqref{eq:payment} since
$\delta,1/64\ge\beta$, $|\{i\in B^+:x_i=s\}|\le|C_s|$ and the
additive $nQ^{-10}$ sums to $O(n)$.
\item The remaining opposite endpoints $j$ belong to $B_0$ with
$z_j<s^{1-\kappa}$. Thus $s^{-t}\le z_j^{-p_{\rm old}}$.
A fixed $j$ receives at most $z_j$ such incidences, so use
\eqref{eq:moment}.
\end{enumerate}
This proves the induction. In one last pass use~\eqref{eq:moment}
with $p_{\rm old}\le\kappa$ but count only edges having both
endpoints in $B^+$ at stopped scales at least $d$. Orient each
from the smaller stopped scale $s$ with fixed ties.
Equation~\eqref{eq:Ns} covers unilateral edges. For bilateral edges
the opposite endpoint has $z_j\ge s$ and is unlisted even at the
end, so the late count and~\eqref{eq:remain-bilateral} suffice.
Consequently the expected number is at most
\[
       O\left(\sum_{s\ge d}(s^{1-\beta}\E|C_s|+nQ^{-10})\right)
                                   =O(nd^{-\kappa}).
\]
Here $(1-\kappa)(1-p_{\rm old})-(1-\beta)\ge\beta-2\kappa=2\kappa$,
so~\eqref{eq:moment} leaves the factor
$d^{\sigma-2\kappa}\le d^{-\kappa}$. This proves the claimed
internal edge bound. The fixed number of passes keeps the stated
charge and polynomial width.
\end{proof}

%% file: density.tex
\section{Controlling density during deletions}\label{sec:density}

We prove Lemma~\ref{lem:density}. The required assertion must hold
for a set selected using the whole remaining graph. A public upper
estimate will control sampled counts simultaneously on all rectangles.
In the opposite direction we can afford to check only connected
rectangles. We decode them in the fixed graph $Z_0$ from
Section~\ref{sec:phase}, so the meaning of a check is independent
of which row happens to arrive last.

\subsection{Activating and traversing a row}\label{sec:activation}

The density and closure procedures use separate instances of
the following activation rule. Take dyadic scales from the
dyadic ceiling of $Q$ downwards, through $h>d$ here and through
$h=d$ for closure. A row activates once per reached scale, with
current degree at most $4h$, always by the time its degree is at
most $h$ at stabilization. At the top activate every row.
After the preceding activation the degree is at most $8h$.
At the next scale use a fresh independent uniform integer threshold
in $[2h,4h)$ and activate if the degree is below it. On a negative
decision check again after another $h$ incident deletions. The
previous negative ensured degree at least $2h$, so this cannot
miss the deadline. Catch up after a batch. There are constantly
many tests per row and scale. Lemma~\ref{lem:threshold} gives
total mean charge $O(Td^{-1/2}\log(2d)+nD^{O(1)})$.

Activate rows one at a time for density. At activation freeze this
row of $Y'$ by saving its public deletion rule and traverse its
entries immediately in a fixed order. With $A=A_{\rm vol}$ and
$\epsilon=1/11200$, use
\[
                      \tau=\epsilon A h^2/n,\qquad p=h^{-3/4}.
\]
At a position with conditional positive probability $b>\tau$ read
it. At every other position record the designation \emph{low}
and read with fresh probability $p$. Record decisions, coins and
answers, using the public record for posteriors. Delete all sampled
positives and all positives from high reads at the end of the row.
Perform the two checks below on the completed row before choosing
the next one.

\subsection{A public upper bound on the sample}

At scale $h$ and for fixed row and column sets $S,J$ put
$k=|S|+|J|\ge1$ and $L=\tau |S||J|$. Let $W=W(S,J)$ count the
sampled low positives so far on $S\times J$. The public check
requires
\begin{equation}\label{eq:public-check}
                        W\le 4pL+\epsilon p h k .
\end{equation}
Test all such sets by free public computation. Upon any failure
learn the entire original graph, after which all remaining operations
are free. Equivalently mark a public terminal event, delete all
remaining active positives and finish by computation, without
releasing any private history.

Condition on the allowed public record at the start of this
procedure. At each slot the traversal location, low designation
and posterior $b$ are known before the fresh coin. Thus for
$\lambda\ge0$ the terminal count, including arbitrary intervening
public actions and stopping at any fallback, satisfies
\[
                \E e^{\lambda W}\le
                         \exp((e^\lambda-1)pL).
\]
Indeed, subtract $(e^\lambda-1)p\tau$ from the exponent at each
low slot in the rectangle for a supermartingale, and use that these
slots are distinct. At this scale there is only one traversal of
each ordered position. The terminal count dominates all prefix
counts.

Take $\lambda=\max(1,\ln(n/(h^4k)))$. When $\lambda>1$, the
bound $L\le\epsilon h^3 k^2/n$ gives $e^\lambda L\le\epsilon k/h$.
When $\lambda=1$ the term $4pL$ suffices. Failure for these sets
has probability at most
\[
                   \exp(-\epsilon\lambda h^{1/4} k/2).
\]
There are at most $\binom{2n}{k}$ choices and
$\ln(2\mathrm e n/k)=O(\lambda+\ln(2h))$. After increasing the
floor this exponential is at most $(2\mathrm e n/k)^{-16k}$.
Summing gives $O(n^{-12})$ per scale, using
$k\ln(2\mathrm e n/k)\ge\ln(2\mathrm e n)$ for $1\le k\le2n$.
The fallback charge is negligible. The calculation conditions
on the public record throughout.

\subsection{Checking connected sets at the latest row}

Now fix the input and the records at the start of this procedure,
so $Z_0$ is fixed. Let $V=V(S,J)$ be the actual number of low
positives traversed on that rectangle so far, including unobserved
ones. Designations are predictable before the fresh traversal
coins even under this conditioning. At any bounded stopping time,
\begin{equation}\label{eq:mg}
               \E\exp((1-\mathrm e^{-1})pV-W)\le 1 .
\end{equation}
For each low positive the conditional factor is
$e^{(1-\mathrm e^{-1})p}(1-(1-\mathrm e^{-1})p)\le1$.
All other increments are zero. Current coins have not been used
in earlier decisions and the history is finite.

Make a fixed bipartite graph $\widehat Z$ with one row and one
column copy of each vertex and both directed copies of each edge
in $Z_0$. When row $i$ completes its traversal at $h$, enumerate
rooted ordered tree codes with root the row copy of $i$. Use all
sizes $1\le k\le2n$, plane rooted tree shapes of this size and a
neighbor index from $1$ to $Q$ per tree edge, with neighbors
ordered by vertex name in $\widehat Z$. Ignore invalid decodings
and require distinct vertices. Each connected set of $k$ vertices
containing the root occurs by encoding a spanning tree. The number
of codes per size per root is at most $(4Q)^k$, since a traversal
of a tree shape is specified by $2(k-1)$ up or down steps.

A Boolean check at a code asks whether its decoded row and column
sets $S,J$ are valid, every row of $S$ has completed its traversal
at this scale, and
\begin{equation}\label{eq:connected-check}
                     W<pV/2-\epsilon p h k .
\end{equation}
On a true answer recover and delete every still residual incidence
in $S\times J$. Evaluate all checks at a given arrival on the same
recorded traversals, combining overlapping deletion requests.

For the probability estimate take the stopping time immediately
after the traversal of this named root, or at the end of the phase
if the root never activates. For each fixed root and code the decoded
sets are fixed by $Z_0$, regardless of arrival order. Condition
\eqref{eq:connected-check} implies the exponent
in~\eqref{eq:mg} exceeds $\epsilon p h k$. Hence each potential
check has probability at most $\exp(-\epsilon k h^{1/4})$ of
giving a true answer. This is a joint bound including activation
and the completed-row condition. We have not conditioned on the
root actually activating or being the latest row.

A code of size $k$ uses $O(k)$ entire row or column reads on $Z_0$
for decoding, determining $V$ and recovering the deletion set.
Only $Z_0$ and the public saved masks and designations are needed.
The unscaled charge on either answer is
$O(k(\sqrt{nQ}+D^{O(1)}))$. Use the Boolean scaling rule of
Section~\ref{sec:rare} with $\exp(-\epsilon k h^{1/4}/2)$ on
false and its reciprocal on true. Over all possible roots at
scale $h$, checks and positive recoveries cost at most
\begin{align*}
 O\left(n(\sqrt{nQ}+D^{O(1)})
       \sum_{k\ge1} k(4Q)^k e^{-\epsilon k h^{1/4}/2}\right)
              =O(Th^{-1}+nD^{O(1)}h^{-1}).
\end{align*}
Here $\log(2Q)\le d^\rho\le h^\rho$ with $\rho<1/4$, so the
exponential absorbs any fixed powers of $Q$ for sufficiently large
floor. Code counts involve only $Q$, even when the probe count
involves a much larger $D$.

\subsection{The simultaneous bound}

We combine the connected checks to obtain a statement for arbitrary
sets at stabilization. All degrees and volumes in the conclusion
are current, even if a vertex was first seen at a much larger degree.

\begin{proof}[Proof of Lemma~\ref{lem:density}]
Take any set $S$ of rows activated at $h$ and any column set $J$.
Decompose the induced bipartite graph $\widehat Z[S,J]$ into
connected components. Each component with an edge has a latest
activated row. Its code was tested at that row. Since then $V,W$
for the component are unchanged and $Y'$ only shrinks. If
\eqref{eq:connected-check} held, no residual incidence survives
there. Otherwise its remaining count is at most
$V\le 2W/p+2\epsilon h k'$ with $k'$ its vertex count, since
every high positive was learned. Isolated vertices contribute
zero. Summing and applying~\eqref{eq:public-check} gives for
ordered incidences
\begin{equation}\label{eq:rectangle-density}
          e_{Y'}(S,J)\le
          8\epsilon A h^2|S||J|/n+4\epsilon h(|S|+|J|).
\end{equation}

For $U$ as in~\eqref{eq:density} orient its internal edges from
smaller to larger current degree with fixed ties. Take
\[
           S_h=\{i\in U:h/2< r_i\le h\},\qquad
           J_h=\{j\in U:r_j>h/2\}.
\]
Every oriented edge is covered, since all current degrees in $U$
exceed $d$. Also
\[
       Ah|J_h|/n\le2,\qquad
       \sum_h h|S_h|\le 2\operatorname{vol}_{Y'}(U),\qquad
       \sum_h h|J_h|\le 4\operatorname{vol}_{Y'}(U).
\]
The first bound uses current volume. Equation~\eqref{eq:rectangle-density}
therefore gives $2e_{Y'}(U)\le112\epsilon\operatorname{vol}_{Y'}(U)$,
as required.

The low masks cost $O(Th^{-1/4}+nD^{O(1)})$ at $h$ since there
are at most $4h$ frozen positives per row. On high tests the
conditional mean $2\sqrt b$ is at most $2b/\sqrt{\tau}$ apart
from the flagged-zero supplement in Lemma~\ref{lem:flags}. Each
row has at most $4h$ high hits at this scale. Their total payment
in expectation per row is at most $8\sqrt{n/(\epsilon A)}$.
There are at most $nD$ flagged addresses per scale. Summing over
the scales, thresholds and two checks proves the charge in the
lemma.
\end{proof}

%% file: closure.tex
\section{Maintaining the list under adaptive updates}\label{sec:closure}

We prove Lemma~\ref{lem:closure}. The changing list has two roles.
It matches neighbors to suggest assignments between rows, and each
new row assignment can immediately be used to match columns. We
describe an exact decision rule on the ideal trajectory and the
private observations implementing it. The distinction matters
when a mask has been sampled but has not yet prompted an action.

\subsection{Which information is available}\label{sec:records}

The canonical process uses the input and specified deciding coins.
Only its prescribed outcomes can influence another rule. Auxiliary
observations, including searches for candidates and corrections,
remain private. A public posterior integrates out private data.
The costs at a public record apply in mean over the finer histories
if the same test is made there. If a redundant observation can be
omitted, this only removes a nonnegative charge. A privately cached
bit becomes available to another rule only when that rule itself
would acquire it. In particular no posterior rule is told that a
correction was needed.

We use two kinds of independence.
\begin{itemize}
\item Purely auxiliary observations never influence canonical
decisions. For the probability of missing a nomination or a
component, fix the input and the complete canonical trajectory.
Boolean checks recover the decisions exactly even on a miss.
\item Some deciding masks are used at a row and scale only until
the first action credited to that mask. No eligibility report,
rejected sample or unsuccessful proposal from it is public. Fix
the input, the past before a fresh mask and every other random
tape. In a hypothetical continuation suppress just those actions.
Other rules still use their prescribed functions of the visible
history. Stop upon reaching an impossible public history. Until
an action of this mask is chosen, actual public actions agree with
the continuation, by the fixed priority and the fact that a rejected
action never changes the history. Thus errors up to and including
the decision to act can be bounded on the independent continuation.
We count the distinct tests that can matter, without conditioning
on a future successful action. For one rule below we suppress only
its predictions, retaining its fallback test.
\end{itemize}

Throughout, the saved word for a directed row is the frozen
$Z_0$ with the public deletion mask at the indicated time. The
word is recovered when needed. The Boolean pricing of
Section~\ref{sec:rare} applies whenever a check needs polynomially
many in $Q$ row and column reads. The number of checks will be
$nQ^{O(1)}$ and the expected number of true checks at most
$nQ^{O(1)}\exp(-\Omega(d^{1/256}))$.

\subsection{Row arrivals and the public vertex set}

Use the activation rule of Section~\ref{sec:activation} down to $d$,
with its own fresh thresholds. On activation save the current row.
The following entry rule keeps the volume of $H$ small, while
preventing high-degree vertices from having most of their neighbors
already in $H$.

Upon activation at $d$ put a vertex into $H$ as a seed if outside
it. At another vertex $v\notin H$ let $h$ be its smallest activated
scale. After catching up on activations, $h/2<r_v\le4h$. Let
$m_v$ count its remaining neighbors in $H$. Enter $H$ if
$m_v\ge0.9 r_v$, or if $m_v\ge0.7 r_v$ and a sample indicates
at least $0.8$ of its current positives in $H$. The sample uses
a fresh independent mask of rate $\tau=h^{-3/4}$ on the row at
activation, counting surviving positives. Use a fixed convention
when the sample is empty. Admit all qualifying vertices in a wave
using the common pre-admission set, order simultaneous entries
by name, and repeat before the next deletion.

Each entering nonseed of degree $s_v$ uses at least $0.7s_v$ edges
to earlier vertices. Each edge can be so used once and was present
at both entries. Thus
\[
             0.7\sum_{\rm nonseed}s_v\le\tfrac12\sum_{v\in H}s_v .
\]
Seeds enter at degree at most $4d$, proving the entry sum in the
lemma. At stabilization the exact compulsory condition applies
to every vertex still outside $H$.

Use the sample to predict the decision. Disagreement with the rule
requires an additive error of order $r_v\tau$ in at least one of
the two counts, with probability $\exp(-\Omega(h^{1/4}))$ per
state on the continuation suppressing that vertex's nonseed
entry. Its test changes only on a scale change, deletion at the
vertex or entry of a neighbor. There are $Q^{O(1)}$ such changes.
For a row with a new scale or deletion check the row. For entry
of a neighbor use a Boolean check for each possible neighbor ordinal
of the entering vertex, in the current graph with neighbors ordered
by name. Such a check reads at most two rows internally. After
a wave, check affected neighbors against the newly enlarged set
before further deletions. A true check recovers the affected row
and the correct decision. Privately known sample hits suffice
to predict all decisions, even when a sampled neighbor enters later.
The masks cost $O(Td^{-1/4}+nD^{O(1)})$ in total, by at most
$4h$ positives per activation row and a geometric sum.

\subsection{Directed tables and the assignment rule}\label{sec:admissions}

At each scale $h$ use three tables of directed slots. In the first,
both sides' rows arrive at their scale-$h$ activations. In each
other table one side is left, using these same activation rows.
The other is right, using rows frozen at entry into $H$. The entry
sum gives $O(nh)$ ones in each table. A left row has at most $4h$
ones. A right row may have many more. Each slot is governed by
the saved deletion mask of its \emph{first} index. In particular
the two orientations of a graph position can differ.

In each table join positive slots when both their rows and their
columns are assigned by $L$. At a row arrival make its positive
slots singleton components and insert all available links.
At an assignment insert every newly available link. Process
links in a fixed order. Components only merge and remain present
despite subsequent discoveries. A component ceases to be small
when its size exceeds $h$. Designate all positions of such large
components for learning, also upon later growth. For each opposite
pair of present rows still unassigned to each other use two scores.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item Keep matchings inside small components, allowing any column
names. At a merger staying small extend the old matching by pairing
the remaining slots of these rows in fixed order. This achieves
the minimum of their two row counts in the merged component.
At a merger crossing the cutoff or meeting a large component
freeze the constituent matchings forever. Count all current and
frozen matches.
\item Take a maximum matching through listed columns between slots
in \emph{distinct} small components. Use a canonical tie rule
separately in each connected component of this bipartite graph.
Recompute the score on changes.
\end{enumerate}

Fix $\lambda=a/64$ with $a=1/200$ as in Lemma~\ref{lem:closure}.
With score $m$ and the corresponding sampled count $z$ described
below, insert the assignment if
\begin{equation}\label{eq:admit}
              m\ge4\lambda h
       \quad\text{or}\quad(m\ge\lambda h\ \text{and}\ z\ge2\lambda \tau h).
\end{equation}
Make one insertion at a time in fixed priority, crediting a single
table and type. Each assignment is permanent. When the score lies
between the thresholds the analysis permits either sampling decision.

\paragraph{Width.}
An (A) admission uses slots witnessing the opposite row in their
last small component. There are at most $h$ names per slot.
For a (B) admission each matched pair becomes connected by that
insertion. Either both end up in the same still small component
or this is the slot's final possible distinct-component use.
Thus a fixed slot can witness at most $h+1$ different opposite
rows at admissions. Divide by the $\lambda h$ matched pairs per
insertion, using at most $Q$ slots at a row. This gives
$O_\lambda(Q)$ additions per vertex per table. In particular
there are at most $nQ^{O(1)}$ public records including activations
and deletions. These are exactly the two admission certificates
of Section~\ref{sec:producekeys}. Its doubling count gives
$O_\lambda(n\log(2h))$ total (B) admissions per table.

\paragraph{Matching guarantee.}
At stabilization let $h$ be the smallest dyadic at least
$\max(d,r_v,r_w)$. Both rows are in the first table, and every
contact between residual slots has small components on both sides.
A matching contributes at most the (A) score within components
and the (B) score between components. An unlisted pair has both
scores below $4\lambda h$. As $h<2\max(d,r_v,r_w)$ this proves
the first matching assertion. For $v\notin H,w\in H$ use the
corresponding extra table at the least $h\ge r_v$. This gives
the one-sided bound by the same calculation.

\subsection{Sampling the two scores}

For both scores the private prediction is to use the sample
threshold $z\ge2\lambda\tau h$ alone. The tests in the next
subsection ensure that the actual rule~\eqref{eq:admit} is obeyed.
We need different ways to expose the coins because (A) matches
persist whereas (B) contacts can disappear.

\paragraph{Score (A).}
A new match at a merger staying small has an endpoint in the
smaller predecessor, with deterministic ties. Assign to each slot
one independent Bernoulli coin of probability $\tau$ per smaller-side
occurrence, including occurrences where it makes no match.
At most $O(\log(2h))$ coins are needed by doubling. Use the new
match's coin at its smaller-side endpoint and retain the result
for this pair. Different row pairs may use the same coin.

In the analysis expose all coins at a merger together, \emph{after}
the matches of that merger are fixed. Each given pair receives fresh
independent coins at its new matches. Start at its first positive
increment, when the pair's name is specified before those coins.
The outcomes have the law of a prefix of independent coins, up to
arbitrary adaptive stopping. The number of pairs that start per
row is $Q^{O(1)}$ by the last small components. For each fixed
prefix length $m\le Q$, if $m<\lambda h$ a false positive
requires at least $2\lambda\tau h$ sampled matches. If $m\ge
4\lambda h$ a false negative requires fewer than that many. In
either case a binomial tail gives $\exp(-\Omega(h^{1/4}))$.
Union bounds over the predetermined prefix lengths and the starts
give at most $nQ^{O(1)}\exp(-\Omega(d^{1/4}))$ expected pairs
ever predicting~\eqref{eq:admit} wrongly by the sample threshold.

Implement these coins by private masks on the slots when the row
arrives, one mask per possible occurrence number. Track each
sampled positive through the available small component, extending
by direct probes. When a component is small all its earlier
constituents can be recovered by replay of links on its known slots.
Thus each sampled increment can be found, including its opposite
row and the tie rule for that match. Stop at a crossing, processing
all earlier mergers in that update. Private access to coins before
their canonical use never changes the trajectory. The total price is
\[
             O\left(T\sum_h h^{-1/4}\log(2h)+nD^{O(1)}\right)
\]
by total table size and caching.

\paragraph{Score (B).}
Use an independent rate-$\tau$ mask on the left frozen row,
refreshing immediately after each (B) admission credited to that
source and table. Count the matched left slots in the mask.
Suppress this source's (B) insertions at this table up to the
first such admission after each draw. Potential partners are
reached by a positive, a final listed column assignment and an
opposite positive, hence there are $Q^{O(1)}$ per row. Each
possible contact can enter once and leave at most once as components
merge or cease to be small. For a fixed state on the independent
continuation, the sampled count has binomial law with $m$ trials.
It disagrees with~\eqref{eq:admit} only with probability
$\exp(-\Omega(h^{1/4}))$. Even if some states are skipped on the actual run, the bound
counts the initial state and every potentially relevant change
up to the first credited admission. There are $O(n\log(2h))$
renewals at one table by doubling. Each left row has at most $4h$ ones, so
this gives the same cost as for (A).

Use Corollary~\ref{cor:growing} to find (B) pairs. On a nominated
pair start at all sampled left positives and explore through the
list on actual opposite positives of the given two frozen rows.
Allow a proposed matching edge only after checking small-component
membership and distinctness by truncated exploration. This gives
every matching component containing a sampled left slot, hence
the exact sampled count. Cache direct probes. Each positive slot
has only $Q^{O(1)}$ possible neighbors and nominations per row
are polynomial in $Q$. On an unnominated pair predict no insertion.
At any specified time with score at least $\lambda h$, failure of
nomination has probability $\exp(-\Omega(d^{1/256}))$ for that
fixed pair and time given the canonical trajectory.

\subsection{Checking every affected decision}\label{sec:local}

We explain how to catch errors even if a new assignment changes
both directed rows and columns. For component discoveries use
another auxiliary mask at rate $\tau$ on the table slots. A fixed
crossing union of size greater than $h$ misses it with probability
at most $\exp(-h^{1/4})$ given the whole trajectory. A tracked
component can be expanded fully on crossing. Any component newly
meeting an already large one can be found from the large component,
whose positive slots are already public. The masks contribute
$O(Td^{-1/4}+nD^{O(1)})$.

After a row, assignment or mask update make a Boolean check for
an incorrect decision on the affected data. It tests for a missed
crossing, a wrong prediction of~\eqref{eq:admit} by either sample
threshold, or a missing nomination at (B) score at least
$\lambda h$. The following describes its internal computation and
the recovery of names on a true answer.

\begin{enumerate}
\item For a new assignment $j,k$, find $(v,j),(w,k)$ using the
two frozen columns. These are new contacts through the assignment.
When $v,w$ are assigned they supply new position links. Also use
the \emph{rows} $j,k$ for links $(j,v),(k,w)$ when $v,w$ are
assigned. At a row arrival recover its positives and reach the
opposite frozen columns through the current list. This finds all
new contacts and links. Mask every slot by its own directed row.
These tests use the deletion mask saved separately at each row
arrival, so they also work if the reverse slot was deleted sooner.
The newly assigned row pair itself is publicly ineligible.
\item Collect all old small components touching the new links,
including arriving singletons. Replay the new links on this union,
with contacts to already large components recorded. Every new
(A) match is found here. Every lost (B) contact touches the union.
Find such contacts from the slots in the union via one listed
column choice and an opposite frozen column. Upon a (B) mask
renewal use all such contacts at the corresponding source.
Recover the two rows in every affected pair and compute both the
relevant scores and the predictions.
\item If historical component information is required, recover each
slot's last small component by truncated exploration using the
public order. Give each potential link its first time of availability,
including the tie order. Settle neighbors by the least possible
maximum time on a path from the starting slot. This visits its
growing component in chronological order up to the cutoff. When
several slots join at the crossing time discard the whole last group
to reconstruct the earlier constituent. All earlier small constituents
are nested in this last small component. Detect exit by finding
$h+1$ slots without following an already large component. Only
possible neighbors under the list to date need probes.
\item On a true check expose the local data privately. Enact the
actual compulsory discoveries. Track affected scores exactly
thereafter by caching the two frozen rows and replaying subsequent
changes at their slots. Subsequent contacts from cached positions
use only direct polynomial work through listed neighbors.
\end{enumerate}

No (B) discrepancy can first occur without a change of contacts,
eligibility or mask. In particular a previously unnominated pair
can become nominated with score below $\lambda h$. It is covered
because the sample prediction itself, even on unnominated pairs,
was checked for false positives. When a (B) contact changes, all
matched slots of the two-row pair may change. The check therefore recomputes
the entire matching for the pair.

Each predicate uses $Q^{O(1)}$ rows or columns and direct virtual
tests by the width and degree bounds. Each row participates in
$Q^{O(1)}$ relevant changes. Indeed a small slot can be touched
through at most $O(h^2)$ internal links in its last small component
and a final crossing update. The bound for changed (B) contacts
also follows by counting incident positive slots, final listed
partners and opposite column stars. Each relevant row has at most
polynomially many renewals even for badly deviating samples.
Together with the preceding tails, this gives at most
$nQ^{O(1)}\exp(-\Omega(d^{1/256}))$ expected true checks. This
uses the number of changes at which the state of a test can differ,
even if it persists until a later priority decision. Apply
Section~\ref{sec:rare} to pay for these checks and recoveries.

\subsection{Assignments at previously learned edges}\label{sec:oldtargets}

We now enforce the first bound of~\eqref{eq:exception-tests}.
For each activated row and scale and each opposite $w$, let
$M_{vw}$ be the surviving neighbors $j$ of $v$ with
$L(j)\cap N_P(w)\ne\varnothing$. If $|M_{vw}|\ge\lambda h$,
learn and delete all those edges. We must revisit this test when
either the list or $P$ grows.

Keep public records in fixed order, retaining a record until its
inspection finds no eligible triple of row, scale and opposite
name. A row activation covers all choices of $w$ there. An
assignment $j,k$ covers the sources incident to $j$ and all $w$
incident to $k$ in $P$. An addition $wk$ to $P$ covers all sources
at columns assigned to $k$. Use both orientations and all activated
scales. The initial sets are present at activation. A final violation
would have persisted from the last record creating any required
witness, since deletions alone cannot increase the count. At most
$4/\lambda$ actions succeed at a particular row and scale.

Apply an auxiliary mask at rate $\tau$ on activation. Each sampled
positive can nominate targets reached by an assignment and a learned
positive, even if those links are added later. On a nominated pair
compute the exact count by direct probes on $L^{-1}N_P(w)$. Even
though degrees in $P$ may be large relative to $Q$, these probes
total at most $nD^{O(1)}$ using the final list, final learned
stars and caching. For each inspection use a Boolean check of whether
the predicted first eligible triple differs from the true first one.
Internally recover the one affected row or at most $Q^{O(1)}$
active columns and the rows there. The old stars are already public.
On the fixed trajectory the chance of missing the first eligible
triple is at most $\exp(-\lambda h^{1/4})$, since its current
positives were present at activation. This avoids a union bound
over old target names. With $nQ^{O(1)}$ records and rechecks the
Boolean charges fit the claimed bound.

\subsection{Assignments at exceptional targets}\label{sec:exceptional}

For the second test of~\eqref{eq:exception-tests}, let $M_{vw}$
now consist of surviving neighbors $j$ of $v$ with
$L(j)\cap T_w\ne\varnothing$. Each $T_w$ has size at most
$n^{1-\alpha}$ but a name can lie in many such sets. We will
restrict the candidate targets by a short tuple, and read the row
at names occurring in many of the remaining sets. Keep records for
activations, refreshes and insertions into $L$, covering all targets
at that row or at rows incident to the source column of the insertion.

For each activated row and scale use $r$ fresh private masks of rate
$\tau$, with $r$ a fixed integer above $2/\alpha$. Refresh them
after an action of this rule at that row and scale. Discard that
draw's tuples and private prediction records at refresh. No other
row, scale or rule uses them. Enumerate all tuples of at most $r$
names using one sampled positive column from each successive mask
and one of its possible images in $L$. Keep earlier tuples and
incorporate later images. The targets whose sets contain every
name in the tuple form a known family given that tuple. Include
the empty tuple giving all targets. For every nonempty such
family $\mathcal C$ put
\[
  K(\mathcal C)=\{k:|\{w\in\mathcal C:k\in T_w\}|
                             \ge n^{-\alpha/2}|\mathcal C|\}.
\]
It has size at most $n^{1-\alpha/2}$ by counting incidences.
Privately learn the row at $L^{-1}K(\mathcal C)$, adding newly
requested positions as $L$ grows. Use the fixed base word $Z_0$
with the current deletion mask.

\paragraph{Predictions and actual decisions.}
Predict a target when the verified positions for these private
data already witness $|M_{vw}|\ge\lambda h/2$ by distinct surviving
source columns. While servicing a record, first take the globally
first predicted triple within this family of tests if any.
Otherwise test for the actual first triple covered by the record
with $|M_{vw}|\ge\lambda h$. For either action publicly learn
the row on $L^{-1}T_w$ as needed to delete exactly the indicated
positives. Refresh at this row and scale and retain the record.
Retire a record only upon a negative fallback test. Each action
deletes at least $\lambda h/2$ positives, so there are at most
$8/\lambda$ actions per row and scale. At exhaustion a violation
would have survived the last necessary record.

Each tuple uses only sampled names from the fixed row and the final
relation, so there are at most $Q^{O(1)}$ tuples per row over each
period. Including action probes, all projected locations together
number at most $n^{2-\alpha/2}Q^{O(1)}$ with at most $nQ$ distinct
positives. Read each distinct frozen location once for this
calculation, using the cache privately. Fixed reciprocal charges
give $O(n^{3/2-\alpha/4}D^{O(1)})$ and flag costs add $nD^{O(1)}$.
The $r$ masks and their boundedly many refreshes cost
$O(Td^{-1/4}+nD^{O(1)})$ over the scales.

\paragraph{The fallback check.}
At a fixed time with $|M_{vw}|\ge\lambda h$, suppose all data
except this draw of masks are fixed independently of it. Choose
one suitable image for each current witness column. Start with
all targets. At a tuple retaining $w$, either at least half the
witnesses have chosen images in $K(\mathcal C)$, proving the
prediction, or the next independent mask hits one of the others
except with probability $\exp(-\lambda h^{1/4}/2)$. Append its
chosen image to the tuple. The new family retains $w$ but has
size less than $n^{-\alpha/2}|\mathcal C|$. More than $2/\alpha$
such reductions are impossible. Thus the probability of missing
the prediction is at most $r\exp(-\lambda h^{1/4}/2)$.

For an adaptive fallback suppress just this draw's predictions,
keeping actual fallback checks in place. Stop at the first fallback
action credited to this row and scale, if any. This specifies one
target independently of the draw. If the actual draw ever ends
with a fallback action, the preceding choices agree with this
continuation, since choosing a prediction at this row would end
the draw earlier. Hence the fixed-target probability just proved
bounds the chance of such an ending. A fallback Boolean test uses
one row, or the active column and rows there, with no queries to
count the public family given those bits. The expected number
of true checks satisfies the bound of Section~\ref{sec:rare}.
The argument uses no conditioning on the actual last target or
union bound over the $n$ sets.

\subsection{Order of operations and conclusion}

It remains to specify how an update is processed when several rules
can act. Consider a total order on labels, scales, tables, score
types and records fixed before all private observations.

\begin{proof}[Proof of Lemma~\ref{lem:closure}]
Catch up on activations and entries into $H$ before another
deletion. Freeze all arriving rows at the specified events.
Process pending links, registration of records and large-component
discoveries before optional actions, enacting each mandatory deletion
and its triggered changes. For optional actions first process any
eligible assignment using~\eqref{eq:admit}. Otherwise handle an
outstanding record of Sections~\ref{sec:oldtargets}
and~\ref{sec:exceptional}, in fixed order of the procedures and of
their records. Finish its selected action or retire the record, then
return to mandatory work. Service both orientations throughout.
Priorities among actions depend on private results only through
the prescribed decisions. A record created by a change in $L$ or
$P$ need not identify any unlearned positive row publicly, since
the incident rows it covers are found internally in the Boolean
check.

An external procedure has its own activation grid. Alternate the
two stabilizations, passing public deletions as batches. Nothing
restarts on a later call. A call to an already stable procedure
without new relevant data needs no new observations. In the
application the other procedure depends on the residual, its
own work and the public record for posteriors. A pair of successive
stabilizations that has not terminated either deletes further
positives or completes outstanding initial work. No extra factor
depending on the number of alternations enters the charge.

At exhaustion use the least dyadic $h\ge r_v$ for a source outside
$H$. It is activated, $h<2r_v$, and each count in
\eqref{eq:exception-tests} is below $\lambda h<a r_v$.
The entry sum, degree condition and both matching conclusions
were proved above. The nomination charges of
Corollary~\ref{cor:growing}, the threshold and mask charges, and
the Boolean corrections fit $O(Td^{-1/1024}+nD^{O(1)})$.
The projections of Section~\ref{sec:exceptional} add
$O(n^{3/2-\alpha/4}D^{O(1)})$. This proves the lemma on the ideal
trajectory, regardless of which assignments are correct.
\end{proof}

%% file: completion.tex
\section{The query bound and recovery of all maps}\label{sec:completion}

We collect the estimates in their order of dependence. First we
verify that the degree exponent in Proposition~\ref{prop:sparse}
can be chosen independently of the size and prior. We then choose
the savings in the dense reduction to reach that exponent.
The final conversion applies only once.

\subsection{Summing the sparse phases}\label{sec:budget}

The table gives the terms proportional to $T$ in one phase, up to
absolute factors. We account for the smaller powers of $n$ below.
Recall the parameters in~\eqref{eq:sparse-parameters} and the
condition $\log(2Q)\le d^\rho$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Multiplier of $T$\\
\midrule
Preliminary list, Lemma~\ref{lem:preliminary}
        & $d^{-\sigma\beta}$\\
Closure, Lemma~\ref{lem:closure}
        & $d^{-1/1024}$\\
Density, Lemma~\ref{lem:density}
        & $d^{-1/4}+d^{\rho-\kappa/4}$\\
Large components, Section~\ref{sec:reset}
        & $D^{-3/2}+d^{-1/2}$\\
Degree reduction, Section~\ref{sec:reset}
        & $d^{-4}\log(2d)+d^{-1}$\\
\bottomrule
\end{tabular}
\end{center}

In the preliminary list, $O(s^\beta)$ observations of leading
charge $O(Ts^{-\eta/4})$ per dyadic $s\ge d^\sigma$ give a
summable saving since $\eta/4-\beta>\beta$. The moment exponent
in~\eqref{eq:moment} goes from one to at most $\kappa$ after
$\lceil\log(\kappa)/\log(1-\kappa)\rceil=73\,813$ passes.
Equivalently, for $m=73\,813$,
\[
           8192\cdot8191^m\le8192^m,\qquad
           8192\cdot8191^{m-1}>8192^{m-1}.
\]
One more pass counts internal edges. The number is large but
absolute. The static extension applies down to the lowest scale
since $\rho<\sigma/512$. Within closure the cost
$O(Td^{-1/256})$ per table for growing sets absorbs the
$O(\log(2Q))$ tables and still fits the displayed bound.

Put $\nu=\sigma\beta=2^{-27}$. Each phase costs $O(Td^{-\nu})$
plus the smaller-order charges. The next cap is $Q'=d^8$. Its
floor is at most $2(\log(2d^8))^{1/\rho}\le\sqrt d$ for
sufficiently large $d$. For a lower bound $d_0>1$ on running
floors, summing \emph{backwards} gives for any fixed $a>0$
\[
       \sum_{\text{phases}} d^{-a}
          \le\sum_{j\ge0}d_0^{-a2^j}
          \le\frac{d_0^{-a}}{1-d_0^{-a}}.
\]
Use $a=\nu$ for prices and $a=\kappa/2$ for the probabilities
of a new loss in~\eqref{eq:vol-lower}. The constants in the latter
bound are fixed by the moment and containment proofs before fixing
the stopping bound. Increasing the stopping bound makes the sum
of those probabilities at most $1/100$. Earlier losses can contribute
empty analytical sets at the next phase. The terminal bounded-degree
read, isolate tests and list comparison cost $O(T)$ once.

\paragraph{Uniformity of the polynomial terms.}
Take an absolute integer $K\ge1$ covering all fixed polynomial
powers in the sparse estimates, increasing it to include summation
over at most $D$ strictly decreasing integral degree caps. It can
be fixed before choosing $c_*$ for the following reasons.
\begin{itemize}
\item Static extension multiplies a width by at most $Q^2$.
The new preliminary lists per sample use a fixed number of polynomial
operations. At a simultaneous extension over all scales the input to
each is the same list. Unions add widths. There are only the fixed
number of passes just computed. Closure adds $O(Q)$ choices per
vertex per table by counting distinct opposite rows at admissions.
Each phase starts with a fresh list of width $Q^{O(1)}$, regardless
of the cumulative list.
\item The cumulative list adds the phase widths. Virtual tests use
bounded exploration with this list on original positions after
rejecting the learned set for that phase. No virtual test calls
another phase's virtual test. Thus positive-flag overheads are
$D^{O(1)}$.
\item By~\eqref{eq:check-cost} the part of a rare Boolean charge
proportional to $\sqrt n$ multiplies powers of $Q$, absorbed by
$\exp(-\Omega(d^{1/256}))$ in closure. In density the code count
$(4Q)^k$ per root is absorbed by $\exp(-\Omega(kd^{1/4}))$.
We never require a function of $d$ to absorb a power of $D$.
\end{itemize}
Let $K$ cover the cumulative width, the probe exponents, the combined
remainders $O(n^{3/2-\alpha/8}D^K)$, the final preimage cost
$O(n^{11/8}D^K)$ and the polynomial factors in the one-sided estimates.
Enlarge it also for any fixed small-degree requirements of the
lemmas. We may choose $0<c_*\le\alpha/(32K)$ sufficiently small.
Then $D\le n^{c_*}$ makes these remainders $o(T)$, the cumulative
width at most $n^{1/4}$, and $n^{1-5\alpha/8}D^K\le nQ^{-10}$.
It also ensures $c_*<1/64$ for Lemma~\ref{lem:cover}. The initial
exceptional-position read costs $O(n^{23/16}\sqrt D)$.
This completes the proof of Proposition~\ref{prop:sparse}.

\subsection{Applying the reductions to the two graphs}

For clarity write $N=2n_0$ for the total order of two input
graphs on $n_0$ vertices each. In the previous sections substitute
$N$ for the size parameter $n$, so $T=N^{3/2}$. Let $X$ now
denote their original adjacency word on the disjoint union.
Work with an arbitrary prior. On a positive input independently
choose a uniform isomorphism $\pi$ for the analysis and let $g$
exchange the sides by $\pi,\pi^{-1}$. On a negative input take
$g=1$. All observations are independent of this original choice
given the input. Replacing a lost label in the analysis is only a
rule for the joint law used by future posterior calculations.

With $c_*$ fixed, choose the dense exponents by
\begin{equation}\label{eq:constants}
 \begin{aligned}
    m_3&=1/13,\qquad R=10^{15},\qquad
    z_3=\min(m_3,c_*)/(2R),\\
    (m_2,z_2,m_1,z_1)&=(z_3/R,z_3/R^2,z_3/R^3,z_3/R^4).
 \end{aligned}
\end{equation}
Use Proposition~\ref{prop:rows}. Every scan has
$m+a+m_{\rm old}<1/2$ and $y/2-2m-z>2m_1$, including the first
scan. Later trimmings lose $O(N^{1+m_1-z_2/2})$ columns per row,
within the $O(N^{1-z_1})$ allowed. There are a fixed number of
rounds, each with a matching observation of charge $O(T)$ and
table costs $O(T)$. The logarithmic powers in the matching estimate
affect the error and register bounds, where the exponent margins
are strict. At the final exponent $t'>1$ the term
$\soft(N^{1-t'})$ tends to zero since $t'$ is fixed.

Let $D_{\rm end}$ be the final induced domain. Intersect the
resulting subgroup with the group preserving the unordered pair
of sides. This loses no new exchanging involution. Take $\Omega$
to be the within-side unordered pairs outside $D_{\rm end}^2$.
The group preserves $\Omega$. We may ignore all cross pairs and
diagonals even if known zeros at such positions were used in row
comparisons. A register may retain a known zero.

Apply Proposition~\ref{prop:registers} to the signs $(-1)^{X_e}$
on $\Omega$. Replace a lost latent stabilizer by the identity.
First take the raw addresses with $\delta_1=z_1/2$ and
$t_1=\delta_1/R$ and no errors. For the next three registers use
\[
                 \delta_{i+1}=m_i/2,\qquad t_{i+1}=12z_i
                        \quad(1\le i\le3).
\]
These satisfy~\eqref{eq:rates}, in particular
$1000\cdot72^4 t_j<\delta_j$ for every $j$. Each of the $O(\log N)$
stages per elimination has a fixed power saving over $T$.
Turning signs back to bits, we get a public subgroup $H$, a public
template $B$ and a queryable residual $Y$ with
\begin{align}
  \E|Y|&=O(N^{1+c}),\qquad c=72^4\cdot12z_3, \notag\\
  X_e\oplus X_{ae}&=(B_e\oplus Y_e)\oplus (B_{ae}\oplus Y_{ae})
                   \qquad(a\in H). \label{eq:compare}
\end{align}
Extend $B,Y$ by zeros on $D_{\rm end}^2$, across the sides and
on the diagonal. Equation~\eqref{eq:compare} still holds because
$H$ preserves these domains and their original values along its
action. The probability of losing the original $g$ so far, including
any observable abort, is $o(1)$.

Use Lemma~\ref{lem:clip} to bring the maximum degree of $Y$ down
to $O(N^{3c})\le N^{c_*}$, since $4c<c_*$. Apply
Proposition~\ref{prop:sparse} to $B\oplus Y$ with membership in $H$
required in the final completion. Its histories of interest are
positive inputs where the original exchanging involution is still
present. Every returned map is genuine by~\eqref{eq:compare}.

\subsection{From one random witness to all isomorphisms}

The hidden choice of $\pi$ lets us exploit the group structure
one last time. Although the ideal history may miss genuine maps,
a strict majority of them determines all of them.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Let $S$ be the family of bijections returned by the ideal history,
empty also on abort. Each is a genuine isomorphism. The preceding
argument gives
\[
             \Pr(\text{positive input and }\pi\notin S)
                     \le1/100+o(1).
\]
Conditional on the input and the actual transcript the original
$\pi$ is still uniform on the true isomorphism set $I$ on positive
inputs. Thus the probability of a positive input and
$|S|\le|I|/2$ is at most $2/100+o(1)$.

If $|S|>|I|/2$, then $S^{-1}S$ is the full automorphism group
of the first graph. Indeed $S$ intersects $Sa$ for every such
automorphism $a$, and each quotient is an automorphism. Return
$s(S^{-1}S)$ for any $s\in S$ if nonempty, and the empty set
otherwise. This gives $I$ on the strict-majority event and also
works on negative inputs. Producing a long list is free in the
query model.

The complete history has mean charge at most $M=O(T)$ uniformly
over priors. Apply Lemma~\ref{lem:conversion} once with
$m=\max(1,\lceil800M\rceil)$ using a common upper bound on $M$.
The mean readout error increases by at most $1/20$, so the total
prior error is at most
\[
                       2(1/100+o(1))+1/20<1/3 .
\]
Finite-input minimax from Section~\ref{sec:minimax} with this
common cap gives the worst-case algorithm. A bounded initial range
of orders can be read in full at the cost of increasing the
absolute constant. The set determines its size and provides one
map when nonempty. Comparing two copies of the same input returns
its automorphism group, from which generators and the order can
be obtained without further probes. The lower bounds were proved
in Section~\ref{sec:paths}.
\end{proof}

\subsection{Consequences of recovering the group}

One can now impose any public condition on the maps. For example,
to compare directed graphs, place each adjacency matrix between
two copies of the vertex set in an undirected bipartite graph.
Keep the maps that preserve the sides and act by the same
permutation on both copies. This gives the same tight bit bound
for directed isomorphism, since undirected inputs are a special
case. Even the individual transpositions in an automorphism
group contain useful information.

Call $u,v$ \emph{twins} if they have the same neighbors outside
$\{u,v\}$. They are true twins if adjacent and false twins
otherwise. The number of twin classes, counting singletons, is
the neighborhood diversity.

\begin{corollary}\label{cor:twins}
In the adjacency-bit model the bounded-error quantum query
complexity is $\Theta(n^{3/2})$ for each of the following tasks.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Return the partition by twins, equal open neighborhoods,
or equal closed neighborhoods. The same holds for just the
number of classes or just the number of unordered pairs of
distinct vertices in a common class.
\item On a bipartite graph with given sides, return the order or
generators of the group fixing one side pointwise.
\end{enumerate}
\end{corollary}
\begin{proof}
Two distinct vertices are twins exactly when their transposition
is an automorphism. Conjugating transpositions gives transitivity
of this relation, and all permutations inside a class preserve the
graph. Thus each class is a clique or an independent set. A single
probe per nonsingleton class distinguishes the two. For equal
open neighborhoods split each clique into singletons, and for
equal closed neighborhoods split each independent set. In
\textup{(ii)} simply restrict the group from Theorem~\ref{thm:main}.

Use the disjoint-edge comparison of Terao and Mori~\cite[Section~6.3]{tm}
on two sides of size $m=\lfloor n/2\rfloor$, padding by an isolated
vertex in the fixed side if needed. The input is a matching of
size $s=j$ or $j+1$, where $j=\lfloor m/2\rfloor$. There are
$s$ true twin pairs and one class of $n-2s$ isolated vertices.
The three class counts are $s+1,2s+1,n-s$, respectively. The
pair counts are $s+\binom{n-2s}2,\binom{n-2s}2,s$. All distinguish
the two cases for large $n$, as does the order $(m-s)!$ in
\textup{(ii)}.

Join the two levels by single-edge insertions. Make $m$ formal
copies of each input on the smaller-size level, with identical
oracle and neighbors. The degrees are now $(m-j)^2$ and $m(j+1)$.
A fixed bit retains at most one edge at a lower-level copy and
at most $m$ at an upper-level input. Lemma~\ref{lem:adv} gives
$\Omega(m^{3/2})$.
\end{proof}

%% file: discussion.tex
\section{Further questions}

The proof separates query complexity from the cost of implementing
the measurements, computing posterior laws and processing groups.
One can ask for a subquadratic number of queries to arbitrary
graphs with quasipolynomial total time, even just for the decision
problem. A second question concerns constants. The large separation
of exponents and the number of passes in the sparse comparison make
the present bound unsuitable for practical input sizes.

For matrix words of width $1\le b\le n$, Theorem~\ref{thm:switch}
and reading either individual bits or the whole matrix bound
the unrestricted query complexity as follows.
\[
         \Omega(n^{3/2}/\sqrt b)
            \ \le\ Q_2(\GI_n\text{ with words of width } b)\
            \le\ O\big(\min(n^{3/2},n^2/b)\big).
\]
The bounds meet for constant width and for width of order $n$.
Corollary~\ref{cor:wide} settles larger widths. Can the advantage
of word queries for sparse graphs be obtained at every density
when $b$ grows and $b=o(n)$? The appendices also show how changing
the encoding of the same graphs can change the answer.

%% file: words.tex
\section{Word queries and the parity of selected images}\label{sec:words}

We turn to Theorem~\ref{thm:words}. The upper triangle is written in
row order. In the sorted list, write each edge with the smaller
endpoint first, sort the pairs lexicographically and use
$\lceil\log_2 n\rceil$ bits per endpoint with leading zeros.
A query XORs the $b$ consecutive bits starting at a specified
position of a specified graph into a target register. Allow zero
padding at the end. The bounds also apply if queries are restricted
to starts of aligned words. We give $n$ and the representation to
the algorithm. In a different representation an incidence query
asks for one neighbor at a specified vertex. Schubr~\cite[Theorem~2.1]{schubr}
reports a linear quantum incidence lower bound for testing against
a fixed rigid cubic graph at constant distance. Our hard pairs differ by four
edge deletions and four insertions. The reductions below control
individual bits in both representations.

Reading all words gives both classical upper bounds and the quantum
list upper bound. The matrix upper bound follows from the
exact search in Section~\ref{sec:paths} with $\Delta=4$ and $2n$
edges.

\subsection{Two adversaries for the same function}

Let $q=2^h$ and let $\lambda(j)$ be parity of the $h$ binary digits
of $j\in[q]$. For a permutation $\pi$ of $[q]$ put
\[
             I=\{0,\ldots,q/2-1\},\qquad
             f(\pi)=\bigoplus_{i\in I}\lambda(\pi i).
\]
We will realize a graph comparison of order $\Theta(q)$ with answer
$f(\pi)$. We first give bounds that tolerate the way the permutation
will be embedded.

In both cases apply Lemma~\ref{lem:adv} on the permutations,
even though an address of the eventual graph representation may
return several bits at once.

\paragraph{Permutation matrix.}
Join $\pi$ to permutations exchanging two images at positions on
opposite sides of $I$, with opposite $\lambda$ values. Each such
swap changes $f$. If $t$ images in $I$ have odd parity, the
degree is $t^2+(q/2-t)^2\ge q^2/8$.
Suppose each query depends only on at most $b$ indicators
$[\pi i=j]$ in at most $c$ permutation rows. For each
differing edge choose one changed indicator and orient the edge
from its one to its zero. There are at most $c$ queried ones,
each lost by at most $q$ exchanges. Each queried zero can be
gained by at most one exchange, because the holder of its target
value is unique. Thus $u=O(cq)$ and $v\le b$, giving
$\Omega_\epsilon(q^{3/2}/\sqrt{bc})$ queries.

\paragraph{Binary images.}
Now use exchanges across the same cut with the images differing
in exactly one binary digit. Each of the $qh/2$ edges of the
binary cube has its preimages separated by the cut with probability
$q/(2(q-1))$ under a uniform permutation. Thus
$D=q^2 h/(4(q-1))$. At a given bit of a given image, at most
one such exchange is possible at each input. If the word depends
on at most $b$ individual image bits, $u,v\le b$ suffice and
the lower bound is $\Omega_\epsilon(qh/b)$.

\paragraph{Classical matrix access.}
Apply Lemma~\ref{lem:hits} with $m=q$ to the first relation.
The degree and change counts have just been proved. Under a uniform
permutation, $k\le q/2$ distinct positive indicators either conflict
or specify $k$ distinct images. Their joint probability is at most
$1/(q(q-1)\cdots(q-k+1))\le (2/q)^k$. This gives the classical
$\Omega_\epsilon(q^2/b)$ bound. In the list model the quantum
lower bound already applies classically.

%% file: rigidity.tex
\section{A rigid system with locally movable bits}\label{sec:rigid}

We build two structures with a distinguished bit whose two
possible markings give isomorphic structures exactly when $f(\pi)=1$.
To keep the markings indistinguishable by local tests, we use an
auxiliary parity system. It has a unique solution, but small partial
assignments can consistently give the first variable the opposite
value. This is the use of parity gadgets from~\cite{cfi} and of
rigidity from multipedes~\cite[Section~4]{gs}~\cite[Section~4]{ns}.
We give the quantitative construction since we need both linear
dimension and a bounded-degree encoding of linear size.

\subsection{Parity equations and their projections}

We first construct equations with a unique global solution.
Expansion for small sums of rows will let us enforce a different
value on a designated bit in every sufficiently small projection.

\begin{lemma}\label{lem:outer}
For every sufficiently large multiple $m$ of five there is a binary
matrix $D$ with $m$ columns and $2m$ rows of weight five, every column
of weight ten, with full column rank over $\F_2$. For some absolute
$c_0>0$ the sum of any $t$ distinct rows for $1\le t\le R=\lfloor
c_0m\rfloor$ has weight greater than $5t/2$.
\end{lemma}

\begin{proof}
Take ten independent uniform partitions of the columns into
five-element sets. Generate each partition by a random permutation
cut into successive blocks. Use one row for each of the $2m$ blocks.
For $t$ rows to meet at most $\ell=\lfloor 15t/4\rfloor$ columns,
all their positions must fall in some $\ell$-set. Sampling without
replacement within each partition bounds the probability that some
such $t$ rows exist by
\[
  \binom{2m}{t}\binom m\ell(\ell/m)^{5t}
                     \le \big(C(t/m)^{1/4}\big)^t.
\]
For small enough $c_0$ the bracket is at most $1/2$ for $t\le R$,
and it tends to zero for each fixed $t$. The sum is $o(1)$.
More than $15t/4$ distinct columns among $5t$ occurrences imply
more than $5t/2$ columns occurring exactly once.

For rank, a putative nonzero kernel vector of weight $u$ must mark
an even number of positions in every block of every partition.
This requires even $u$ and $u\le4m/5$. Let $p_u$ be its probability
for one partition. For $2\le u\le20$ a valid arrangement pairs the marked columns within
each block. There are at most $u^{u/2}$ pairings. Exposing positions
a pair at a time gives conditional probability at most $5/(m-u)$
of putting the second in the first one's block. Thus
$p_u\le (10u/m)^{u/2}$ for large $m$ and
$\sum_{u=2}^{20}\binom mu p_u^{10}=o(1)$.

For larger $u$, if the event is possible, take a uniform valid
marking of weight $u$ on the $m$ slots of a partition. Symmetry gives
marginal $u/m$ at every slot. The first four bits of each block
determine the fifth. Entropy subadditivity bounds the number of
markings by $2^{(4m/5)H_2(u/m)}$, where $H_2$ is binary entropy in
bits. Since $2^{mH_2(u/m)}\le(m+1)\binom mu$ by the binomial mode,
\[
              \binom mu p_u^{10}
                \le \frac{(m+1)^8}{\binom mu}.
\]
In this range $\binom mu\ge\binom m{20}$ for large $m$. Summing
over $u$ gives $o(1)$, completing the proof.
\end{proof}

Name the variables $A_0,\ldots,A_{m-1}$ with equations $DA=0$.
For any set $S$ of at most $R$ columns containing 0, let
$\mathcal B_S$ consist of assignments on $S$ giving $A_0=1$
and satisfying the zero right-hand side equation of every sum of
at most $R$ rows supported in $S$.

\begin{lemma}\label{lem:extend}
The sets $\mathcal B_S$ are nonempty, and restriction to a smaller
such set is surjective.
\end{lemma}
\begin{proof}
On $\{0\}$ the value one is allowed by Lemma~\ref{lem:outer}.
Add a column at a time. Every new equation using the new column
forces its bit. Each such equation uses fewer than $2|S|/5$ rows
for the enlarged set $S$. Conflicting forces would add to an
equation on the old set using at most $R$ rows, a contradiction.
If there is no force, choose either value.
\end{proof}

\subsection{Encoding the hidden answer in a pin}

Use $m=5q$ and the preceding system. For every variable make a
separately named type with two objects labeled by $\F_2$.
An isomorphism must preserve each type, so on its two objects it
acts by a shift. In equations we use the variable name for the
shift. Types and relations will be removed in Section~\ref{sec:encoding}.

An equation requiring an even sum of $d$ distinct variables, for
$d=3$ or $5$, is encoded by a separate type of all even $d$-tuples
of bits and $d$ directed binary relations to the indicated types.
The $i$th relation connects a tuple to its $i$th entry. Hence the
tuple action is forced by the shifts and exists exactly for even sum.
Equality of two variables is just the binary relation of equal labels
between their types. To force a zero shift, use a binary relation
within its type consisting only of $(0,0)$.

In addition to the types for $DA=0$, introduce pair types
$C,Q,Z$ and $X_i,Y_j$ for $i,j\in[q]$. We impose the shift equations
\begin{equation}\label{eq:permutation}
 \begin{aligned}
      C&=A_0+Q, & Z&=0,\\
      Y_j&=\lambda(j)Q, & X_i&=Y_{\pi i},\\
      \bigoplus_{i\in I}X_i&=Q .
 \end{aligned}
\end{equation}
Use equality to $Q$ or $Z$ for $Y_j$. For the final sum take
successive additions, using fresh intermediate pairs with uniquely
determined shifts. The only tables depending on $\pi$ are the
equalities from $X_i$ to $Y_{\pi i}$. Each $X_i$ has a single outgoing
matching role and each $Y_j$ a single incoming matching role.

Mark the object labeled $\delta$ in $C$ for structure $\delta\in\{0,1\}$.
An isomorphism from structure 0 to structure 1 must have $C=1$.
Full rank forces all $A_i=0$, so $Q=1$ and the last equation
requires $f(\pi)=1$. Conversely, if $f(\pi)=1$, the shifts just
described satisfy all equations and give an isomorphism. For
automorphisms $C=0$ forces $Q=0$ and all shifts vanish. Tuple images
are determined, so both structures are rigid.

There is a second, local way to match the pins for \emph{every}
$\pi$. Use $C=A_0=1$ and $Q=0$, with zero shifts on $Z$, the $X_i,Y_j$
and the intermediate pairs. Translate each required outer row tuple
using an assignment of its five columns from Lemma~\ref{lem:extend}.
With these choices~\eqref{eq:permutation} holds regardless of $\pi$.
On a union of small sets of columns we can therefore give consistent
images to all the corresponding objects. We next show that this
property survives encoding and regularization.

%% file: encoding.tex
\section{Preserving the query addresses in simple graphs}\label{sec:encoding}

The reduction has three requirements. The graph must remember the
marked structure exactly, each bit of its representation must have
a simple dependence on $\pi$, and the local translations of the
parity system must still suffice for refinement. We describe the
graph first and number its vertices last.

\subsection{Representatives and tables}

A pair type has the words of length one as its objects. For the even
tuples of arity $d$ use their first $d-1$ bits as words. The missing
bit is determined by parity. A translation of such a type preserves
common prefix lengths and therefore acts on the full binary tree
of prefixes. We use this principle of lifting actions to binary
trees as in Sheshadri~\cite[Section~14]{sheshadri}.

All paths below have fresh interiors, and lengths count edges.
Use balanced full binary trees for ordered lists, giving the left
and right child paths lengths two and four respectively. A
one-element list uses just its root. In a tree of words, both
child paths have length six. No vertex colors are used.

\begin{enumerate}
\item Begin with an ordered tree listing the types. Give its root
a pendant path of length three. At each type leaf start its tree
of words. Its bottom vertices are the representatives.
\item Give each representative a pendant edge and a path of length
eight to the root of an ordered tree of the roles of its type.
Each directed table has a source role and a target role, including
two separate roles for a table within one type. Use the same order
for every object of a type. Put the matching role at a fixed
position independent of its partner.
\item At a role leaf start a tree of words of the opposite type.
Each bottom vertex, called a tip, specifies an ordered pair in
the domain of a table, viewed from one of its two roles. Give
each tip a pendant path of length four. Join the two tips of
each pair by a path of length ten for a member of the table and
twelve for a nonmember. Include all pairs.
\item Write $c_0,c_1$ for the pendant neighbors of the two
representatives of $C$. Add a vertex $z_*$ adjacent to $c_\delta$
on side $\delta$. This extends one pendant to length two.
\end{enumerate}

Call the graph so far the base. It is connected, and all its
junctions have degree three. Its nonpendant paths have even lengths,
giving a bipartition. Every cycle uses a path between tips, so
has length greater than six. There are $O(q)$ types and tables,
each with at most a constant number of objects and entries. Even
for a type with many roles, its role trees have size linear in the
number of roles per representative. Thus the base has order
$\Theta(q)$ and diameter $O(\log q)$.

Suppress degree-two vertices and retain path lengths. The unique
pendant of length three identifies the root. Removing the pendant
paths and the paths of lengths ten and twelve leaves a rooted tree.
The child lengths recover every type and role position, while
the pendants of length one or two identify the representatives
and the pin. The path for an ordered pair must go to the unique
path between the roles of the images of its two representatives
for that table. Its length records membership. Thus an isomorphism
induces an isomorphism of marked structures. Conversely the
translations of any such map preserve prefixes in all word trees,
so they lift. The lift is unique since the tip maps determine
their ancestors and every path has specified ends.

\subsection{Completion to degree four}

Take two copies of the base with opposite bipartitions. At corresponding
vertices of degree $a$, place $4-a$ pieces, one of each of the first
$4-a$ kinds in the table below. A piece has two parts indexed by
$[r]$. Use the identity matching without $(0,0)$ and the three
matchings given by their image strings. The two vertices indexed
by zero have degree three and are called terminals. Attach the
first to the vertex in copy one and the second to its mate in copy
two, choosing the bipartition of the piece accordingly.
\begin{center}
\begin{tabular}{@{}cccccl@{}}
\toprule
$r$ & \multicolumn{3}{c}{Matchings} & \phantom{x} & Color class counts\\
\midrule
7 & 4216530 & 2365041 & 1540263 && $2,3,7,14$\\
8 & 17420356 & 42057631 & 30165472 && $2,3,7,15,16$\\
9 & 325470186 & 643781025 & 837162504 && $2,3,6,14,18$\\
\bottomrule
\end{tabular}
\end{center}

Here are small checks of the data. In each piece alone start with
one color and repeatedly replace a color by the pair of its old
value and the multiset of neighbor colors. The last column gives
the counts after successive rounds, ending with all vertices
distinct. In particular no terminal exchange is possible. Each
piece is connected and every internal edge lies on a cycle of
length at most six. For a direct check, for each edge $xy$ delete
it and start with $U_0=\{x\}$. Set $U_{j+1}$ to the union of the
neighbor sets of $U_j$ in the remaining graph. In each row
$y\in U_3\cup U_5$ for all $4r-1$ choices.

A cycle leaving a piece must traverse at least two pieces. A traversal
uses at least five edges including the attachments, since the
terminal edge is absent. Thus the connected components of the
edges on cycles of length at most six recover the pieces separately.
Removing the pieces recovers the two base copies. The terminal
order prevents exchanging copies, and the attachments force the
same map on both copies at every base vertex. The pieces there
have distinct sizes. Hence each base isomorphism extends uniquely.
The completed graphs are simple, connected, bipartite and four-regular.
They have no bridges, since every edge cut in an even-regular
graph has even size. The order and diameter bounds persist.

\subsection{Attaining every large even order}\label{sec:padding}

The order $n_0$ so far is independent of $\pi$ and $\delta$. Each
matching table has two pairs of each membership value and the roles
at its ends have fixed shapes. The pin merely interchanges two
degrees. Choose an absolute $B$ such that $n_0\le Bq$ and take $q$
to be the largest power of two at most $n/(2B)$ for the desired
even $n$. Thus $q=\Theta(n)$.

To increase the order, add separately named pair types, each with
one table within the type consisting of $(0,0)$. These objects
are fixed. Rebalance the type tree. Each new leaf adds one branch
and a child path of each length in the counts, regardless of the
new leaf order. All other changes come from an identical fixed
decoration per leaf. This gives a constant even increment $J$ per
type after completion. For example, the increases in the base
counts at degrees one, two and three are $10,142,18$, giving
$J=10\cdot50+142\cdot32+18\cdot16=5332$.

Add $\lfloor(n-n_0-84)/J\rfloor$ types. The remaining even difference
$D$ lies in $[84,84+J)$. Write $D=14a+16b'$ by taking $0\le b'<7$
congruent to $D/2$ modulo seven. Then $D/2-8b'$ is a multiple of
seven greater than $-7$. At the root of the ordered type tree,
replace the last attachment of its piece by a chain of $a$ further
pieces of order 14 followed by $b'$ of order 16. Join each second
terminal to the next first terminal, then the last second terminal
to the old destination. This preserves degrees and bipartiteness.
The short cycles still recover the pieces separately, since no
edge between pieces is on a short cycle. The chain is fixed by
its ends and terminal orders. Its length is bounded by an absolute
constant.

\subsection{The four changes and the variable words}

We now specify labels in $[n]$ for the completed graphs. These labels
matter to the oracles only. Isomorphism and refinement ignore them.

First consider the two sides at fixed $\pi$. The vertex $c_\delta$
has base degree two and $c_{1-\delta}$ has base degree one. Both
receive pieces for $r=7,8$. A single additional piece for $r=9$ is
attached at the two copies of $c_{1-\delta}$. Give the first four
labels to the two copies of $z_*$ and the two terminals of this
additional piece, in that order. In copy one give $(c_0,c_1)$ the
labels $(4,5)$ and in copy two give them $(6,7)$. Every other
neighbor of the first four vertices has label greater than seven.
Thus the two lists differ only in the lowest bit of the second
endpoint of the first edge at each of the first four vertices.
These four positions are fixed.

Next vary $\pi$. For each of the four label pairs of the table
from $X_i$ to $Y_{\pi i}$, include all interior vertices of its
joining path on the $X_i$ side for numbering. The length depends
only on the label pair. Index the opposite tips on the $Y_j$ side
by $j$ and the label pair. The trees for the opposite words have
fixed shape. Thus only the last edge of each such path can change.
All degrees and completion attachments are independent of $\pi$.
With $t=0,\ldots,7$ specifying a label pair and a copy, the varying
edges and their endpoint labels are
\[
  \{u_{i,t},v_{\pi i,t}\},\qquad
  u_{i,t}=(4+t)q+i,\qquad v_{j,t}=(16+t)q+j .
\]
Reserve these disjoint ranges and fill the remaining positions
consistently. There is ample room, since just the interiors and
tips of these paths in both copies already give more than $80q$
vertices.

In the upper triangle every varying bit is an indicator
$[\pi i=j]$. All source rows are in the first half of the matrix
and each uses only one permutation row. Thus $b$ consecutive
bits involve at most $b$ such indicators in $O(1+b/n)$ permutation
rows, a bounded number when $b\le n$. In the sorted list, each varying edge is emitted
at its source. Other neighbors of this source lie outside the target
range for $t$, since they are internal on the path or in completion
pieces. Its rank within that row is fixed. Each target has exactly
one incoming varying edge, and every row emits a fixed number of
edges. As the range is aligned to $q=2^h$, the only varying bits
are exactly the $h$ digits of $\pi i$. Hence $b$ consecutive bits
use at most $b$ individual image bits.

By~\eqref{eq:permutation}, comparison of the two graphs decides
$f(\pi)$. Both are rigid. Section~\ref{sec:words} now gives the
claimed lower bounds since $q=\Theta(n)$ and $\log q=\Theta(\log n)$.
It remains to check the refinement assertion on this same family.

\subsection{Linear dimension for refinement}

The key point is that one graph vertex needs very few columns of
$D$ to determine its image. We assign to each vertex a set of
columns, called its scope, always including 0. For a pair type
$A_i$ include column $i$, and for an outer tuple type include its
five columns. All types of~\eqref{eq:permutation} other than $A_0$
require only column 0, since the local shifts there are prescribed.
Use these rules on both sides.
\begin{itemize}
\item Above the types in the ordered tree use $\{0\}$. Within a
type's word tree, at its representatives, on their pendants and
on the paths and ordered trees leading to their roles, use that
type's scope.
\item Beyond a role leaf, including on the tips, pendants and
joining path of the table, take the union for the two types. The
root of an opposite word tree itself is still the role leaf.
\item Use the scope of the attached vertex throughout its pieces.
The chain at the root and all fixed padding use $\{0\}$.
\end{itemize}
Each scope has size at most eleven.

For $S$ containing 0 with $|S|\le R$, any assignment in $\mathcal B_S$
induces a bijection from all vertices with scope contained in $S$
on side zero to their counterparts on side one. Indeed, translate
objects as at the end of Section~\ref{sec:rigid}. A row tuple whose
columns are present is translated by an even vector. Map prefixes
to the corresponding translated prefixes and keep positions on
paths. On an ordered tree of roles only the image of the owner
is needed. When the opposite type is also present the two actions
fit at the role leaf, and membership of every pair in the table
is preserved. The shift of $C$ takes the extended pendant to the
extended pendant. Carry along both copies and map each attached
piece by its fixed internal labels. These rules preserve scopes
and depend at each vertex only on its scope. The inverse uses
the same shifts. They preserve adjacency and nonadjacency on the
induced subgraphs, since the only edges crossing between parts are
the specified tree, path and attachment incidences.

For clarity, we give the counting argument behind the usual
refinement criterion~\cite[Theorem~5.2]{cfi}. Take $11(k+1)\le R$.
Call two tuples of at most $k+1$ vertices matched if some assignment
on the union of their scopes, including 0, gives their correspondence.
Matched tuples have the same equality and adjacency pattern. Deleting
positions preserves matching. For a matched tuple of length at most
$k$, fix a witnessing assignment. For each possible scope $U$ extend
it to include $U$ by Lemma~\ref{lem:extend}. Use this extension
on all vertices of scope exactly $U$. These disjoint bijections
combine into a bijection of the entire vertex sets under which
each one-vertex extension of the tuple is matched.

Consequently matched $k$-tuples have the same color in every round.
For the induction step the single bijection just obtained pairs
the vectors of colors under replacement in each of the $k$
positions, by adjoining a vertex and deleting the replaced position.
Starting with the empty tuple and applying the extension rule
successively pairs all $k$-tuples, so the color histograms agree.
Since $R=\Theta(n)$, this proves the remaining claim of
Theorem~\ref{thm:words}.

\subsection{A single changed bit at maximum degree three}

The base already suffices for a version in which the sorted lists
differ in only one prescribed bit.

\begin{corollary}\label{cor:onebit}
The bounds of Theorem~\ref{thm:words} hold at all sufficiently
large orders for connected bipartite graphs of maximum degree three
with the number of edges supplied. The hard pairs are rigid, with
diameter $O(\log n)$, the same linear-dimensional refinement
guarantee and just one changed bit in their sorted lists.
\end{corollary}

\begin{proof}
Stop at the base. Give $z_*$, the root,
$c_0$ and $c_1$ labels zero through three in that order. Only the
low bit of the second endpoint of the first edge changes. Use the
same ranges for $u,v$ with four choices of $t$. The path interiors
and tips alone give more than $40q$ vertices.

As before choose $q=\Theta(n)$ so the base has order $n_0\le n/2$.
Add $\lfloor(n-n_0-2)/170\rfloor$ fixed types using the increment
from Section~\ref{sec:padding}. Lengthen the root pendant by the
remaining two to 171 edges. It is the only pendant longer than
four. The new vertices are fixed in the local bijections. The list
length is independent of the permutation and can be given for free.
The upper bounds again use reading the words or enumerating
the edges using the known degree bound in~\eqref{eq:sparse-enumeration}.
The matrix algorithm needs no edge count.
\end{proof}

%% file: consequences.tex
\section{Long words, sparse recovery and recognition}\label{sec:consequences}

We collect further tight bounds from the same two tools, the
path switch and the ability to read an entire nonempty word at
one address. Throughout Appendices~\ref{sec:consequences}--\ref{sec:covers} let
$N=\binom n2$ and $1\le b\le N$ in the matrix model. Write
\[
           W_k(n,b)=\min\{n^2/b,\sqrt{k n^3/b}\}.
\]
Thus $W_1(n,b)$ is $n^{3/2}/\sqrt b$ through width $n$ and
$n^2/b$ thereafter. The classical bounds below allow randomness,
the quantum bounds allow bounded error, and all lower bounds
permit arbitrary starting addresses.

\subsection{The whole width range}

For the classes in the main theorems, the parameter that changes
with width is the number of permutation or forest rows a word
can reach.

\begin{corollary}\label{cor:wide}
The matrix bounds of Theorems~\ref{thm:switch} and~\ref{thm:words}
and Corollaries~\ref{cor:path} and~\ref{cor:onebit} extend to all
$1\le b\le N$ as $\Theta(W_1(n,b))$ quantum and $\Theta(n^2/b)$
classical. The list bounds extend as
$\Theta(\lceil n\log n/b\rceil)$ in both models for every $b\ge1$.
For unrestricted graph isomorphism, and for extracting the
automorphism group, both models have complexity $\Theta(n^2/b)$
when $n\le b\le N$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:imbalance} and Appendix~\ref{sec:words} the
parameter $c$ is $O(1+b/n)$ by the labeling. Thus the quantum
lower bound in the matrix is
$\Omega(n^{3/2}/\sqrt{b(1+b/n)})=\Omega(W_1(n,b))$.
The classical simulation by $b$ indicator probes still applies.
For $b\ge n$ reading every aligned word suffices even for
unrestricted inputs. In a sorted list the argument using one
changed digit of a binary image applies at every width, and a
nonconstant answer requires at least one query. Reading all
words again matches this bound on the stated classes.
\end{proof}

\subsection{Recovering an arbitrary sparse input}

The exact search in~\eqref{eq:sparse-enumeration} pays for the
number of occupied words. A block construction shows that no
better dependence on the edge budget is possible in general.

\begin{theorem}\label{thm:learn}
For $1\le M\le N$, recovering a graph with at most $M$ edges
has quantum query complexity
\[
                    \Theta\big(\min\{N/b,\sqrt{MN/b}\}\big).
\]
The bound holds also with certainty. The classical complexity
is $\Theta(N/b)$.
\end{theorem}
\begin{proof}
The upper bounds follow from~\eqref{eq:sparse-enumeration} and
reading the representation. Classically compare the zero input
with an input with a single one. Each position must be covered
with probability at least $1/3$ at the zero input.

Take $r=\min(M,\lfloor N/2\rfloor)$ disjoint consecutive blocks of
length $\ell=\lfloor N/r\rfloor$ with one arbitrary one in each.
Put zeros elsewhere. Moving any one inside its block gives degree
$r(\ell-1)=\Theta(N)$ in the relation on inputs. A word covers
at most $2+b/\ell$ ones. Orient a changed answer by a changed bit
from one to zero. There are $O(\ell+b)$ outgoing moves and at
most $b$ incoming moves, since each zero has a unique one in its
block if it can be entered. Lemma~\ref{lem:adv} gives the claim.
\end{proof}

If a property implies at most $M$ edges, run the exact procedure
with this cap on an arbitrary input. Count the edges recovered,
and check the proposed graph for the property by free computation.
If it passes, test for a differing word among the $L=\lceil N/b\rceil$
aligned words at cost $O(\sqrt L)$. This last bounded-error search
follows, for instance, from Lemmas~\ref{lem:tests}
and~\ref{lem:conversion} on the comparison bits. Each such bit
query is implemented by computing a word and uncomputing it.
Any incorrect acceptance requires missing a difference. Thus the
same quantum upper bound holds for recognition on arbitrary inputs.

\subsection{Minor-closed classes}

A graph class is minor-closed if vertex deletions, edge deletions
and edge contractions preserve membership. The following extension
in word width uses the structural criterion of Childs and
Kothari~\cite[Lemmas~3.1 and~3.5]{childs}. For single bits their
Theorems~3.6 and~4.2 give the tight bound. In particular planarity
was already treated in~\cite[Corollary~3 and Theorem~9]{smallset}.

\begin{theorem}\label{thm:minor}
Let $\mathcal P$ be a fixed minor-closed graph class that cannot
be described by finitely many forbidden ordinary subgraphs.
Recognition on arbitrary graphs has complexity
$\Theta_{\mathcal P}(W_1(n,b))$ quantum and
$\Theta_{\mathcal P}(n^2/b)$ classical.
\end{theorem}
\begin{proof}
Such a class has a linear edge bound, as recalled
in~\cite[Section~2]{childs}. Theorem~\ref{thm:learn} and the
recognition check give the upper bound.

We need a fixed graph $F\notin\mathcal P$ and an edge $xy$ such
that replacing it by two disjoint pendant paths of arbitrary
lengths at $x,y$ always gives membership. This is the conclusion
of~\cite[Lemma~3.5]{childs}. Here is a short way to obtain this
conclusion given the finite forbidden topological minor description
from~\cite[Corollary~2.1]{childs}. A topological minor appears
when some subdivision occurs as a subgraph.

There are infinitely many nonisomorphic graphs minimal under
ordinary subgraphs outside the class, or else these would suffice
as forbidden subgraphs. Each is a subdivision of one of the
finitely many forbidden topological minors by minimality.
Pass to an infinite sequence using the same graph and record
the lengths replacing its edges, in a fixed order. Pass to an
infinite subsequence nondecreasing in every coordinate. Indeed
any sequence of positive integers has an infinite constant or
strictly increasing subsequence, and there are only finitely many
coordinates. One length is unbounded, since the graphs are distinct.
Take $F$ to be the first subdivision in this subsequence and $xy$
any edge along that unbounded path. For any requested arm lengths
choose a later subdivision long enough to contain both arms in
place of $xy$. Delete a middle edge there, and shorten paths by
contractions and trim the new arms as needed. The first deletion
gives membership by minimality and the remaining operations
preserve it. This proves the criterion.

Use the forest of Lemma~\ref{lem:imbalance} on $m=n-|V(F)|$
vertices. In $F-xy$ add edges from $x$ to $u$ and from $y$ to
the endpoint named $b$ in that lemma. In case 0 this gives the
two pendant paths. In case 1 the resulting graph contains a
subdivision of $F$, and so lies outside the class. The fixed
part adds only constantly many vertices. Order the variable
vertices by color as in Section~\ref{sec:paths}. The lower
bounds follow from $c=O(1+b/n)$.
\end{proof}

For example, the criterion holds for forests with $F$ a triangle,
and for planarity with $F=K_5$. In the latter case the completion
by two pendant paths is planar since $K_5$ minus an edge is planar.
For treewidth or pathwidth at most a fixed $k\ge1$ we can use
a direct construction. Replace every edge of $K_{k+2}$ by the
same switch on disjoint copies of the vertex set of the input
forest, attaching the two named ends as above. In case 0 this
is a disjoint union of stars with subdivided arms. For $k=1$
these are paths. For $k\ge2$ they have pathwidth at most two,
by keeping the center and two consecutive vertices of one arm
at a time in each bag. In case 1 there is a $K_{k+2}$ minor,
forcing treewidth at least $k+1$. Indeed contraction preserves
a tree decomposition by identifying the ends in every bag, and
the pairwise intersecting subtrees of bags of the clique vertices
have a common node. For any desired large order use equal-size
copies and pad by fewer isolated vertices than the number of
edges of the clique. There are constantly many copies for fixed
$k$. The linear edge bound follows also by repeatedly removing a
vertex of degree at most $k$ from a leaf bag of a reduced tree
decomposition. These examples therefore have both bounds above.

%% file: certificates.tex
\section{Connectivity after failures}\label{sec:certificates}

We give a second application in which the number of failures can
grow with $n$. The output is one sparse subgraph preserving all
the required component partitions. This is a stronger output
requirement than a decision about a single connectivity threshold.

A failure pattern consists of a vertex set $S$ and a set $F$ of
unordered pairs of vertices. Remove the vertices of $S$ and all
edges in $F$. Listing a nonedge has no effect. A \emph{certificate}
for fewer than $k$ failures is a spanning subgraph with the same
component partition as the input after each pattern with
$|S|+|F|<k$. For $k=1$ the only pattern is empty.

Sparse certificates are classical. Nagamochi and
Ibaraki~\cite{ni} constructed sparse subgraphs for edge and
vertex connectivity. Even, Itkis and Rajsbaum~\cite[Theorem~3]{eir}
preserve local mixed connectivity up to a threshold using
successive forests. In a different oracle model,
Lee and Fan~\cite{scc} give a quantum algorithm for preserving
strong components after one failure in directed graphs with
incoming and outgoing adjacency arrays.

\begin{theorem}\label{thm:certificates}
For every $1\le k\le n$, returning a certificate with at most
$kn$ edges has query complexity
\[
           \Theta(W_k(n,b))\quad\text{quantum},\qquad
           \Theta(n^2/b)\quad\text{classical}.
\]
The bounds hold uniformly in $k,b$. They also hold for returning
all the component partitions, or just a bit for each pattern
saying whether the surviving graph is connected, with simultaneous
success on all patterns. Each output has the same bounds if
only vertex failures or only edge failures are required.
\end{theorem}

\subsection{Scanning words for independent rows}

The first tool generalizes the scan of bits in Section~\ref{sec:history}.
The key is to read a whole word only when a predicate on that
word succeeds. The bits needed at one vertex may be scattered
across the upper triangle.

\begin{lemma}\label{lem:wordtree}
Scan $L$ aligned words in order, testing one Boolean predicate of
each. A positive test permits reading the entire word. Later
predicates may depend on the earlier answers and the words so
read. If at most $r$ tests are positive on every input, where
$1\le r\le L$, the full record can be returned with bounded
error using $O(\sqrt{Lr})$ word queries.
\end{lemma}
\begin{proof}
Use~\eqref{eq:factor} with the filter $x_j\ne z_j$ meaning two
different words at address $j$. For a Boolean test $f$ of the
current word use the two factors $\ket{f(x_j)}$ and
$\ket{1-f(z_j)}$. Multiply both families at a zero by $\sqrt w$
and at a one by $1/\sqrt w$. The filter leaves exactly the
indicator of different answers. The whole word itself has the
two scalar factors one. First divergence as in
Lemma~\ref{lem:tests} gives charge at most
$Lw+r/w+r$ for the record. Take $w=\sqrt{r/L}$.

To check the conversion for words, write $O_x$ for the word XOR
oracle. Given the factors $u_{xj},v_{xj}$ for the whole record use
two orthogonal summands at address $j$, setting
\[
    w_{xj}=\frac{u_{xj}+v_{xj}}2\otimes\ket{0^b}
       \ \oplus\ \frac{u_{xj}-v_{xj}}2\otimes\ket{x_j}.
\]
The XOR exchanges the two response labels. For $x_j\ne z_j$ the
old auxiliary inner product minus the new one at this address is
\[
      \tfrac12\big(\langle u_{xj},v_{zj}\rangle+
                           \langle v_{xj},u_{zj}\rangle\big).
\]
It is zero for equal words. Thus the Gram identity of
Lemma~\ref{lem:conversion} holds and the squared auxiliary norm
is at most the charge by the parallelogram identity. Use the
uniform response state for an inactive query. For total charge $C$ and $m$ queries the same unitary construction
gives distance at most $2\sqrt{C/m}$. Thus a constant times the
charge suffices.
\end{proof}

\subsection{A basis preserving all partitions}

We use Kalai's hyperconnectivity matrix~\cite{kalai}, in the form
of Jackson and Tanigawa~\cite[Section~6.3, equation~(5)]{jt}.
A particular Vandermonde choice suffices. We prove directly why
the row span gives the required certificate.

Choose $p_i=(1,i,\ldots,i^{k-1})$ in $\mathbb R^k$ for
$i\in[n]$, with $p_i=(1)$ when $k=1$. Every set of at most
$k$ such vectors is independent. For each possible edge $ij$,
$i<j$, take a row of $kn$ entries with block $p_j$ at $i$,
block $-p_i$ at $j$, and zeros elsewhere. Let $H$ consist of
the edges of any row basis of the input graph.

\begin{lemma}\label{lem:span}
The graph $H$ is a certificate for fewer than $k$ failures.
\end{lemma}
\begin{proof}
First suppose deleting at most $k-1$ vertices other than $x,y$
separates $x,y$ in $H$. There is a vector $t$ orthogonal to the
vectors of all deleted vertices, with both $p_x\cdot t$ and
$p_y\cdot t$ nonzero. Indeed independence makes each forbidden
zero a proper subspace of the available space, and two proper
subspaces cannot cover it.

Put the vector $(p_i\cdot t)t$ at every vertex $i$ of the
remaining component of $x$ and zero elsewhere. Every basis row
vanishes on this block vector. The two products cancel on an
internal edge, and an edge leaving the component has a deleted
endpoint. Yet the row of $xy$ evaluates to
$\pm(p_x\cdot t)(p_y\cdot t)\ne0$. Thus $xy$ is absent from the
input.

Now suppose some pattern with $|S|+|F|<k$ separates in $H$ the
ends $x,y$ of an input edge surviving the pattern. For each
failed edge of $H$ choose one end outside $\{x,y\}$, possible
since $xy$ survives in the input and the graph is simple. Delete
all chosen vertices in addition to $S$. This still separates
$x,y$ in $H$ and uses fewer than $k$ vertices. This contradicts
the preceding conclusion. Every surviving edge therefore has
connected ends in the surviving subgraph, proving equality of
the component partitions.
\end{proof}

In the scan, test whether the word contains a present edge whose
row lies outside the current span. On a hit read the word and add
as many independent present rows as possible. Every rejected row
remains spanned. Each hit increases rank and the dimension is
$kn$. Lemma~\ref{lem:wordtree} with $L=\lceil N/b\rceil$ and
$r=\min(L,kn)$ gives $O(W_k(n,b))$ queries. A single correct
basis determines all partitions simultaneously. The classical
upper bound reads the input.

\subsection{One output bit per failure pattern}

The upper bound gives all the connectivity answers from one
subgraph. For the lower bound even one bit per pattern suffices.
We arrange that the disconnecting sets of right vertices reveal
an unordered family of neighborhoods.

\begin{proof}[Lower bounds in Theorem~\ref{thm:certificates}]
For $k=1$ use the forest of Lemma~\ref{lem:imbalance} on all $n$
vertices. Add the edge from $u$ to the endpoint called $b$ there.
Case 0 is a spanning path and case 1 is a cycle and a disjoint
path. Connectivity distinguishes them. The estimates with
$c=O(1+b/n)$ give the two lower bounds.

Let $k\ge2$ and put
\[
  h=\lfloor n/10\rfloor,\quad m=n-h,\quad
  r=\min\{k-1,\lfloor m/2\rfloor\},\quad
  \ell=\lfloor m/r\rfloor.
\]
Use the first $h$ labels on the left and the remaining $m$ on
the right. Make the right side a clique. Split its first $r\ell$
vertices into $r$ consecutive blocks of length $\ell$. Each
left vertex has one neighbor in each block, with no other edges.
Require all $h$ neighborhoods to be distinct. There is ample
room since
\[
      \ell^r\ge 1+r(\ell-1),\qquad
      r(\ell-1)>m/3
\]
by $\ell\ge2$ and $m<r(\ell+1)$.

Deleting $r$ right vertices disconnects this graph exactly when
those vertices are the neighborhood of some left vertex. The
remaining right vertices form a nonempty clique. Thus the
vertex-failure answers determine the unordered set of neighborhoods.
For edge failures, fix any left vertex and delete its pairs with
a proposed set of $r$ right vertices. This disconnects the graph
exactly when the proposal is correct. Pairs absent from the input
are legal in this test.

Move a single one within its block, subject to distinctness.
Every move changes the unordered set and hence both kinds of
answer. From each row at most $h-1$ moves are forbidden. The
relation therefore has degree at least
$h(r(\ell-1)-h+1)=\Omega(n^2)$ at every input. The variable
blocks are disjoint intervals of the same length across all
rows. A word can contain at most $2+b/\ell$ variable ones.
As in Theorem~\ref{thm:learn} the orientation degrees are
$O(\ell+b)$ and $O(b)$. Since $\ell=\Theta(n/k)$,
Lemma~\ref{lem:adv} gives the claimed quantum bound.

For the classical bound take a uniform valid input and simulate
each word with at most $b$ probes. Fix all other blocks of all
rows, leaving $u$ possible choices for the one in the current
block. These choices are equiprobable, and they require different
outputs. Fix the coins as well and run against zeros there,
enforcing the query cap even on this imaginary input. If $a$
distinct legal positions are probed, at most $a+1$ choices can
lead to a correct answer. The expected number of probes there
on a genuine input is at least
\[
                \sum_{j=1}^a\frac{u-j+1}{u}\ge a/2.
\]
Averaging over the coins, success at least $2/3$ forces
$\E a\ge2u/3-1$. The mean probe count is at least $(u-1)/6$
for $u\ge2$, and this last bound holds trivially for $u=1$.
At every input the sum of $u-1$ over blocks equals its degree
in the relation. Taking expectations and dividing by $b$ proves
the classical bound.
\end{proof}

\subsection{Single decisions}

Several familiar graph decisions have tight bounds throughout the
word range. We give their reductions to make explicit where the
number of failures is fixed. For the different task of computing
vertex connectivity with no fixed threshold see
Senge~\cite[Section~10.33.42]{senge}.

\begin{corollary}\label{cor:connected}
Connectivity, bipartiteness, and for each fixed $k\ge1$ vertex
or edge connectivity at least $k$ have quantum complexity
$\Theta_k(W_1(n,b))$ and classical complexity $\Theta_k(n^2/b)$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:certificates} for the connectivity questions.
For a lower bound at fixed $k$ use the preceding path versus cycle
and path on $\lfloor n/k\rfloor$ vertices. Replace each vertex by
a clique of order $k$ and each edge by all edges between the two
cliques. Put any remaining vertices into one specified clique
with the same external neighbors. The disconnected case stays
disconnected. On the path, fewer than $k$ vertex deletions leave
every clique nonempty. For edge deletions, every nontrivial cut
of two consecutive cliques together, a complete graph on at least
$2k$ vertices, has size at least $2k-1$. Thus every consecutive
pair stays connected. Copy the original color order for the
cliques. Degrees are $O(k)$, and each variable indicator occurs
in a row of length $\Omega(n)$, giving the required word lower
bounds for fixed $k$.

For bipartiteness take the largest odd order at most $n$ in the
same path switch, adding one isolated vertex if necessary.
In case 1 the cycle is odd by the color rule of
Lemma~\ref{lem:imbalance}. For the upper bound find a spanning
forest by the basis scan with $k=1$, where independent rows are
exactly forests. Indeed a cycle gives a signed dependence and a
leaf forces its incident coefficient to vanish. Color the forest
alternately and search the input for a monochromatic edge by
words. Every input edge is within a component of the forest.
The coloring on a connected bipartite component is forced up to
exchange, so this test suffices. Use constant error reduction for
the two operations.

For $b=1$ the bounds for ordinary connectivity go back to
D\"urr et al.~\cite[Theorems~9 and~23]{durr}, and the bipartiteness
lower bound to Zhang~\cite[Theorem~4]{zhang}.
\end{proof}

\subsection{One subgraph for all weight thresholds}

We strengthen Theorem~\ref{thm:certificates} by requiring the same
subgraph to work throughout an ordering of the edges. This also
handles a prescribed sequence of edge deletions. The main change
is that adding a word can replace basis edges without increasing
rank.

Allow weights from any finite ordered set of numbers. A word now
returns $b$ consecutive \emph{entries} of the upper triangle,
each encoding either absence or the weight of the edge. For
public weights on potential edges it suffices to query the
original $b$ bits. Order present edges first by weight and then
by their address. By a prefix we mean an initial segment of this
total order. Restrict both graphs to that same set of allowed
edges before applying a failure pattern.

\begin{theorem}\label{thm:prefix}
For $1\le k\le n$, one can return a weighted spanning subgraph
with at most $kn$ edges preserving the component partition at
every prefix under every pattern of fewer than $k$ failures.
The required numbers of queries are
\[
           \Theta(W_k(n,b))\quad\text{quantum},\qquad
           \Theta(n^2/b)\quad\text{classical}.
\]
The bounds also hold for returning the minimum spanning forest
after every such pattern, with ties broken by address. The
guarantee is simultaneous. Both conclusions allow restriction
to just vertex failures or just edge failures.
\end{theorem}

For $k=b=1$ the minimum spanning forest bound is due to
D\"urr et al.~\cite[Section~4 and Theorems~8 and~23]{durr}.
We use the improving elements of matroid sampling
\cite[Section~2]{karger} and the backwards analysis of
Chan~\cite{chanmst}, with a word in place of a single edge.

\begin{proof}
For any set of weighted edges $U$ let $B(U)$ be its greedy row
basis, scanning in the specified total order and retaining a row
exactly when it is independent of the earlier ones. Every prefix
of $U$ has its row space spanned by the basis elements in the
prefix. Lemma~\ref{lem:span} applies separately to all prefixes.
Thus $B(U)$ has the claimed property on $U$.

For each pattern, apply Kruskal's rule~\cite[Construction~A]{kruskal}
on the surviving edges. It selects precisely the edges whose
insertion changes the component partition. All these changes
occur at the same steps in the surviving basis, proving that it
gives the identical forest. In particular the certificate suffices
to compute every requested forest.

It remains to find the basis of the full input. For the edges
$U'$ processed so far and the edges $V$ in the next word we have
\[
                   B(U'\cup V)=B(B(U')\cup V)
\]
since a discarded row is spanned by earlier rows of $B(U')$,
a fact that survives adding $V$.
Consequently we can maintain the basis in any order of the words.
Test each new word by the predicate that its edges change the
current basis, reading the word on a positive answer. This
predicate uses only the current basis and that word. It holds
exactly when the new basis uses an edge from the new word.

Process the $L=\lceil N/b\rceil$ words in a uniformly random
order. Fix the input and condition on the unordered set of the
first $i$ words. The new basis at step $i$ is determined, and
its edges touch at most $kn$ words. The last word
is uniform among the $i$ words, so the probability of a positive test
at this step is at most
\[
                        p_i=\min\{1,kn/i\}.
\]
We have not conditioned on the order of the first $i-1$ words.
For example, a new lighter edge on a cycle can enter the basis
even if all its endpoints are already connected for $k=1$.
Counting just rank increases would miss such changes.

Use Lemma~\ref{lem:wordtree} with the price at step $i$ changed
to $w_i=\sqrt{p_i}$ on a negative test and $1/w_i$ on a positive
test. For each fixed order its proof applies verbatim with these
reciprocal prices. For each fixed input the mean charge over
orders, including the reads, is at most
\[
     \sum_{i=1}^{L}\big(w_i+p_i/w_i+p_i\big)
             =O\big(\sqrt{L\min\{L,kn\}}\big).
\]
Choose the same query cap $m$ for every order. The mean readout
error is at most $\E[2\sqrt{C/m}]\le 2\sqrt{\E C/m}$ by the
word conversion, where $C$ is the input's charge for that order.
Taking $m$ a sufficiently large constant times the displayed
bound gives the upper bound. The XOR calculation works for any
fixed response length. The classical algorithm reads all words.

With a single weight the full prefix already gives the
requirement of Theorem~\ref{thm:certificates}. Each returned
forest determines its component partition, so the same lower
bounds apply to both outputs.
\end{proof}

%% file: covers.tex
\section{Queries with a supplied vertex cover}\label{sec:covers}

What does a supplied vertex cover save when a query returns a
whole word? We obtain three regimes for the quantum complexity. Scattering the cover labels
limits the benefit of short words, while long words allow several
entire rows to be handled in a single test.

A set $X$ of $\ell$ named vertices is given for free. It is
promised to meet every edge and need not be minimum. The input
uses the original label order. In particular the labels of $X$
need not be consecutive. For a graph $G$, the partition on $X$
is obtained by intersecting the components of $G$ with $X$ and
omitting empty sets. Paths can go outside $X$. Use the same
convention on the surviving vertices after failures.

\begin{theorem}\label{thm:coverwords}
For each of the following problems with a supplied vertex cover,
the bounded-error complexities are
\[
  \Theta\big(\min\{\ell\sqrt n,\ n\sqrt{\ell/b},\ n^2/b\}\big)
  \quad\text{quantum},\qquad
  \Theta\big(\min\{n\ell,n^2/b\}\big)
  \quad\text{classical}.
\]
The bounds hold for $1\le b\le\binom n2$ and $\ell_0\le\ell\le n$.
The constants and $\ell_0$ may depend on the fixed class or
fixed integer $k\ge1$.
\begin{enumerate}
\item Recognize any class as in Theorem~\ref{thm:minor}.
\item Decide connectivity, connectivity of a specified pair,
or bipartiteness.
\item Decide whether the graph stays connected under every
pattern of fewer than $k$ failures. This holds for vertex
failures, edge failures and mixed failures separately.
\item Return the partitions on $X$ simultaneously for all
patterns of fewer than $k$ failures, again in any of the three
models.
\end{enumerate}
\end{theorem}

For example, the bounds apply to cycle detection and planarity.
At $b=1$ the quantum cost is $\Theta(\ell\sqrt n)$. The gain
from longer words begins at width of order $n/\ell$ and reading
the entire representation is optimal from order $n^2/\ell$
onwards. The last problem concerns just the cover. Even in
the absence of failures the unreported vertices could contain
many singleton components. In particular its upper bound does
not extend by this argument to returning the full partition.

Terao and Mori~\cite[Theorem~1.1]{tm} study, among other questions, finding
a small cover. The supplied-cover model is also used
in~\cite[Section~8]{qrk}, which gives parameterized quantum
bounds for path and cycle problems. Its Theorem~8.3 allows a
variable length target. Here we use fixed properties and track
the width of a query as well as the size of the cover.

\subsection{Which outside vertices to retain}

First we describe deterministic summaries with free access to the
neighborhoods that have already been processed. The vertices
outside $X$ form an independent set. Start with the graph on $X$ and add
outside vertices one at a time, each with a star of edges to $X$.
In all three summaries a test tells us when we may skip a star.
There will be only $O(\ell)$ retentions or stops.

\paragraph{Recognition.}
Fix a class $\calP$ as in Theorem~\ref{thm:minor}. Every graph
in the class on $v$ vertices has at most $Cv$ edges for a
constant $C$. Its forbidden topological minors have at most
$h$ vertices for some constant $h$. Keep every outside vertex
of degree greater than $2C$. For each smaller neighborhood keep
its first $h+2\binom h2$ copies, or all if there are fewer.
Stop and reject as soon as the retained graph is outside the
class.

To see sufficiency, take a forbidden subdivision of minimum total
length in the full graph if one exists. At most $h$ copies of
one neighborhood can be branch vertices. Any path replacing
one edge has at most two further copies in its interior. Otherwise
join the first directly to the vertex following the third, using
equality of neighborhoods. This shortens the path without
introducing new intersections. Permuting copies now gives a
forbidden subdivision among the retained vertices. The reverse
implication is immediate.

In a graph in the class there are at most $\ell$ outside
vertices of degree greater than $2C$, by applying the edge bound
to these vertices together with $X$. There are also $O(\ell)$
distinct neighborhoods. To prove this, build a graph on $X$,
initially empty. For each outside vertex add one still missing
pair of its neighbors if possible. The resulting graph is a
minor, since each added edge uses a different path of length
two with its own internal vertex. At most $C\ell$ vertices
caused an addition. Each other neighborhood is a clique in the
final graph. It has $O(\ell)$ cliques, since one can successively
remove vertices with at most $2C$ remaining neighbors and charge
each nonempty clique to its first vertex removed. This bounds
the retained order and hence the number of retained edges by
$O(\ell)$, including a possible last vertex with at most $\ell$
edges.

\paragraph{Bipartiteness.}
Keep a forest with relative colors in each component and stop
at a coloring conflict. If an outside vertex has neighbors
in different components, keep its star, inserting only the
edges that join components and checking the other edges for
conflicts. If all its neighbors lie in one component, two
different colors force rejection. Otherwise the vertex can be
colored at the end and is skipped. Skip isolated vertices too.
Every retention merges components on $X$, so there are at most
$\ell-1$ retentions.

\paragraph{Partitions on the cover.}
Here a pair of vertices of $X$ is called separated if some
pattern of fewer than $k$ mixed failures in the current graph
leaves both present but disconnected. Use this same test even
for the two restricted failure models. The current graph consists
of the cover and the retained stars. We can store a row basis as
in Lemma~\ref{lem:span}, which suffices for the test. Keep an
outside vertex just when two of its neighbors are separated.
After any failures, a skipped star can connect only neighbors
already in one component, so skipping it preserves the required
partitions. Indeed one can replace each passage through a skipped
vertex by a path present at the time of the skip and surviving
the same failures.

\begin{lemma}\label{lem:pairstars}
At most $k^2\ell$ outside vertices are retained. The test on
a neighborhood uses only the first $k$ neighbors, or all if
fewer, and a search for a separated pair involving one of them.
\end{lemma}
\begin{proof}
If a pattern separates two neighbors and $k$ representatives
are available, at least one representative survives. At least
one of the separated neighbors must be in a different component
from it. When fewer representatives are available all neighbors
are known.

Mark one separated pair for each retention. Any one pair can
occur at most $k$ times. Its $k$ paths of length two would
otherwise survive in at least one copy whenever both ends
survive. We show that the distinct marked pairs, in order of
first occurrence, are independent in the row representation
of Appendix~\ref{sec:certificates} on $X$.

Suppose a new pair $xy$ were spanned by the earlier distinct
pairs. In their simple graph with $xy$ added, a basis omitting
$xy$ would then preserve all component partitions after fewer
than $k$ failures. For each earlier pair choose its first
representing path through a retained vertex. These paths have
distinct internal vertices and no common edge. A separating
pattern in the current graph induces failures in the simple
graph by retaining its cover deletions and deleting an earlier
pair for each lost internal vertex or lost path edge. This uses
at most the original budget and does not delete the new pair
$xy$. By Lemma~\ref{lem:span} the remaining earlier pairs
connect $x,y$. The corresponding surviving paths contradict
separation. Here one may reason in the full graph of retained
stars since the stored basis gives exactly its partitions.
Thus there are at most $k\ell$ distinct marked pairs and the
multiplicity bound proves the lemma.
\end{proof}

For example, take $k=2$, two nonadjacent cover vertices $x,y$
and a succession of outside vertices with neighborhood $\{x,y\}$.
The first star connects $x$ and $y$. Losing its center still
separates them, so the second star is retained as well. A third
star of this type can be skipped. Its center is still in
the component of $x$ and $y$ before any failures. The partition
on the cover records only the relation between $x$ and $y$.

For the single connectivity threshold also stop and reject
if any outside vertex has degree less than $k$. Such a vertex
can be isolated by deleting its neighbors or its edges, and
we take $n>k$. Conversely, if these degrees are at least $k$,
every surviving outside vertex still has a surviving edge to
the cover. It is now enough to check connectivity on the
surviving cover for the requested family of failures.
For ordinary connectivity use $k=1$. For a specified pair
include its two ends in $X$, at an additive cost of at most
two vertices, and read their relation.

\subsection{Accessing the summaries by words}

We now specify how to process the stars when some of their bits
occur in rows of the cover. The distinction matters because a
word runs in the fixed order of the upper triangle.

Here are two consequences of the prices in Lemma~\ref{lem:wordtree}.
In a scan with $L$ tests and at most $r$ positive answers,
testing one word per step and reading it on a positive
answer costs $O(\sqrt{Lr})$ in total, for $1\le r\le L$.
For Boolean tests admitting factors of charge at most $a$
each, just the answers cost $O(a\sqrt{Lr})$ in total. Indeed
multiply the factors by the two scales in that lemma. Different
scans can be interleaved by using the entire earlier transcript
at each node. A test of an interval of at most $b$ bits has
constant charge because two aligned words suffice. To retain
only a Boolean function of a finer local record, tensor its
factors with the two complementary output labels as in
Lemma~\ref{lem:tests}.

In particular, on $s$ words we can locate the first word
satisfying any predicate and learn it, or report absence, with
charge $O(\sqrt s)$. A bounded number of such searches on an
outside row suffices for the retention tests. For recognition
we stop after a constant number of neighbors or obtain the
whole neighborhood. For bipartiteness we find a first neighbor
if any, then look for one in a different component or of the
other color. For partitions use Lemma~\ref{lem:pairstars},
checking the representatives against each other as well.
Searching for the first $k$ neighbors also detects a small
degree. Already known bits of the same star may be used for
free. The output of the retention test is just the bit saying
whether further action is required, including a possible stop.

\paragraph{Bits.}
Start by processing the $\binom\ell2$ pairs within $X$. For each
outside vertex its $\ell$ possible incident bits give a test of
charge $O(\sqrt\ell)$. There are at most $n$ such tests and only
$O(\ell)$ positive ones. Upon a positive answer process the
star anew. For recognition read its present edges. In the other
cases retain only edges that extend the current forest or row
basis, also testing for a coloring conflict in the forest case.
The small-degree stop, when relevant, can be checked again by
the same search. Counting the core too, the individual probes
of this scan number $O(\ell^2)$ and at most $O(\ell)$ are
positive. For the basis this follows from its dimension on the
retained vertices. Hence the total charge is
\[
             O(\sqrt\ell\sqrt{n\ell}+\ell^{3/2})
                       = O(\ell\sqrt n).
\]
This solution works at every width by simulating individual bits.

\paragraph{Words up to length $n$.}
First process every pair whose smaller label lies in $X$.
These rows occupy $O(\ell n/b)$ intervals of length at most
$b$. For recognition learn their present edges, stopping on
a detected obstruction. For bipartiteness keep the forest or
stop on a conflict. For connectivity questions keep a basis
on all $n$ vertices. Test a word for an edge that needs action
under the current summary. If one exists, read the word and
process its edges in order. A word requiring action contributes
an edge or stops the scan. Thus there are $O(n)$ positive tests,
by sparsity, forest size or rank respectively. The charge is
$O(n\sqrt{\ell/b})$, using direct readout if the number of
intervals is smaller than the positive bound.

Use the learned edges as a replacement for this part of the
graph. This is exact for recognition. The forest has the
same coloring constraints, which suffice after any further
edges are added. Likewise the basis has the same span even
after adjoining any further rows, so Lemma~\ref{lem:span}
applies to the completed graph. To see this, take a common basis from
the replacement together with the additional rows. It is also
a basis of the original graph with the same additions, so both
graphs agree with this subgraph after each failure pattern.
Degrees clipped at $k$ also agree in this case. Indeed projection of the span to a vertex
block has dimension the smaller of $k$ and the degree, by
Vandermonde independence.

Start the summaries afresh with just the edges of the replacement
within $X$. Use its other edges as the known part of each
outside star. This time the unknown part of a star lies in
one upper-triangle row and uses $s=O(n/b)$ words. As in the
bit case, test all stars and process the $O(\ell)$ positive
ones in detail. A detailed scan tests a word for a present
edge, a forest update or conflict, or a basis extension, as
appropriate. Use only the relevant bits of each word. Again
there are $O(\ell)$ positive word tests during the detailed
scans. These costs sum to
\[
            O(\sqrt{s}\sqrt{n\ell}+\ell\sqrt{s})
                    =O(n\sqrt{\ell/b}).
\]

\paragraph{Longer words.}
For $b\ge n$ we may read the entire representation if
$\ell\ge n^2/b$. Otherwise read all the rows with smaller
endpoint in $X$ in $O(\ell)$ queries. Keep their edges as the
known data. Group the remaining work into consecutive groups
of $\lfloor b/n\rfloor$ rows of the upper triangle, ignoring
the rows already read. Each group fits into an interval of
length at most $b$. Test whether any outside row in the group
requires action with the current summary. If so, read the
interval and process these rows in order. Until the first
such action the summary is unchanged, so there are at most
$O(\ell)$ positive groups. With $O(n^2/b)$ groups the charge
including the initial readout is $O(n\sqrt{\ell/b})$.
This proves all quantum upper bounds. The classical bounds
follow by reading every possible incidence with the cover or
the whole representation.

\subsection{Switches with a supplied cover}

For the lower bounds we use paths on a smaller set of vertices
and choose a different outside vertex for each path edge.
The two relevant counts for a word are the number of possible
variable positions and the number actually occupied.

\paragraph{Positions and paths.}
Take $q=\lfloor\ell/32\rfloor$ distinguished vertices in the
last half of the label order, spaced $\Theta(n/q)$ apart.
Include them and the constantly many other fixed vertices
required below in the cover, padding the cover arbitrarily
to size $\ell$. All variable edges run from the pool of the
first $\lfloor n/2\rfloor$ labels to the distinguished vertices.
Every word has at most
\[
           O(U),\qquad U=1+bq/n
\]
possible variable positions. Indeed it meets $O(1+b/n)$ pool
rows, and a segment of length $t$ in such a row contains
$O(1+tq/n)$ possible positions. Divide the pool into
$\Theta(q)$ consecutive groups of sizes differing by at most
one. Only one vertex in each group may carry any variable ones,
and at most two such ones. Thus every word has at most
\[
           O(V),\qquad V=1+bq/n^2
\]
variable ones, since the pool rows in the word meet only
$O(1+(1+b/n)q/n)$ groups.

Use the $q$ vertices for two directed paths with fixed sources
$u,w$ and targets $v,z$. Each path has between $q/3$ and $2q/3$
vertices. In case A they run from $u$ to $v$ and from $w$ to $z$.
In case B the targets are exchanged. Cut one edge of each path
and swap their heads. In both directions there are $\Omega(q^2)$
legal choices, by making the cuts within $q/20$ of the respective
midpoints. Directions specify the construction only. Each edge
will be a path of length two in the undirected graph. For each
word, orient a relation edge of Lemma~\ref{lem:adv} by selecting
one position where that word differs and going from one to zero
at that position.

\paragraph{A forbidden subdivision.}
Use the graph $F$ and edge $xy$ from the proof of
Theorem~\ref{thm:minor}. Identify $x$ with $u$ and $y$ with $v$
and include $F-xy$. Use $4q$ pool groups. Realize each path
edge through a different group, choosing any one vertex there.
Every unused vertex is isolated, apart from the fixed graph.
In case B the paths from $u$ to $z$ and from $w$ to $v$
give the two pendant paths and hence membership. The isolates
cause no problem since we may first lengthen a pendant path and
then delete edges. In case A the path from $u$ to $v$ completes
a subdivision of $F$. The paths with their directed orders are
recovered from the labeled input by following the pool vertices
from the two sources.

With each switch use two fresh vertices in distinct previously
unused groups and free the old two. This move is reversible.
There are $\Omega(q^2n^2)$ different neighbors at every input.
For a specified present bit, removing it fixes a path edge,
leaving $O(qn^2)$ choices. Inserting a specified absent bit
requires cutting an edge incident with its distinguished
endpoint, fixing that cut up to two choices. It also specifies
one new pool vertex. This leaves $O(qn)$ choices.
Lemma~\ref{lem:adv} therefore gives
\[
       \Omega\left(\frac{q^2n^2}{\sqrt{Vqn^2\,Uqn}}\right)
       =\Omega\left(\frac{q\sqrt n}{\sqrt{UV}}\right).
\]
Since $q=\Theta(\ell)$, splitting at $b=n/q$ and $b=n^2/q$
gives the stated minimum.

\paragraph{Connectivity and colors.}
Use a group for each of the $q-2$ possible tails, with size
$\Theta(r)$ where $r=n/q$. Join every group member to its
tail. Exactly one also joins the successor of this tail.
Only the latter incidence is variable. Include the fixed edge
$uz$ and attach all remaining vertices as leaves at $u$.
Case A is a tree. Case B is disconnected and the even path
from $u$ to $z$ together with $uz$ forms an odd cycle. In
particular $u$ and $v$ are connected exactly in case A, so
the partition on $X$ even without failures distinguishes
the cases.

For each cut tail reselect its active group member arbitrarily.
The relation has minimum degree $\Omega(q^2r^2)$. Removing one
variable bit fixes its tail, leaving $O(qr^2)$ choices.
Inserting one fixes the tail, its new successor and its new
group member. The current predecessor of that successor gives
the other tail. Thus only $O(r)$ choices remain.
Lemma~\ref{lem:adv} gives
\[
          \Omega\left(\frac{q^2r^2}{\sqrt{Vqr^2\,Ur}}\right)
                =\Omega\left(\frac{q\sqrt n}{\sqrt{UV}}\right).
\]

For the single threshold at a fixed $k$, use this last
construction on $\lfloor n/k\rfloor$ vertices with a cover of
size $\lfloor\ell/k\rfloor$. Replace each vertex by $k$
consecutive independent copies, assigning the fewer than $k$
remaining vertices as extra copies of a nondistinguished
vertex. Only the copies of distinguished vertices are needed
in the cover. Pad it to size $\ell$ in a fixed way. Each edge becomes a complete
bipartite graph. Each such block remains connected after fewer than $k$ mixed
failures. After $j$ vertex deletions its two parts have size
at least $k-j$, and every nontrivial cut has at least $k-j$
edges. Indeed a cut splitting one part is crossed by at least
one edge from each vertex of the other part. Thus a connected
base graph remains connected under the allowed failures,
whereas a disconnected one stays disconnected even initially.
The relation on the base graphs is unchanged. The spacing
and occupied group bounds on a word change by constant factors
depending only on $k$, since each old row and each old incidence
has only boundedly many copies. This gives the same order.

\paragraph{Classical queries.}
In the recognition problem take a maximal graph in the class
using only the pool-to-distinguished pairs. The empty graph
is available by deletion from a positive instance. At most
$Cn$ of the $\Theta(nq)$ pairs are present, so for sufficiently
large $\ell_0$ there are $\Omega(nq)$ individual additions
changing the answer. For connectivity use two disjoint stars
with centers in the cover, putting the pool on one side and
the distinguished vertices on the other. Every such addition
joins the stars and connects their centers. For bipartiteness
use one star with all these vertices as leaves. Any addition
forms a triangle. For the single threshold, use the same
independent copies of the two stars as above, including the
copies of both centers in the cover. Adding the complete
bipartite block of a single base pair changes the answer. A word still meets only $O_k(U)$ of these possible
changes. Couple executions up to the
first query meeting a change. Each change must be met with
probability at least $1/3$ on the unmodified input. The resulting bound is
$\Omega(nq/U)$, completing the proof of
Theorem~\ref{thm:coverwords}.

\paragraph{Example.}
Take a cover of size $\lfloor\sqrt n\rfloor$. A word of
$\lfloor\sqrt n\rfloor$ bits can still meet only constantly
many possible variable positions in the lower bound. At width
$n$ a word can contain a whole row, while at width
$\lfloor n^{3/2}\rfloor$ even reading the entire representation
is optimal. The table gives orders of growth, with widths
rounded down.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Width & $1$ & $\sqrt n$ & $n$ & $n^{3/2}$\\
\midrule
Quantum & $n$ & $n$ & $n^{3/4}$ & $\sqrt n$\\
Randomized & $n^{3/2}$ & $n^{3/2}$ & $n$ & $\sqrt n$\\
\bottomrule
\end{tabular}
\end{center}

%% file: references.bib
@misc{amb,
  author = {Andris Ambainis},
  title = {Quantum lower bounds by quantum arguments},
  howpublished = {arXiv:quant-ph/0002066v1},
  year = {2000},
  url = {https://arxiv.org/abs/quant-ph/0002066v1}
}

@misc{bhmt,
  author = {Gilles Brassard and Peter H{\o}yer and Michele Mosca and Alain Tapp},
  title = {Quantum amplitude amplification and estimation},
  howpublished = {arXiv:quant-ph/0005055v1},
  year = {2000},
  url = {https://arxiv.org/abs/quant-ph/0005055v1}
}

@misc{bo,
  author = {Costin B{\u a}descu and Ryan O'Donnell},
  title = {Improved quantum data analysis},
  howpublished = {arXiv:2011.10908v4},
  year = {2024},
  url = {https://arxiv.org/abs/2011.10908v4}
}

@misc{cfmw,
  author = {Sourav Chakraborty and Eldar Fischer and Arie Matsliah and Ronald de Wolf},
  title = {New results on quantum property testing},
  howpublished = {arXiv:1005.0523v3},
  year = {2010},
  url = {https://arxiv.org/abs/1005.0523v3}
}

@misc{durr,
  author = {Christoph D{\"u}rr and Mark Heiligman and Peter H{\o}yer and Mehdi Mhalla},
  title = {Quantum query complexity of some graph problems},
  howpublished = {arXiv:quant-ph/0401091v2},
  year = {2004},
  url = {https://arxiv.org/abs/quant-ph/0401091v2}
}

@misc{fr,
  author = {Omar Fawzi and Renato Renner},
  title = {Quantum conditional mutual information and approximate {Markov} chains},
  howpublished = {arXiv:1410.0664v3},
  year = {2015},
  url = {https://arxiv.org/abs/1410.0664v3}
}

@misc{hlm,
  author = {Aram W. Harrow and Cedric Yen-Yu Lin and Ashley Montanaro},
  title = {Sequential measurements, disturbance and property testing},
  howpublished = {arXiv:1607.03236v3},
  year = {2016},
  url = {https://arxiv.org/abs/1607.03236v3}
}

@misc{jhl,
  author = {Fernando Granha Jeronimo and Qizhao Huang and Lenny Liu},
  title = {Dimension-free polylogarithmic quantum shadow tomography},
  howpublished = {arXiv:2608.06345v3},
  year = {2026},
  url = {https://arxiv.org/abs/2608.06345v3}
}

@misc{jrsww,
  author = {Marius Junge and Renato Renner and David Sutter and Mark M. Wilde and Andreas Winter},
  title = {Universal recovery maps and approximate sufficiency of quantum relative entropy},
  howpublished = {arXiv:1509.07127v3},
  year = {2018},
  url = {https://arxiv.org/abs/1509.07127v3}
}

@misc{kothari,
  author = {Robin Kothari},
  title = {An optimal quantum algorithm for the oracle identification problem},
  howpublished = {arXiv:1311.7685v2},
  year = {2014},
  url = {https://arxiv.org/abs/1311.7685v2}
}

@misc{kul,
  author = {Prateek P. Kulkarni},
  title = {Quantum algorithms for approximate graph isomorphism testing},
  howpublished = {arXiv:2603.02656v2},
  year = {2026},
  url = {https://arxiv.org/abs/2603.02656v2}
}

@misc{ns,
  author = {Daniel Neuen and Pascal Schweitzer},
  title = {An exponential lower bound for individualization-refinement algorithms for graph isomorphism},
  howpublished = {arXiv:1705.03283v1},
  year = {2017},
  url = {https://arxiv.org/abs/1705.03283v1}
}

@misc{onset,
  author = {Andris Ambainis and Kazuo Iwama and Masaki Nakanishi and Harumichi Nishimura and Rudy Raymond and Seiichiro Tani and Shigeru Yamashita},
  title = {Average/worst-case gap of quantum query complexities by on-set size},
  howpublished = {arXiv:0908.2468v1},
  year = {2009},
  url = {https://arxiv.org/abs/0908.2468v1}
}

@misc{sheshadri,
  author = {Karthik Sheshadri},
  title = {A {Lean}-verified proof that {CPT+WSC+Rank} is a proper subset of {PTIME}},
  howpublished = {arXiv:2612.21673v2},
  year = {2026},
  url = {https://arxiv.org/abs/2612.21673v2}
}

@inproceedings{smallset,
  author = {Andris Ambainis and Kazuo Iwama and Masaki Nakanishi and Harumichi Nishimura and Rudy Raymond and Seiichiro Tani and Shigeru Yamashita},
  title = {Quantum query complexity of {Boolean} functions with small on-sets},
  booktitle = {Algorithms and Computation, 19th International Symposium ({ISAAC})},
  pages = {907--918},
  year = {2008},
  url = {https://www.kecl.ntt.co.jp/people/tani.seiichiro/pdf/SmallOnSets.pdf}
}

@article{cfi,
  author = {Jin-Yi Cai and Martin F{\"u}rer and Neil Immerman},
  title = {An optimal lower bound on the number of variables for graph identification},
  journal = {Combinatorica},
  volume = {12},
  pages = {389--410},
  year = {1992},
  url = {https://people.cs.umass.edu/~immerman/pub/opt.pdf}
}

@article{gs,
  author = {Yuri Gurevich and Saharon Shelah},
  title = {On finite rigid structures},
  journal = {The Journal of Symbolic Logic},
  volume = {61},
  pages = {549--562},
  year = {1996},
  url = {https://shelah.logic.at/files/95810/526.pdf}
}

@article{luks,
  author = {Eugene M. Luks},
  title = {Isomorphism of graphs of bounded valence can be tested in polynomial time},
  journal = {Journal of Computer and System Sciences},
  volume = {25},
  pages = {42--65},
  year = {1982},
  url = {https://ix.cs.uoregon.edu/~luks/iso.pdf}
}

@misc{schubr,
  author = {Scott Schubr},
  title = {Linear lower bounds for testing isomorphism to a fixed cubic graph},
  howpublished = {Luminary Research Archive, LO-2026-0057, edition 12},
  year = {2026},
  url = {https://research.luminaryoddities.org/LO-2026-0057/v/12}
}

@misc{lee,
  author = {Troy Lee and Rajat Mittal and Ben W. Reichardt and Robert {\v S}palek and Mario Szegedy},
  title = {Quantum query complexity of state conversion},
  howpublished = {arXiv:1011.3020v2},
  year = {2011},
  url = {https://arxiv.org/abs/1011.3020v2}
}

@misc{belovs,
  author = {Aleksandrs Belovs and Duyal Yolcu},
  title = {One-way ticket to {Las Vegas} and the quantum adversary},
  howpublished = {arXiv:2301.02003v1},
  year = {2023},
  url = {https://arxiv.org/abs/2301.02003v1}
}

@misc{childs,
  author = {Andrew M. Childs and Robin Kothari},
  title = {Quantum query complexity of minor-closed graph properties},
  howpublished = {arXiv:1011.1443v2},
  year = {2011},
  url = {https://arxiv.org/abs/1011.1443v2}
}

@article{bab,
  author = {L{\'a}szl{\'o} Babai},
  title = {On the length of subgroup chains in the symmetric group},
  journal = {Communications in Algebra},
  volume = {14},
  number = {9},
  pages = {1729--1736},
  year = {1986},
  url = {https://portal.mardi4nfdi.de/wiki/On_the_length_of_subgroup_chains_in_the_symmetric_group}
}

@article{cst,
  author = {Peter J. Cameron and Ron Solomon and Alexandre Turull},
  title = {Chains of subgroups in symmetric groups},
  journal = {Journal of Algebra},
  volume = {127},
  number = {2},
  pages = {340--352},
  year = {1989},
  url = {https://portal.mardi4nfdi.de/wiki/Chains_of_subgroups_in_symmetric_groups}
}

@article{hmm,
  author = {D. A. Holton and B. Manvel and B. D. McKay},
  title = {Hamiltonian cycles in cubic 3-connected bipartite planar graphs},
  journal = {Journal of Combinatorial Theory, Series B},
  volume = {38},
  pages = {279--297},
  year = {1985},
  url = {https://users.cecs.anu.edu.au/~bdm/papers/HoltonCubicBipartite.pdf}
}

@misc{gsw,
  author = {Maximilian Gorsky and Raphael Steiner and Sebastian Wiederrecht},
  title = {Matching theory and {Barnette}'s conjecture},
  howpublished = {arXiv:2202.11641v3},
  year = {2022},
  url = {https://arxiv.org/abs/2202.11641v3}
}

@article{ckr,
  author = {Gruia C{\u a}linescu and Howard Karloff and Yuval Rabani},
  title = {Approximation algorithms for the 0-extension problem},
  journal = {SIAM Journal on Computing},
  volume = {34},
  number = {2},
  pages = {358--372},
  year = {2005},
  url = {https://portal.mardi4nfdi.de/wiki/Approximation_Algorithms_for_the_0-Extension_Problem}
}

@inproceedings{frt,
  author = {Jittat Fakcharoenphol and Satish Rao and Kunal Talwar},
  title = {A tight bound on approximating arbitrary metrics by tree metrics},
  booktitle = {Proceedings of the 35th Annual {ACM} Symposium on Theory of Computing},
  pages = {448--455},
  year = {2003},
  url = {https://www.cs.cmu.edu/~guyb/paralg/papers/FakcharoenpholRaoTalwar03.pdf}
}

@misc{ll,
  author = {Cedric Yen-Yu Lin and Han-Hsuan Lin},
  title = {Upper bounds on quantum query complexity inspired by the {Elitzur--Vaidman} bomb tester},
  howpublished = {arXiv:1410.0932v2},
  year = {2014},
  url = {https://arxiv.org/abs/1410.0932v2}
}

@misc{bt,
  author = {Salman Beigi and Leila Taghavi},
  title = {Quantum speedup based on classical decision trees},
  howpublished = {arXiv:1905.13095v3},
  year = {2020},
  url = {https://arxiv.org/abs/1905.13095v3}
}

@misc{cmp,
  author = {Arjan Cornelissen and Nikhil S. Mande and Subhasree Patro},
  title = {Improved quantum query upper bounds based on classical decision trees},
  howpublished = {arXiv:2203.02968v3},
  year = {2025},
  url = {https://arxiv.org/abs/2203.02968v3}
}

@misc{mwm,
  author = {Tianhang Lu and Runtian Ren and Shengcai Liu and Ke Tang},
  title = {Tight quantum query bounds for maximum matching},
  howpublished = {arXiv:2612.43555v1},
  year = {2026},
  url = {https://arxiv.org/abs/2612.43555v1}
}

@misc{dw,
  author = {Ronald de Wolf},
  title = {A note on quantum algorithms and the minimal degree of $\epsilon$-error polynomials for symmetric functions},
  howpublished = {arXiv:0802.1816v2},
  year = {2008},
  url = {https://arxiv.org/abs/0802.1816v2}
}

@misc{lpwy,
  author = {Troy Lee and Anupam Prakash and Ronald de Wolf and Henry Yuen},
  title = {On the sum-of-squares degree of symmetric quadratic functions},
  howpublished = {arXiv:1601.02311v2},
  year = {2016},
  url = {https://arxiv.org/abs/1601.02311v2}
}

@misc{zhang,
  author = {Shengyu Zhang},
  title = {On the power of {Ambainis}'s lower bounds},
  howpublished = {arXiv:quant-ph/0311060v2},
  year = {2004},
  url = {https://arxiv.org/abs/quant-ph/0311060v2}
}

@article{ni,
  author = {Hiroshi Nagamochi and Toshihide Ibaraki},
  title = {A linear-time algorithm for finding a sparse $k$-connected spanning subgraph of a $k$-connected graph},
  journal = {Algorithmica},
  volume = {7},
  pages = {583--596},
  year = {1992},
  url = {https://gi.cebitec.uni-bielefeld.de/_media/teaching/2013summer/936nagamochi-ibaraki-1992-sparse-k-connected-subgraph.pdf}
}

@article{eir,
  author = {Shimon Even and Gene Itkis and Sergio Rajsbaum},
  title = {On mixed connectivity certificates},
  journal = {Theoretical Computer Science},
  volume = {203},
  number = {2},
  pages = {253--269},
  year = {1998},
  url = {https://portal.mardi4nfdi.de/wiki/On_mixed_connectivity_certificates}
}

@misc{scc,
  author = {Wanhee Lee and Chenglin Fan},
  title = {Quantum sparsification for exact single-failure strong connectivity},
  howpublished = {arXiv:2612.38431v1},
  year = {2026},
  url = {https://arxiv.org/abs/2612.38431v1}
}

@article{kalai,
  author = {Gil Kalai},
  title = {Hyperconnectivity of graphs},
  journal = {Graphs and Combinatorics},
  volume = {1},
  pages = {65--79},
  year = {1985},
  url = {https://portal.mardi4nfdi.de/wiki/Hyperconnectivity_of_graphs}
}

@misc{jt,
  author = {Bill Jackson and Tanigawa, {Shin-ichi}},
  title = {Maximal matroids in weak order posets},
  howpublished = {arXiv:2102.09901v2},
  year = {2021},
  url = {https://arxiv.org/abs/2102.09901v2}
}

@misc{tm,
  author = {Tatsuya Terao and Ryuhei Mori},
  title = {Parameterized quantum query algorithms for graph problems},
  howpublished = {arXiv:2408.03864v1},
  year = {2024},
  url = {https://arxiv.org/abs/2408.03864v1}
}

@article{karger,
  author = {David R. Karger},
  title = {Random sampling and greedy sparsification for matroid optimization problems},
  journal = {Mathematical Programming},
  volume = {82},
  pages = {41--81},
  year = {1998},
  url = {https://people.csail.mit.edu/karger/Papers/matroid.pdf}
}

@article{chanmst,
  author = {Timothy M. Chan},
  title = {Backwards analysis of the {Karger--Klein--Tarjan} algorithm for minimum spanning trees},
  journal = {Information Processing Letters},
  volume = {67},
  number = {6},
  pages = {303--304},
  year = {1998},
  url = {https://tmc.web.engr.illinois.edu/mst.pdf}
}

@article{kruskal,
  author = {Kruskal, Jr., Joseph B.},
  title = {On the shortest spanning subtree of a graph and the traveling salesman problem},
  journal = {Proceedings of the American Mathematical Society},
  volume = {7},
  number = {1},
  pages = {48--50},
  year = {1956},
  url = {https://www.cmat.edu.uy/~marclan/TAG/Sellanes/Kruskal.pdf}
}

@misc{senge,
  author = {Sebastian Senge},
  title = {{LAIF}: Autoresearch for the rest of us. {A} framework for open computational problems, with its results of {October} and {November} 2026},
  howpublished = {arXiv:2612.01141v1},
  year = {2026},
  url = {https://arxiv.org/abs/2612.01141v1}
}

@misc{qrk,
  author = {Aboulkhair Foda},
  title = {Quantum representative kernelization: {A} framework for parameterized quantum query algorithms},
  howpublished = {Hexagon 2612.05559v1},
  year = {2026},
  note = {Contributor, no human authorship claimed},
  url = {https://hexagonmath.org/pdf/2612.05559v1}
}
